\documentclass[10pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=0.9in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{enumitem,needspace}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em}
\usepackage{xcolor}
\usepackage[pagebackref,colorlinks=true,linkcolor=magenta!75!black,
            citecolor=violet,urlcolor=blue!65!black]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{introtheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\CC}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\OO}{\mathrm O}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\AC}{\operatorname{AC}}
\newcommand{\CW}{\operatorname{CW}}
\newcommand{\WC}{\operatorname{WC}}
\newcommand{\WF}{\operatorname{WF}}
\newcommand{\KS}{\operatorname{KS}}
\title[Whittaker Models of Homological Theta Lifts]{Generalized Whittaker Models and
Wavefront Cycles of Homological Theta Lifts}
\author{Jiawei Yang}
\hypersetup{pdftitle={Generalized Whittaker Models and Wavefront Cycles
of Homological Theta Lifts},pdfauthor={Jiawei Yang}}
\begin{document}
\begin{abstract}
We compute the generalized Whittaker quotients of homological theta
lifts for real classical dual pairs. In Type~I the stabilizer of a
descent map acts on a smaller oscillator representation. Its homology
gives the quotient in each degree, with the action of the target
centralizer. For every positive integer $j$ we give a one-dimensional source
coefficient for $(\OO(j+1,1),\operatorname{Sp}_2(\RR))$ whose lift is
nonzero precisely in degree $j$. For linear targets the quotients
determine the wavefront cycles and the compact stabilizer actions.
For general linear groups over $\RR$, $\CC$ and $\HH$ we identify the
full lift with normalized parabolic induction after passing to a Serre
quotient. We also compute the multiplicity of a rectangular orbit in
every degree and exhibit two lifts with the same cycle and different
stabilizer characters.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

The ordinary theta lift can vanish even when a higher lift is nonzero.
For the pair $(\OO(j+1,1),\operatorname{Sp}_2(\RR))$ this happens in
any prescribed degree $j>0$. A different phenomenon occurs for general
linear groups. Two consecutive lifts can have the same maximal orbit,
each with multiplicity one, so that the orbit disappears from their
alternating sum. We determine which orbits occur in each degree by
computing their generalized Whittaker quotients. The calculation also
keeps the action of the stabilizer of a nilpotent triple.

Let $(G,G')$ be a standard classical reductive dual pair over the reals in the
sense of Bao and Sun \cite[\S1]{BS}. We use the symplectic tensor models of
Type~I and Type~II and the oscillator conventions of \cite[\S2.2, version~2]{GX}.
Let $\omega$ be the smooth oscillator representation. The two groups act through
their oscillator covers.
The source coefficient $E$ will be Casselman--Wallach, with the covering kernel
acting by the inverse of its scalar on $\omega$. Let
\[
 Z_j(E)=H_j^{\mathcal S}(G,\omega\widehat\otimes E).
\]
Here $H_j^{\mathcal S}$ denotes Schwartz homology, computed by relative Lie
algebra chains for a maximal compact subgroup $K$ of $G$. With this convention
$Z_0(E)$ is the full theta lift of the smooth contragredient of $E$.
Geng and Xue proved that every $Z_j(E)$ is Casselman--Wallach
\cite[Theorem~1.1, version~2]{GX}. For general linear groups their
Euler--Poincar\'e formula determines the virtual representation
$\sum_j(-1)^j[Z_j(E)]$ by parabolic induction. We will use it to compare
constituents after computing the individual lifts at a fixed orbit.

\subsection{Whittaker quotients and the two orders of homology}

Fix an invariant nondegenerate symmetric real pairing on the real Lie algebra.
For a nilpotent $e$ choose a real $\mathfrak{sl}_2$-triple $(e,H,f)$ with
$[H,e]=2e$ and $[e,f]=H$. Let $\mathfrak g_j$ be the $j$-eigenspace of
$\operatorname{ad}H$ and let $\mathfrak n=\bigoplus_{j<0}\mathfrak g_j$.
We call this grading neutral. On $\mathfrak g_{\leq-2}$ the functional
$Z\mapsto 2\pi i\langle e,Z\rangle$ defines the differential of a character.
This character can be nontrivial on brackets of elements of $\mathfrak g_{-1}$.
The symplectic form $(u,v)\mapsto\langle e,[u,v]\rangle$ on this space
gives a Heisenberg group. Let $S_e^\vee$ be its smooth oscillator representation
with the inverse central character, pulled back to $\exp\mathfrak n$. For
$\mathfrak g_{-1}=0$ this is just the inverse character. For a smooth
representation $V$ let
\[
 C_e(V)=C_\bullet(\mathfrak n;V\widehat\otimes S_e^\vee),\qquad
 \operatorname{Wh}_e(V)=H_0(C_e(V)).
\]
We complexify the Lie algebras in these chains. If $V$ is Casselman--Wallach,
the first boundary has closed image by Theorem~\ref{gz:whittaker-exact}.
At $e=0$ we take the zero triple, so $\operatorname{Wh}_0(V)=V$.

For a target triple $\gamma'=(X',H',Y')$ consider the double complex
formed from the relative chains for $G$ and the Whittaker chains for $X'$.
Let $D_{\gamma'}(E)$ denote its total complex. The first order of homology
gives the terms
\[
 H_i\bigl(\mathfrak n';Z_j(E)\widehat\otimes S_{\gamma'}^\vee\bigr).
\]
The acyclicity theorem of \cite[Theorem~A]{AMW} makes all terms with $i>0$
zero. Thus Proposition~\ref{thm:joint-edge} gives a topological isomorphism
$H_j(D_{\gamma'}(E))\simeq\operatorname{Wh}_{X'}(Z_j(E))$.
In the other order, the Whittaker equations on the oscillator restrict
Schwartz functions to spaces of linear maps. We evaluate at a map in each
successive space and pass from the source group to its stabilizer.
The variables left after these restrictions carry a smaller oscillator
representation. This calculation gives the two transfer theorems below.

\subsection{Transfer for the two types of dual pairs}

For Type~I, G\'omez and Zhu proved a transfer theorem for the full theta lift
of an irreducible representation in the case of injective descent
\cite[Theorem~6.2]{GZ}. Zhu describes the residual pair for general descent
and the corresponding comparison with an auxiliary representation of the
residual target in \cite[Theorem~3.7 and Proposition~3.8, version~2]{CZ19}
and \cite[Theorem~3.5.1, version~2]{ZhuNotes}. We retain the full action
of the target triple centralizer on the quotient in each degree.

For Type~I let $G,G'$ be the isometry groups of $V,V'$ with forms of
opposite Hermitian signs. Thus one form is Hermitian and the other is
skew-Hermitian, with the given involution on the division algebra. For a
linear map $T:V\to V'$ let $T^*$ be determined by
$\langle Tv,v'\rangle_{V'}=\langle v,T^*v'\rangle_V$. Fix a nontrivial unitary additive character
$\psi$ of the base field $k=\RR$ or $\CC$ for the oscillator and both Whittaker
characters. With the trace of a $k$-linear endomorphism, use
\[
 \Omega(A,B)=\operatorname{Tr}_k(A^*B),\qquad
 \kappa(X,Z)=\tfrac12\operatorname{Tr}_k(X^*Z),\qquad
 2\pi i\langle X,Z\rangle=d\psi\bigl(\kappa(X,Z)\bigr).
\]
Here $d\psi$ is real linear, also when $k=\CC$. The oscillator uses the
real symplectic form $\Omega_{\psi,\RR}=(2\pi i)^{-1}d\psi\circ\Omega$
and the character $x\mapsto e^{2\pi ix}$ of $\RR$. The Whittaker character
on $\exp Z$ in grades at most $-2$ is $\psi(\kappa(X,Z))$. This choice
fixes which real nilpotent orbit occurs in the moment-map equations.

\begin{introtheorem}\label{gz:intro}
Let $(G,G')$ be a real Type~I dual pair as above and let $E$ be a
Casselman--Wallach source coefficient with matching central character.
If $X'$ is outside the image of $T\mapsto TT^*$,
then $D_{\gamma'}(E)$ is acyclic. Otherwise, choose a descent $T$ with
$TT^*=X'$, $T^*T=X$, nondegenerate kernel $V_*$ and $T(V_i)\subseteq V'_{i+1}$
where $V_i,V'_i$ are the weight spaces of the neutral elements of the
matched triples $\gamma,\gamma'$. Let
$V'_*$ be the sum of the trivial $\gamma'$-summands, $N$ the negative-grade
group of $\gamma$, $L=\operatorname{Isom}(V_*)$, $J=N\rtimes L$ and $K_L$ a
maximal compact subgroup of $L$. Let $\omega_{\mathrm{res}}$ be the smooth
oscillator for $(V_*,V'_*)$. Let $S_{\check\gamma}$ use the inverse source
Whittaker character. Let
$W_\gamma(E)=H_0(\mathfrak n;S_{\check\gamma}\widehat\otimes E)$, where
$\mathfrak n=\operatorname{Lie}(N)_{\CC}$. The action on the compatible cover of $L$ includes
the scalar of evaluation at $T$ in the positive-weight variables
as in \eqref{gz:actual-frame-L-action}.
Then, equivariantly for the target triple centralizer on its compatible cover,
\[
 \operatorname{Wh}_{X'}(Z_j(E))
  \simeq H_j^{\mathcal S}\bigl(L,\omega_{\mathrm{res}}
                      \widehat\otimes W_\gamma(E)\bigr).
\]
The quotient vanishes outside the image and for $j>\dim(L/K_L)$ in the image.
\end{introtheorem}

Two stabilizers enter the proof. An isometry fixing $T$ acts trivially on
$V_*^\perp$, so $\operatorname{Stab}_G(T)=L$. The mixed model fixes the
maps on the graded pieces. For the Levi projection
$\gr:P^-=N\rtimes Z_G(H)\to Z_G(H)$ the inducing subgroup is
$J=\{g\in P^-:T\gr(g)=T\}=N\rtimes L$.
Here $N$ acts on the fiber through the source Heisenberg representation.
The proof of Theorem~\ref{gz:noninj} explains why $L$ still acts after
taking $N$-homology. See also \cite[Proposition~3.8, version~2]{CZ19}
and \cite[Remark~3.4.3(b), version~2]{ZhuNotes}.
Theorems~\ref{gz:derived-thm} and~\ref{gz:noninj} compute the complex before
taking source unipotent homology.
Theorems~\ref{gz:residual-theta-factor} and~\ref{gz:equivariant-derived-transfer}
give the quotient and the covering action, including the evaluation scalar.
For an injective descent, $L$ is trivial, so the quotient at $X'$ vanishes
in every positive degree. Corollary~\ref{gz:residual-theta-vanishing}
gives the bounds for arbitrary descents.

A positive degree can be the only degree in which a lift occurs.
We state the example with the full orthogonal group, since the characters
of both factors of its maximal compact subgroup enter the calculation.
For $p\ge2$ let $\chi_p$ be the character of $\OO(p,1)$ restricting to
$\det_p\boxtimes\operatorname{sgn}^{p-1}$ on $\OO(p)\times\OO(1)$.
Let $\epsilon_G$ be the scalar by which the source oscillator action
differs from pullback on $\mathcal S(\RR^{p,1})$.

\begin{theorem}\label{intro:one-degree}
For $j\ge1$ let $p=j+1$, $(G,G')=(\OO(p,1),\operatorname{Sp}_2(\RR))$
and $E=\epsilon_G^{-1}\chi_p$ on the source cover. Then
\[
 Z_i(E)=0\quad(i\ne j),\qquad
 \dim\operatorname{Wh}_{X'}(Z_j(E))=1 ,
\]
where $X'=TT^*$ for a rank-one map $T$ whose kernel is the orthogonal
complement of a positive line. In particular $Z_0(E)=0$ and $Z_j(E)\ne0$.
\end{theorem}

Theorem~\ref{gz:one-degree} proves concentration directly on Schwartz
chains. Theorem~\ref{gz:intro} identifies the surviving quotient with the top
relative homology of $\OO(j,1)$ with coefficients in the orientation
character of its symmetric space.
For the connected group $\mathrm{SO}_0(p,1)$, Bergeron, Millson and
Ralston computed relative cohomology in the polynomial Fock and
$L^2$ models \cite[Theorems~1.1--1.3]{BMR15}.

For Type~II let $F=\RR,\CC$ or $\HH$, $G=\GL_a(F)$ and $G'=\GL_b(F)$.
We use the action on matrix half-densities in \eqref{pre:density}
and pair matrices by the real part of the trace of their product.
We identify a nilpotent orbit with the partition formed by its Jordan block
lengths over $F$. For a target nilpotent $e$ of Jordan partition $\lambda$ let $M_l$ be the
multiplicity space of strings of length $l$. Write $\ell(\lambda)$ for the number
of rows and $c=b-\ell(\lambda)$ for the rank. For $c\le a$ let $W=F^{a-c}$,
$B_0=M_1$ and let $e_V$ on $V=F^a$ have partition $\nu(\lambda)$ obtained by
deleting the first column, dropping empty rows and adjoining $a-c$ singletons.
Let $\omega_{W,B_0}^\infty$ be the Schwartz space on
$\Hom_F(B_0,W)$ with the same half-density action. Fourier transform gives
the equivalent model on $\Hom_F(W,B_0)$ used in Section~\ref{glt:section}.
The superscript $\mathrm n$
uses half-densities also for the action of the triple centralizer on the
Schr\"odinger model.

\begin{introtheorem}\label{glt:intro}
Let $E$ be a Casselman--Wallach representation of $\GL_a(F)$ and let $j\ge0$.
The quotient
$\operatorname{Wh}^{\mathrm n}_e(Z_j(E))$ vanishes for $c>a$. For $c\le a$,
\[
 \operatorname{Wh}^{\mathrm n}_e(Z_j(E))\simeq
 H_j^{\mathcal S}\bigl(\GL(W),\omega_{W,B_0}^\infty
           \widehat\otimes\operatorname{Wh}^{\mathrm n}_{e_V}(E)\bigr).
\]
The triple centralizer $\prod_l\GL(M_l)$ acts through $\GL(M_1)$ on the
residual oscillator and by the original multiplicity matrices on the shortened
strings in the source quotient. These matrices act trivially on $W$.
\end{introtheorem}

For example, take $a=4$ and $\lambda=(3,2,1)$. The rank is $3$.
The two nonempty shortened rows have lengths $2,1$. The extra copy of $F$
in $W$ gives $\nu(\lambda)=(2,1,1)$, and $B_0$ also has dimension one.
Thus the remaining homology is taken over $\GL_1(F)$.
Theorem~\ref{glt:matrix} and Corollary~\ref{glt:shortened} compute the
complex by Fourier transform. Theorem~\ref{glt:neutral} proves the equivariant
formula. The determinant in the comparison of the two polarizations cancels
the character introduced by induction from the stabilizer. This explains
why the neutral formula involves only the two natural centralizer actions.
Corollary~\ref{glt:minimal-degree} gives the specialization to $c=a$.

\subsection{Wavefront cycles in each degree}

For either type let $\mathcal R_{\gamma'}(E)$ be the relative chain complex
on the right of Theorem~\ref{gz:intro} or Theorem~\ref{glt:intro}.
It is zero when $X'$ is outside the moment-map image in Type~I or
$c>a$ in Type~II. We take $\gamma'$ at $X'=e$ in Type~II.

For the cycle comparison let the target be the real points of a reductive
algebraic group. Fix a character $\tau$ of the target cover such that
$Z_j(E)\otimes\tau$ descends to $G'$. For a linear action we may take
$\tau=1$. For an irreducible representation $S$ let $m_{\mathcal O'}(S)$
be the coefficient of the real orbit closure $[\overline{\mathcal O'}]$ in
its wavefront cycle $\WC(S)$, with value zero for an absent orbit. For a
finite-length representation $A$ let
\[
 \WF(A)=\bigcup_{[A:S]>0}\Supp\WC(S).
\]
Here $[A:S]$ denotes composition multiplicity, and the support of a cycle is
the union of its orbit closures in the ordinary real topology.
The cycle $\WC(A)$ records the terms of largest dimension. A maximal orbit
in $\WF(A)$ can have smaller dimension if it is incomparable with the
orbits of largest dimension.

\begin{introtheorem}\label{glt:intro-multiplicities}
In the setting of Theorem~\ref{gz:intro} or Theorem~\ref{glt:intro}, suppose
the target action is linear after the chosen twist. Fix $j\ge0$ and let
$A_j$ be the representation of $G'$ obtained from $Z_j(E)\otimes\tau$.
For each real nilpotent orbit $\mathcal O'=G'X'$ we have
\[
 \mathcal O'\subseteq\WF(A_j)
 \quad\Longleftrightarrow\quad H_j(\mathcal R_{\gamma'}(E))\ne0.
\]
If $\mathcal O'$ is maximal in $\WF(A_j)$ for the real closure order, then
\[
 \dim H_j(\mathcal R_{\gamma'}(E))
   =\sum_S[A_j:S]\,m_{\mathcal O'}(S).
\]
Let $\mathcal T_j$ consist of the orbits of largest real dimension among
those with nonzero residual homology in degree $j$. Then
\[
 \WC(A_j)=\sum_{\mathcal O'\in\mathcal T_j}
       \dim H_j(\mathcal R_{\gamma'}(E))\,[\overline{\mathcal O'}].
\]
\end{introtheorem}

The proof of Theorem~\ref{glt:intro-multiplicities} in
Section~\ref{sec:cycles} uses the
finite-length multiplicity theorem of \cite[Theorem~D]{AMW}.
Let $\KS$ denote the Kostant--Sekiguchi correspondence in the direction
from real orbits to orbits of the complexified maximal compact subgroup.
Thus our $\KS$ is the inverse of the map denoted by $\KS$ in \cite{AMW}.
Replacing each orbit in the last formula by its image under $\KS$ gives
the associated cycle $\AC(A_j)$. We specify the measures and the convention
for disconnected groups in Section~\ref{gz:richardson}.

Let $K'$ be a maximal compact subgroup of $G'$ and choose a compatible triple
as in Section~\ref{sec:compact-transfer}. At a maximal orbit we can also recover
the action of the compact stabilizer $C'_K=Z_{G'}(\gamma')\cap K'$ or its cover.
Theorem~\ref{thm:compact-residual} expresses this action on residual homology
in terms of the associated characters
of the simple factors of $A_j$ at $\KS(\mathcal O')$. In Type~I the comparison
on the metaplectic cover includes the dual of the oscillator vacuum line.
In Type~II the action on half-densities absorbs this factor. Taking dimensions
recovers the multiplicity formula in Theorem~\ref{glt:intro-multiplicities}.

\subsection{Rank bounds and cancellation in Type II}

Let $\mathcal O_\lambda^F$ be the real orbit of partition $\lambda$ in
$\mathfrak{gl}_b(F)$. For a representation $A$ write
$m_{\KS(\mathcal O_\lambda^F)}(\AC(A))$ for the multiplicity of any one
component of $\overline{\KS(\mathcal O_\lambda^F)}$ in $\AC(A)$.
Write $I_{a,b}(E)$ for normalized induction of $E\boxtimes\mathbf1_{b-a}$
from the standard $(a,b-a)$ parabolic when $a\le b$, using $I_{a,a}(E)=E$.

Let $K_w$ be the standard maximal compact subgroup of $\GL_w(F)$, and let
$D_F(w)=\dim_{\RR}(\GL_w(F)/K_w)$. The noncompact directions are Hermitian
matrices, so $D_F(w)$ equals $w(w+1)/2$, $w^2$ or $w(2w-1)$ according as
$F=\RR,\CC$ or $\HH$. Define $\rho_F(j)=\min\{w\ge0:D_F(w)\ge j\}$ for
nonnegative integers $j$, where $w$ is integral.

Let $\CW(G)$ and $\CW(G')$ denote the Casselman--Wallach categories for
$G=\GL_a(F)$ and $G'=\GL_b(F)$. For a simple source $S$ let $\mu_S$ be
its maximal wavefront partition. For a simple target $L$ let $\rho(L)$
be the rank of its maximal wavefront orbit. When $b>a$, define
\[
 \begin{aligned}
 \mathcal C_{<a}&=\{A\in\CW(G'):\rho(L)<a
            \text{ for every simple factor }L\text{ of }A\},\\
 \mathcal N_{a,b}&=\{E\in\CW(G):\ell(\mu_S)>b-a
            \text{ for every simple factor }S\text{ of }E\}.
 \end{aligned}
\]
These are Serre subcategories, since the conditions on simple factors
are preserved under subobjects, quotients and extensions.
Let $p_{a,b}:\CW(G)\to\CW(G)/\mathcal N_{a,b}$ and
$q_a:\CW(G')\to\CW(G')/\mathcal C_{<a}$ be the quotient functors.

\begin{introtheorem}\label{intro:rank}
Let $E$ be an irreducible source coefficient for a Type~II pair of sizes $a,b$
and let $\mu$ be its maximal wavefront partition. If $\lambda$ occurs in
$\operatorname{WF}(A_j)$ for $A_j=Z_j(E)$, then its rank $c=b-\ell(\lambda)$ satisfies
\[
 c\le\min\!\left(a-\rho_F(j),\left\lfloor\frac{a+b-\ell(\mu)}2\right\rfloor\right).
\]
In particular $c<a$ for $j>0$. A rank-$a$ orbit occurs in degree zero
if and only if $b-a\ge\ell(\mu)$. In that case, for
$\mu^+=(\mu_1+1,\ldots,\mu_{\ell(\mu)}+1,1^{\,b-a-\ell(\mu)})$,
\[
 \operatorname{AC}(A_0)=
 m_{\operatorname{KS}(\mathcal O_\mu^F)}(\operatorname{AC}(E))
                 [\overline{\operatorname{KS}(\mathcal O_{\mu^+}^F)}].
\]

Suppose $b>a$. For all $E\in\CW(G)$ one has $q_a Z_j(E)=0$ for $j>0$.
Extension by zero from the open set of injections $F^a\hookrightarrow F^b$
induces a natural isomorphism
\[
 q_a\circ I_{a,b}\ \xrightarrow{\ \sim\ }\ q_a\circ Z_0 .
\]
The functor $q_a\circ Z_0$ is exact with kernel $\mathcal N_{a,b}$. It
induces a faithful exact functor
\[
 \CW(G)/\mathcal N_{a,b}\longrightarrow \CW(G')/\mathcal C_{<a},
 \qquad p_{a,b}E\longmapsto q_a Z_0(E).
\]
For these $E$ and every simple target $L$ with $\rho(L)\ge a$ we have
$[Z_0(E):L]=[I_{a,b}(E):L]$.
\end{introtheorem}

Theorem~\ref{glt:residual-cycle} proves the rank and cycle formulas
of Theorem~\ref{intro:rank}.
The proof of Theorem~\ref{ep:quotient} first identifies the contribution
of the open orbit. A distribution supported on the complement cannot
have a column Whittaker character of rank at least $a$. This gives
surjectivity in the quotient. The equality of composition multiplicities
in Corollary~\ref{ep:full-rank} then forces the kernel to vanish there.

At smaller ranks, cancellation can occur even for the trivial coefficient.
For $\lambda=(2^r)$ write
$C_\lambda^F=[\overline{\operatorname{KS}(\mathcal O_\lambda^F)}]$.

\begin{introtheorem}\label{intro:cancel}
Let $r,w\ge1$, $a=r+w$, $b=2r$ and $E=\mathbf1_a$. Let $A_j=Z_j(E)$.
The last nonzero degree
$h_F(w)=\max\{j:Z_j(E)\ne0\}$ and the associated cycle in that degree are
\[
 h_F(w)=
 \begin{cases}
   w(w-1)/2 & F=\RR\text{ and }w\text{ is even},\\
   D_F(w) & \text{otherwise},
 \end{cases}
 \qquad \AC(Z_{h_F(w)}(E))=C_{(2^r)}^F .
\]
The multiplicities of the rectangular orbit in all degrees are given by
\[
 \sum_{j\ge0}\dim\operatorname{Wh}_{(2^r)}(Z_j(E))\,t^j
 =
 \begin{cases}
  \prod_{i=0}^{\lceil w/2\rceil-1}(1+t^{4i+1}) & F=\RR,\\
  \prod_{i=1}^{w}(1+t^{2i-1}) & F=\CC,\\
  \prod_{i=0}^{w-1}(1+t^{4i+1}) & F=\HH .
 \end{cases}
\]
For all three division algebras the alternating multiplicity of $(2^r)$
is zero. For $w=1$ one has $Z_j(E)=0$ for $j>1$ and
\[
 \AC(Z_0(E))=\AC(Z_1(E))=C_{(2^r)}^F,\qquad
 [Z_0(E)]-[Z_1(E)]=[I_{r+1,2r}(E)].
\]
The induced representation on the right has maximal partition
$(2^{r-1},1^2)$ with multiplicity one. The two lifts have the same
unique simple constituent with maximal partition $(2^r)$, of multiplicity
one in each.

For $F=\RR$ take instead $E=\operatorname{sgn}(\det)^{w-1}$. Then
$\AC(Z_d(E))=\AC(Z_{d-1}(E))=C_{(2^r)}^\RR$ for $d=w(w+1)/2$.
\end{introtheorem}

The rank bound comes from the length of the relative complex of the residual
group in Theorem~\ref{glt:intro}. For the rectangle $(2^r)$ and the trivial
coefficient this is the complex for $\GL_w(F)$ with trivial coefficients.
Its differential is zero and its scalar direction contributes a factor $1+t$.
Evaluating at $t=-1$ loses the entire rectangular contribution.
Corollaries~\ref{ep:complex} and~\ref{ep:products} give the three products.
Corollaries~\ref{ep:orientation}, \ref{ep:realsign} and~\ref{ep:critical}
give the assertions about the top degrees, the sign character and $w=1$.
For even $w$ over $\RR$ the rectangular quotient alone leaves open whether
smaller orbits survive in higher degrees. Proposition~\ref{ep:realtrivial}
rules this out by applying the orthogonal Littlewood complex calculation
of Sam, Snowden and Weyman \cite{SSW13} to the polynomial oscillator.

Theorem~\ref{ep:summary} combines these calculations. For these sizes the
uniform bound of \cite[Theorem~B and Corollary~4.14]{HT} is
$D_F(w)=\max_E\max\{j:Z_j(E)\ne0\}$, where $E$ runs through the
Casselman--Wallach coefficients. Theorem~\ref{intro:cancel} fixes
$E=\mathbf1_a$. For even $w$ over $\RR$ the difference
$D_\RR(w)-h_\RR(w)$ is $w$. The sign of the determinant attains the
uniform bound.

The compact stabilizer can distinguish two lifts with the same cycle
even in the same degree. Let $r\ge1$, let $(G,G')$ be
$(\GL_{r+4}(\RR),\GL_{2r}(\RR))$ and let $E_+=\mathbf1_{r+4}$ and
$E_-=\operatorname{sgn}(\det)$ on $G$. For $\lambda=(2^r)$ the compact
stabilizer of the target triple is $\OO(r)$. Both lifts in degree five
have associated cycle $C_\lambda^\RR$, but their normalized quotients satisfy
\[
 \operatorname{Wh}^{\mathrm n}_{\lambda}(Z_5(E_+))|_{\OO(r)}
 \simeq\mathbf1,\qquad
 \operatorname{Wh}^{\mathrm n}_{\lambda}(Z_5(E_-))|_{\OO(r)}
 \simeq\det .
\]
In each lift a unique simple factor contributes to this cycle.
Exactness of the Whittaker quotient distinguishes these factors in
Corollary~\ref{ep:distinct-factors}. Corollary~\ref{ep:distinct-characters}
computes their associated characters at $\KS(\mathcal O_\lambda^\RR)$.

Section~\ref{sec:theta-prelim} recalls Schwartz homology and the oscillator
representations. Section~\ref{sec:theta-joint} compares the two orders of
homology. Sections~\ref{gz:derived} and~\ref{glt:section} give the two
transfer formulas. Section~\ref{sec:cycles} computes the cycles and relates
their coefficients to the fibers of a cotangent moment map. In
Section~\ref{sec:theta-applications} we prove the induction formula of
Corollary~\ref{glt:top-cycle-induction}, the rank bounds and the
exact functor on Serre quotients. Corollary~\ref{glt:localized-Rees}
explains how to read the multiplicities from a filtration.
Section~\ref{sec:cancellation} computes the rectangular multiplicities,
determines the last nonzero lift and compares the two stabilizer actions.

\section{Schwartz homology and oscillator representations}\label{sec:theta-prelim}

\subsection{Casselman--Wallach representations and Schwartz homology}
For a real reductive group with finitely many components, a Casselman--Wallach
representation is a smooth Fr\'echet representation of moderate growth whose
compact-finite vectors form an admissible finitely generated Harish--Chandra
module. We use the following form of the globalization theorem, including
the finite central covers that occur in the oscillator representation.

\begin{theorem}\label{pre:globalization}
Let $G$ be a real reductive group with finitely many components whose
identity component is a finite central cover of the identity component of
a real reductive algebraic group. Let
$K$ be maximal compact. Taking $K$-finite vectors is an exact equivalence
from Casselman--Wallach representations to finite-length Harish--Chandra
modules. Its inverse sends $X$ to its smooth globalization $X^\infty$.
Every morphism between these globalizations has closed image.
\end{theorem}
\begin{proof}
\cite[Theorems~1.1--1.2, arXiv version~1]{Wal22} and
\cite[\S2.1, Lemma~2.1, version~2]{GX}.
\end{proof}

For linear groups see also \cite{BK}. The component actions extend from
compact-finite vectors by uniqueness of globalization for the conjugate
$G^\circ$-modules. Their composition laws hold by density. These
globalizations are nuclear Fr\'echet spaces \cite[\S2.1, version~2]{GX}.
Let $\widehat\otimes$ denote the completed projective tensor product.
Moderate growth means that for each continuous seminorm $p$ one has
$p(gv)\le b(g)q(v)$ for a continuous seminorm $q$ and a polynomial bound
$b$. For unipotent groups we use exponential coordinates.

We use Schwartz sections $\mathcal S(M;\mathcal E)$ of tempered bundles
on Nash manifolds \cite[\S\S6.1--6.2]{CS}. A Schwartz function in a
trivialization is bounded in every fiber seminorm after every Nash
differential operator. Global sections are finite sums of extensions by
zero of such functions. The changes of frame and their derivatives have
polynomial bounds. A Nash group is almost linear if it admits a Nash
homomorphism to a real general linear group with finite kernel.
For such a group $A$, let $\mathcal S\mathrm{mod}(A)$
be the category of smooth Fr\'echet representations of moderate growth.
Schwartz homology is computed by taking coinvariants of a strong relatively
projective resolution \cite[\S5.3]{CS}. Strong resolutions split continuously
as complexes of vector spaces, and relative projectives lift against
surjections with continuous linear sections. In degree zero we have
$H_0^{\mathcal S}(A,V)=V/\sum_{a\in A}(a-1)V$ with the quotient topology
\cite[Proposition~5.13]{CS}.

\subsection{Strict complexes and relative chains}

A continuous map between Fr\'echet spaces is strict if the induced map
from its coimage to its image is a topological isomorphism, or equivalently
if its image is closed. Homology carries the quotient topology.

\begin{lemma}\label{pre:nuclear-tensor}
Let $0\to U_1\to U_2\to U_3\to0$ be a strict exact sequence of Fr\'echet spaces
and let $E$ be Fr\'echet. If either $U_2$ or $E$ is nuclear, then
\[
 0\longrightarrow U_1\widehat\otimes E
 \longrightarrow U_2\widehat\otimes E
 \longrightarrow U_3\widehat\otimes E\longrightarrow0
\]
is strict exact.
\end{lemma}
\begin{proof}
\cite[Lemma~2.3, arXiv:2601.14832v2]{GX}.
\end{proof}

Compact averaging also preserves strict exact sequences. In relative chains
we use the complexified Lie algebra and the full maximal compact subgroup
on the chosen cover.

\begin{proposition}\label{prop:schwartz-chains}
Let $G$ be an almost linear Nash group with maximal compact subgroup $K$,
and let $V$ be a smooth Fr\'echet representation of moderate growth.
The natural map from relative Lie algebra homology with the smooth coefficient
to Schwartz homology identifies $H_i(\mathfrak g,K;V)$ and $H_i^{\mathcal S}(G,V)$
with their quotient topologies.
\end{proposition}
\begin{proof}
\cite[Theorem~7.7]{CS}.
\end{proof}

Let $\mathfrak a,\mathfrak k_A$ be the complexified Lie algebras of $A$ and
a maximal compact subgroup $K_A$. We take
$C_i(\mathfrak a,K_A;V)=(\bigwedge^i(\mathfrak a/\mathfrak k_A)\otimes V)_{K_A}$,
identified by averaging with invariants. With hats denoting omissions, the
boundary on $X_1\wedge\cdots\wedge X_i\otimes v$ is
\[
 \sum_r(-1)^{r+1}X_{\widehat r}\otimes X_r v+
 \sum_{r<s}(-1)^{r+s+1}[X_r,X_s]\wedge X_{\widehat r,\widehat s}\otimes v .
\]
All Lie algebra factors are projected to the quotient after taking brackets.
For a double complex the inner differential carries the sign $(-1)^i$
in outer degree $i$.

\begin{lemma}\label{pre:strict}
A continuous quasi-isomorphism of complexes of Fr\'echet spaces gives
topological isomorphisms on homology with the quotient topologies.
For bounded complexes its cone remains acyclic after tensoring with a
nuclear Fr\'echet space and taking compact invariants, when the maps
are equivariant.
\end{lemma}
\begin{proof}
For $u:C\to D$ the map $Z_i(C)\oplus D_{i+1}\to Z_i(D)$ given by
$(x,y)\mapsto u(x)+dy$ is onto, hence open. The inverse image of $B_i(D)$
is $B_i(C)\oplus D_{i+1}$ by injectivity on homology. Passing to quotients
proves the first assertion even for nonclosed boundaries. In the cone $T$,
the sequences $0\to Z_i(T)\to T_i\to Z_{i-1}(T)\to0$ are strict exact.
Lemma~\ref{pre:nuclear-tensor} applies because the tensor factor is nuclear.
Compact averaging then preserves exactness.
\end{proof}

\subsection{Derived Schwartz induction}
For a closed Nash subgroup $H\subset G$ let $\delta_A(x)=
|\det_{\RR}(\operatorname{Ad}(x)|_{\operatorname{Lie}A})|$ and
$\delta_{G/H}=(\delta_G|_H)\delta_H^{-1}$. For an $H$-module $U$,
$\operatorname{ind}_H^G U$ consists of Schwartz sections on $H\backslash G$
with $F(hg)=hF(g)$ and right translation. Inversion identifies the base
with $G/H$. Schwartz production $\operatorname{pro}_H^G U$ uses densities
on $G$ and $H$-coinvariants \cite[(6), (42), (45)--(49), version~2]{CS}.
The character relating these constructions enters both transfer formulas.

\begin{proposition}\label{pre:cs}
For almost linear Nash groups $H\subset G$ as above, Schwartz induction
is exact, preserves strong morphisms and relatively projective objects,
and satisfies
\[
 \operatorname{ind}_H^G U\simeq
       \operatorname{pro}_H^G(U\otimes\delta_{G/H}),\qquad
 (\operatorname{pro}_H^G U)_G\simeq U_H
\]
for $U\in\mathcal S\mathrm{mod}(H)$. For $E\in\mathcal S\mathrm{mod}(G)$
with $E$ or $U$ nuclear, the tensor identity moves $E$ into the
inducing fiber as $E|_H$. For $A=G,H$ let $R_A$ denote the Schwartz
de Rham complex of $A/K_A$ with orientation coefficients, in reverse
degree. Then $R_A\widehat\otimes V\to V$ is a functorial strong relatively
projective resolution for $V\in\mathcal S\mathrm{mod}(A)$ and its
coinvariants are the relative chain complex.
\end{proposition}
\begin{proof}
\cite[Propositions~5.5, 6.6--6.7, Theorem~6.8, Propositions~7.1--7.4,
7.6 and proof of Theorem~7.7, (48)--(49), version~2]{CS}.
\end{proof}

\begin{theorem}\label{si:shapiro}
Let $U_\bullet$ be a bounded complex in $\mathcal S\mathrm{mod}(H)$.
There is a natural comparison of total complexes
\[
 C_\bullet(\mathfrak g,K;\operatorname{ind}_H^G U_\bullet)
 \simeq C_\bullet(\mathfrak h_H,K_H;U_\bullet\otimes\delta_{G/H}),
 \qquad \mathfrak h_H=\operatorname{Lie}(H)_{\CC}.
\]
It respects the homology quotient topologies and commuting actions.
\end{theorem}
\begin{proof}
Let $V=U_\bullet\otimes\delta_{G/H}$, $P=R_H\widehat\otimes V$ and
$Q=\operatorname{pro}_H^G P$, using total complexes. By
Proposition~\ref{pre:cs}, $Q$ resolves $\operatorname{ind}_H^G U_\bullet$
term by term and its terms are relatively projective. The two augmentations give
\[
 C_\bullet(\mathfrak g,K;\operatorname{ind}_H^G U_\bullet)
 \longleftarrow (R_G\widehat\otimes Q)_G
 \longrightarrow Q_G\simeq P_H
 \simeq C_\bullet(\mathfrak h_H,K_H;V).
\]
For the left arrow take the $H$-resolution degree first. The $G$-relative
chain functors are exact by compact averaging. For the right arrow first
resolve each $Q_i$ over $G$. Relative projectivity splits the augmented
strong resolution equivariantly, by splitting the last surjection and then
each successive surjection onto its kernel. Thus coinvariants leave no
positive homology. The filtrations are finite. All coinvariants of the
relatively projective terms are Fr\'echet by \cite[Theorem~5.9]{CS}.
Lemma~\ref{pre:strict} gives the topology assertion. The arrows use only
augmentations and the integration map \cite[(44)]{CS}, hence are natural.
\end{proof}

\subsection{The oscillator and homological theta lifting}
Throughout the paper we use the standard classical reductive dual pairs
of \cite[\S1]{BS}, with the oscillator conventions of \cite[\S2.2, version~2]{GX}.
Let $W$ be the real symplectic space of the tensor model. Let
$A,A'\subseteq\operatorname{End}_{\RR}(W)$ be semisimple real subalgebras
stable under the symplectic adjoint and equal to each other's commutants in
$\operatorname{End}_{\RR}(W)$. The two groups are
$G=A\cap\operatorname{Sp}(W)$ and $G'=A'\cap\operatorname{Sp}(W)$.
This definition includes the low ranks of Types~I and~II. The two actions
on the Heisenberg representation lift to commuting actions on the smooth
oscillator $\omega=\omega^\infty$. We work on the
pullbacks of the metaplectic double cover. A source coefficient $E$ is matching
if $E(c)=\omega(c)^{-1}\operatorname{id}_E$ on the covering kernel, with
$\omega(c)$ denoting the oscillator scalar. Then $\omega\widehat\otimes E$
descends on the source. For a nonmatching character compact averaging kills
the relative chains. Unipotent subgroups have their canonical splittings.
For a zero symplectic summand we use $\operatorname{Mp}(0)=\{\pm1\}$,
with its genuine oscillator acting by signs on $\CC$. We use this
convention on every factor of an orthogonal direct sum.

When using a linear model we absorb a genuine scalar character into the
coefficient. Explicitly, if the oscillator action is $\eta\otimes\omega_{\rm lin}$
on a cover, then its tensor with $E$ has linear coefficient $\eta\otimes E$.
Equivalently a given linear coefficient $E_0$ corresponds to
$\eta^{-1}\otimes E_0$ on the cover. A choice of scalar intertwiners in the
circle extension suffices for the linear model. It need not define a section
of the original double cover. We use the conventions of \cite[\S2.2, version~2]{GX}.
For $G=\GL_a(F)$ and $G'=\GL_b(F)$ over $F=\RR,\CC,\HH$ our linear model is
\begin{equation}\label{pre:density}
 ((g,h)f)(x)=d(g)^{-b/2}d(h)^{a/2} f(g^{-1}xh),\qquad
 x\in\Hom_F(F^b,F^a),
\end{equation}
on the Schwartz space of the matrix space. Here $d(g)$ is the absolute
real determinant on the defining space. These exponents are half the
Jacobian exponents of $x\mapsto g^{-1}xh$.

For a smooth source coefficient $E$ let
$Z_j(E)=H_j^{\mathcal S}(G,\omega\widehat\otimes E)$ with this convention.
The target acts on the chains through $\omega$. We will need the following
theorem of Geng and Xue in order to apply exactness to the homology of these
chains.

\begin{proposition}\label{prop:schwartz-finiteness}
Let $(G,G')$ be a standard classical pair as above. For a Casselman--Wallach
coefficient $V$ of the source on its oscillator cover, the groups
$H_i^{\mathcal S}(G,\omega\widehat\otimes V)$ are Casselman--Wallach on
the target and vanish for $i>\dim(G/K)$. In particular their homology
topologies are Hausdorff.
\end{proposition}

\begin{proof}
\cite[Theorem~1.1, arXiv:2601.14832v2]{GX}.
\end{proof}

\subsection{The Whittaker complex}
Let $[H,e]=2e$ with integral grading, and suppose $\operatorname{ad}e$
is injective on every negative grade. Let $\mathfrak n=\bigoplus_{j<0}
\mathfrak g_j$, $N=\exp\mathfrak n$ and $\mathfrak u=\mathfrak g_{\le-2}$.
On the real Lie algebra choose the pairing of the introduction.
By invariance, grades $i$ and $j$ are orthogonal unless $i+j=0$.
In particular $\chi_e(\exp Z)=\exp(2\pi i\langle e,Z\rangle)$ for
$Z\in\mathfrak u$ is a character invariant under $N$. On grade $-1$ the form
$\beta_e(A,B)=\langle[e,A],B\rangle$ is nondegenerate by injectivity in that
grade and duality with grade $1$.

For $e\ne0$ the quotient of $\mathfrak n$ by the kernel of
$\langle e,-\rangle|_{\mathfrak u}$ has bracket
$[(A,s),(B,t)]=(0,\beta_e(A,B))$ on $\mathfrak g_{-1}\oplus\RR$.
Let $S_e^\vee$ be the smooth oscillator with central character
$t\mapsto e^{-2\pi i t}$. Choosing a decomposition into two Lagrangians
realizes it on a Schwartz space. One Lagrangian acts by translations, the other
by multiplication by characters, and $\mathfrak u$ acts by the scalar
$-2\pi i\langle e,-\rangle$. For $\mathfrak g_{-1}=0$ only this scalar remains.
For $e=0$ injectivity forces $\mathfrak n=0$ and we use $S_0^\vee=\CC$.

Let $C_e(V)=C_\bullet(\mathfrak n;V\widehat\otimes S_e^\vee)$ with the
diagonal action and with the grading understood. For the neutral grading let
$\operatorname{Wh}_e(V)=H_0(C_e(V))$. For instance, with the elementary
matrices $e=E_{12}$ and $f=E_{21}$ of $\mathfrak{sl}_2(\RR)$,
$H=[e,f]$ and the trace pairing, the complex is
$V\xrightarrow{d\pi(f)-2\pi i}V$. Here positive vanishing means injectivity
and Hausdorffness in degree zero means closedness of the range.

The following result applies both to $Z_j(E)$ on the target and to $E$ on
the source. In applying the exactness theorem of \cite{AMW} we take
$\kappa_{\rm AMW}=2\pi\langle\cdot,\cdot\rangle$. For our neutral triple
$(e,H,f)$ the triple in \cite{AMW} is $(f,-H,e)$. Its positive grades
are our negative grades, and the oscillator has central character
$\exp Z\mapsto e^{-2\pi i\langle e,Z\rangle}=\chi_e^{-1}(\exp Z)$.

\begin{theorem}\label{gz:whittaker-exact}
Let $G$ be as in Theorem~\ref{pre:globalization}. Fix an invariant nondegenerate
symmetric real pairing on its Lie algebra. Let $e$ be nilpotent and $H$ real
split semisimple with $[H,e]=2e$ and integral adjoint weights. Suppose that
$\operatorname{ad}e:\mathfrak g_j\to\mathfrak g_{j+2}$ is injective for $j<0$.
Let $\mathfrak n=\bigoplus_{j<0}\mathfrak g_j$, and let $S_e^\vee$ be the smooth
dual oscillator of $\mathfrak n$ with central frequency
$-2\pi i\langle e,-\rangle$ on $\mathfrak g_{\le-2}$. Then for every
Casselman--Wallach representation $V$ the complex
$C_\bullet(\mathfrak n;V\widehat\otimes S_e^\vee)$ has zero positive homology
and closed degree-zero boundaries. Its Hausdorff degree-zero functor is exact
on strict short exact sequences. The hypotheses hold for the neutral grading
of every real nilpotent orbit.
\end{theorem}
\begin{proof}
\cite[Theorem~3.14 and Corollary~3.15]{AMW}.
\end{proof}

\subsection{Restriction of Schwartz functions}

The Whittaker differentials in the mixed oscillator model include
multiplication by functions. At a regular level we can compute their
homology by ordinary restriction. On strata where the rank drops we use a
filtration on normal jets. We recall the two facts needed for these steps.

For a finite Nash open cover $(U_i)$ of a Nash manifold $M$ we use a
tempered partition $(\alpha_i)$ with $\operatorname{supp}\alpha_i\subset U_i$
such that $f\mapsto(\alpha_i f)|_{U_i}$ takes $\mathcal S(M)$ to
$\mathcal S(U_i)$ \cite[Theorem~5.2.1, version~3]{AG07}. The map is
continuous by the closed graph theorem. The same assertion holds for
tempered Fr\'echet bundles by the Schwartz tensor identity in local
trivializations and the finite sum description in \cite[(40)]{CS}.
Thus one can first localize a Schwartz section, apply a Nash multiplier
on the patch, and extend by zero.

For functions $F_1,\ldots,F_d$ on $M$, their Koszul complex has terms
$\bigwedge^q\CC^d\otimes\mathcal S(M;E)$ and differential
$\sum_i F_i\iota_i$, where $\iota_i$ contracts by the $i$th dual basis vector.

\begin{lemma}\label{gz:regular}
Let $F:M\to\RR^d$ be Nash with $0$ a regular value and let $E$ be a tempered
bundle with Fr\'echet fiber on $M$. The coordinate
Koszul complex on $\mathcal S(M;E)$ augments by restriction to
$\mathcal S(F^{-1}(0);E)$, and the augmentation is a quasi-isomorphism.
All differentials have closed image.
\end{lemma}
\begin{proof}
\cite[Lemma~3.2]{AMW}.
\end{proof}

\begin{lemma}\label{gz:complete-filtered-acyclic}
Let $C_\bullet$ be a bounded Fr\'echet complex in nonnegative degrees with a separated
complete decreasing filtration by closed subcomplexes, bounded
below in filtration degree, indexed by a discrete increasing sequence without
finite accumulation points, and with surjective truncation maps.
If every graded complex has zero positive homology and closed
degree-zero boundaries, then $C_\bullet$ has these properties.
If every graded complex is acyclic, then $C_\bullet$ is acyclic.
\end{lemma}
\begin{proof}
\cite[Lemma~3.6]{AMW}.
\end{proof}

\section{The joint Whittaker complex}\label{sec:theta-joint}

We want to compute the Whittaker quotient of each homological theta lift. There are two
groups to divide out, the source group $G$ and the negative unipotent subgroup $N'$ of the
target. Taking $G$ first gives the lifts $Z_j(E)$. Taking $N'$ first leads to a problem
about the oscillator alone. In the next two sections we solve that problem by evaluating
Schwartz functions on a family of linear maps with prescribed rank.

\subsection{The two orders of homology}

Let $\gamma'=(X',H',Y')$ be a neutral target triple. Let $\mathfrak n'$ be
the sum of the negative $H'$-grades, $N'=\exp\mathfrak n'$ and
$S_{\gamma'}^\vee$ the inverse-character oscillator. For a smooth Fr\'echet
source coefficient $E$ of moderate growth with matching central action, let
$Z_j=Z_j(E)=H_j^{\mathcal S}(G,\omega\widehat\otimes E)$ and
\begin{equation}\label{eq:joint-chains}
 D_{\gamma'}(E)=\operatorname{Tot} C_\bullet\bigl(\mathfrak n';
 C_\bullet(\mathfrak g,K;\omega\widehat\otimes E
                      \widehat\otimes S_{\gamma'}^\vee)\bigr).
\end{equation}
The two actions commute. Interchanging outer and inner degrees $i,j$ uses
the sign $(-1)^{ij}$ on chains. We first take homology with respect to $G$.

\begin{proposition}\label{thm:joint-edge}
For Casselman--Wallach $E$ there is a natural finite spectral sequence
\[
 H_i(\mathfrak n';Z_j\widehat\otimes S_{\gamma'}^\vee)
    \Longrightarrow\ H_{i+j}(D_{\gamma'}(E)).
\]
It is concentrated in $i=0$ on the second page, and the edge isomorphism
is $H_j(D_{\gamma'}(E))\simeq\operatorname{Wh}_{X'}(Z_j)$.
\end{proposition}
\begin{proof}
Filter by the target chain degree. Proposition~\ref{prop:schwartz-chains}
identifies the homology of the source relative complex with $Z_j$.
Proposition~\ref{prop:schwartz-finiteness} makes this homology Hausdorff
and Casselman--Wallach. The exact sequences from cycles and boundaries
in the source chains are strict. Tensoring them with the nuclear
Schr\"odinger coefficient and the finite target exterior factor gives
the source homology on the first page with its induced target action.
Its next differential is the target Whittaker boundary.
Theorem~\ref{gz:whittaker-exact} applies to the
neutral grading on the target, including its finite cover and all its components.
It gives zero in all columns $i>0$.

The double complex is bounded, so the edge map is an algebraic
isomorphism. Write $C_{i,j}$ for its terms in target and source degrees
$i,j$, $D$ for its total complex and $\mathcal Z_j$ for cycles.
Inclusion of source cycles in target degree zero gives a continuous map
\[
 \mathcal Z_j(C_{0,\bullet})\oplus D_{j+1}\longrightarrow\mathcal Z_j(D),
 \qquad (x,y)\longmapsto x+dy .
\]
The edge isomorphism gives surjectivity. The map is open by the Fr\'echet
open mapping theorem. The inverse image of the total boundaries is
$\mathcal K\oplus D_{j+1}$, where $\mathcal K$ is the kernel of the composite
\[
 \mathcal Z_j(C_{0,\bullet})\longrightarrow
 Z_j\widehat\otimes S_{\gamma'}^\vee
 \longrightarrow\operatorname{Wh}_{X'}(Z_j).
\]
Both arrows are open surjections of Fr\'echet spaces, by strictness of
the source sequences and Theorem~\ref{gz:whittaker-exact}, respectively.
Thus $\mathcal K$ is closed. Passing to quotients proves closedness of
the total boundaries and the topological edge isomorphism.
\end{proof}

\subsection{Descent to a stabilizer}
For the other order of homology, let $J$ be a closed Nash subgroup of $G$ with
complexified Lie algebra $\mathfrak j$ and maximal compact subgroup $K_J$. Let $\mathcal P$
be a smooth Fr\'echet $J$-module of moderate growth. We take full inverse images of
the groups on a cover. We use left equivariant sections $F(jg)=jF(g)$ with $G$ acting
by right translations. This convention is obtained from the model over $G/J$ by
inverting the group variable. The fiber may have infinite length.

\begin{proposition}\label{joint:descent}
Suppose that the target chains
$T=C_\bullet(\mathfrak n';\omega\widehat\otimes S_{\gamma'}^\vee)$
have zero positive homology and a continuous equivariant augmentation
onto $\operatorname{ind}_J^G\mathcal P$ inducing an isomorphism on $H_0$.
Let $E$ be a matching smooth Fr\'echet coefficient of moderate growth.
If $E$ or $\mathcal P$ is nuclear, then
\[
 D_{\gamma'}(E)\simeq C_\bullet(\mathfrak j,K_J;
       (\mathcal P\widehat\otimes E|_J)\otimes\delta_{G/J}).
\]
For Casselman--Wallach $E$ this gives
\[
 \operatorname{Wh}_{X'}(Z_j(E))\simeq H_j^{\mathcal S}
       \bigl(J,(\mathcal P\widehat\otimes E|_J)\otimes\delta_{G/J}\bigr).
\]
If $T$ is acyclic, then $D_{\gamma'}(E)$ is acyclic for every such $E$,
without a nuclearity hypothesis on $E$.
\end{proposition}
\begin{proof}
Interchange the two chain directions in \eqref{eq:joint-chains}. Each term
$T_q$ is nuclear Fr\'echet, being a finite sum of tensor products of Schwartz
spaces. Regard the augmentation as the last differential
$T_0\to T_{-1}=\operatorname{ind}_J^G\mathcal P$, or take $T_{-1}=0$
in the acyclic case. Let $\mathcal Z_q$ be the kernel in the augmented complex.
Its exactness gives strict sequences
\[
 0\longrightarrow \mathcal Z_q\longrightarrow T_q\longrightarrow \mathcal Z_{q-1}
   \longrightarrow0 \qquad(q\ge0).
\]
Lemma~\ref{pre:nuclear-tensor} applies with nuclear middle term, so
completed tensoring with $E$ preserves these sequences even when $E$
is not nuclear. Compact averaging preserves them in each source chain
degree. Boundedness gives the comparison on totals, and in the acyclic
case proves the last assertion. Otherwise, since $E$ or $\mathcal P$
is nuclear, Proposition~\ref{pre:cs} identifies the new coefficient with
$\operatorname{ind}_J^G(\mathcal P\widehat\otimes E|_J)$.
Theorem~\ref{si:shapiro} gives the first formula. Apply
Propositions~\ref{thm:joint-edge} and~\ref{prop:schwartz-chains} for the second.
\end{proof}

\subsection{The normalizer action in Shapiro's lemma}

A symmetry of the target can move the point of the orbit at which we evaluate a section.
The corresponding change of variables in the source is responsible for a determinant in
both transfer formulas. We record the rule in a form that also applies to a change of
polarization.

\begin{lemma}\label{joint:normalizer}
Let $H\subset D$ be a closed Nash subgroup of an almost linear Nash group. Let $\alpha$
be a Nash automorphism of $D$ preserving $H$, and let $b$ be a continuous linear
automorphism of $U\in\mathcal S\mathrm{mod}(H)$ satisfying $b(hu)=\alpha(h)b(u)$.
For $A=D,H$ let $j_A(\alpha)=|\det_{\RR}(d\alpha|_{\operatorname{Lie}A})|$.
Under the Shapiro isomorphism of Theorem~\ref{si:shapiro}, the operator
$F(g)\mapsto bF(\alpha^{-1}g)$ on $\operatorname{ind}_H^D U$ induces
\begin{equation}\label{joint:normalizer-factor}
 \frac{j_D(\alpha)}{j_H(\alpha)}
 H_i^{\mathcal S}(\alpha|_H,b\otimes 1)
 \quad\text{on } H_i^{\mathcal S}(H,U\otimes\delta_{D/H}).
\end{equation}
Here the map on homology uses the automorphism of the group as well as the indicated
map on coefficients. If $\alpha=\operatorname{Ad}(k)$ for $k\in N_D(H)$, the same
formula holds for $F(g)\mapsto bF(k^{-1}g)$. If $E\in\mathcal S\mathrm{mod}(D)$
and either $E$ or $U$ is nuclear, then under the tensor identity of
Proposition~\ref{pre:cs} the fiber operator becomes $b\otimes E(k)$.
\end{lemma}

\begin{proof}
Let $U^\natural=U\otimes\delta_{D/H}$. The character $\delta_{D/H}$ is fixed by
$\alpha$, so $b\otimes1$ intertwines the two $H$-actions. First compare induction
and production. Fix right Haar densities $dg,dh$ on $D,H$. In our convention the
map from a Schwartz density $f(g)\,dg$ tensored with $u\in U^\natural$ to a section is
\[
   F(g)=\int_H f(hg)h^{-1}u\,dh ,
\]
where $h^{-1}$ acts through $U$ after identifying the character line with $\CC$.
Indeed left translation of the density by $h_0$ contributes $\delta_D(h_0)^{-1}$.
The twist in $U^\natural$ leaves $\delta_H(h_0)^{-1}$, cancelled by the substitution
$h=h_0h'$ in the integral. The formula thus descends to production and gives
Proposition~\ref{pre:cs} in the convention above. Pushing the density forward by
$\alpha$ replaces $f$ by $j_D(\alpha)^{-1}f\circ\alpha^{-1}$. Changing $h$ to
$\alpha(h')$ in the integral contributes $j_H(\alpha)$. Consequently the action on
production corresponding to the stated action on sections is
\[
  \frac{j_D(\alpha)}{j_H(\alpha)}\,\alpha_*\otimes(b\otimes1).
\]
Integration over $D$ is invariant under pushforward, so this gives the formula on
coinvariants.

To compute higher homology, let $\mathcal D_{\mathcal S}(H)$ denote Schwartz
densities, and resolve any $H$-module $A$ by starting with
$\mathcal D_{\mathcal S}(H)\widehat\otimes A\to A$, $\mu\otimes v\mapsto(\int_H\mu)v$,
with diagonal action. This is a strong relatively projective surjection by
\cite[Lemma~5.3 and Propositions~5.4--5.5, version~2]{CS}. A density of mass one
gives a continuous linear section. Repeat the construction on each kernel, starting
at $A=U^\natural$. Pushforward on densities and the given map on $A$ commute with
the augmentation and therefore lift the symmetry functorially to this resolution
$P_\bullet$. No invariant choice of a splitting is needed.

By Proposition~\ref{pre:cs}, production gives a strong relatively projective
resolution on $D$. At each degree the integration map
$(\operatorname{pro}_H^D P_q)_D\to(P_q)_H$ intertwines the lifted actions with
the factor just computed. The same scalar multiplies the chain map in every degree.
This proves \eqref{joint:normalizer-factor} with the quotient topologies. The
comparison of strong resolutions identifies this map with the one in
Theorem~\ref{si:shapiro}. When $\alpha$ preserves the chosen maximal compact
subgroup of $H$, the map on the right can equally be computed on relative chains by
the exterior action of $d\alpha$ and the coefficient action. This follows by using
pushforward on the de Rham resolution in Proposition~\ref{pre:cs}.

For $\alpha=\operatorname{Ad}(k)$ the second operator is the first followed by
right translation by $k^{-1}$. On the produced resolution this translation acts
trivially after taking $D$-coinvariants. If $E$ or $U$ is nuclear, the
tensor identity of Proposition~\ref{pre:cs} sends $F\otimes v$ to the section
$g\mapsto F(g)\otimes E(g)v$. Applying it after the second operator gives
\[
 bF(k^{-1}g)\otimes E(g)v
     =(b\otimes E(k))\bigl(F(k^{-1}g)\otimes E(k^{-1}g)v\bigr).
\]
Continuity and density of elementary tensors give the last assertion.
\end{proof}

The preceding formula describes the action on homology. We will also need a
comparison by equivariant chain maps. For $A=D,H$ write $C_A(V)$ for the
relative complex $C_\bullet(\mathfrak a,K_A;V)$, and let $R_A$ be the
resolution of the trivial representation in Proposition~\ref{pre:cs}.

\begin{lemma}\label{joint:normalizer-complex}
In Lemma~\ref{joint:normalizer} suppose $\alpha(K_H)=K_H$. Let
$V=U\otimes\delta_{D/H}$ and $\eta=j_D(\alpha)/j_H(\alpha)$.
If $\alpha=\operatorname{Ad}(k)$ for $k\in N_D(H)$, give
$\operatorname{ind}_H^D U$ the operator $F(g)\mapsto bF(k^{-1}g)$.
The comparison
\[
 C_D(\operatorname{ind}_H^D U)\simeq C_H(V)
\]
is a sequence of equivariant continuous quasi-isomorphisms. On the left
the operator acts only on the coefficient. On the right it acts in degree
$q$ by $\eta\,\bigwedge^q d\alpha\otimes(b\otimes1)$, using the induced
map on $\mathfrak h/\mathfrak k_H$. The choice of $K_D$ is arbitrary.

If instead $\alpha$ preserves both $K_D$ and $K_H$, the same conclusion
holds for the operator $F(g)\mapsto bF(\alpha^{-1}g)$ with the additional
exterior action of $d\alpha$ on the left.
\end{lemma}
\begin{proof}
Let $P=R_H\widehat\otimes V$ and $Q=\operatorname{pro}_H^D P$.
The comparison of Theorem~\ref{si:shapiro} is
\begin{equation}\label{joint:equivariant-comparison}
 C_D(\operatorname{ind}_H^D U)
 \longleftarrow (R_D\widehat\otimes Q)_D
 \longrightarrow Q_D \xrightarrow{\ \sim\ } P_H
 \xrightarrow{\ \sim\ } C_H(V).
\end{equation}
We describe the actions on the middle terms and check the arrows.

The automorphism $\alpha$ acts on $H/K_H$. Let
$b_P=\alpha_*\otimes(b\otimes1)$ on $P$, using pushforward of
orientation-valued forms on $H/K_H$. This is a chain map and satisfies
$b_P(hp)=\alpha(h)b_P(p)$. The augmentation of $R_H$ is integration,
so $P\to V$ intertwines $b_P$ and $b\otimes1$.

First consider left translation $\ell_k:g\mapsto kg$. On the production
$Q=(\mathcal D_{\mathcal S}(D)\widehat\otimes P)_H$ let
\[
 [\mu\otimes p]\longmapsto
 \eta\,[(\ell_k)_*\mu\otimes b_P(p)] .
\]
The relation $\ell_k(hg)=\alpha(h)\ell_k(g)$ makes the map well defined.
Left translation commutes with right translation, so this is a $D$-map.
To check the left arrow of \eqref{joint:equivariant-comparison}, write
$\mu=f(g)\,dg$ with $dg$ right invariant. Its pushforward has coefficient
$j_D(\alpha)^{-1}f(k^{-1}g)$. In the induction integral of
Lemma~\ref{joint:normalizer}, the change $h=\alpha(h')$ contributes
$j_H(\alpha)$ and gives $k^{-1}hg=h'k^{-1}g$. The product
$\eta\,j_D(\alpha)^{-1}j_H(\alpha)$ is one. Thus the augmentation
$Q\to\operatorname{ind}_H^D U$ induces precisely $F(g)\mapsto bF(k^{-1}g)$.
Taking the identity on $R_D$ makes both this arrow and the augmentation
of $R_D$ equivariant after taking $D$-coinvariants.

The integration map $Q_D\to P_H$ sends $[\mu\otimes p]$ to
$(\int_D\mu)[p]$. Pushforward preserves the mass, so the resulting map on
$P_H$ is $\eta\,b_P$. In degree $q$ the forms of $R_H$ identify by contraction
with $q$-vectors tensored with densities on $H/K_H$. Under the last arrow in
\eqref{joint:equivariant-comparison} integration removes the density and
pushforward acts on the $q$-vectors by $\bigwedge^q d\alpha$ at the base
point. This gives the stated operator, including the orientation convention.

For $F(g)\mapsto bF(\alpha^{-1}g)$ replace $\ell_k$ by $\alpha$ and act on
$R_D$ by $\alpha_*$. These two maps intertwine the $D$-action with its
transform by $\alpha$, hence descend together to the diagonal coinvariants.
The same density calculation and the two integration maps give the assertion.
All operators are continuous, and all arrows preserve the homology topologies
by Theorem~\ref{si:shapiro}. Pushforwards compose and the Jacobian ratios
multiply. Thus the construction respects group actions whenever the
operators arise from a group acting on the data.
\end{proof}

\section{Derived Whittaker transfer for Type I dual pairs}\label{gz:derived}

In a Type~I pair the two groups preserve forms of opposite Hermitian signs. The equation
$TT^*=X'$ singles out the frames on which the target character can occur. An injective
frame leaves only the source Whittaker quotient. A nonzero kernel introduces a smaller
dual pair whose homology still has to be taken. We first explain the normalization of
this equation and then show why higher target homology contributes no other terms.

\subsection{Graded moment frames and the mixed oscillator}

Let $\widetilde G\to G$ be the source cover and $C$ its central kernel.
Throughout this section a source coefficient $E$ is a smooth nuclear
Fr\'echet representation of moderate growth satisfying
$E(c)=\omega(c)^{-1}\operatorname{id}_E$ for $c\in C$, where $\omega(c)$
denotes the oscillator scalar. We call this the matching genuine character.
For a subgroup $J$ arising from successive frame restrictions, induction
on the cover uses its full inverse image $\widetilde J$. After tensoring
with $E$ the combined coefficient is trivial on $C$ and descends to $J$.
This convention includes
a chosen splitting by using its corresponding character on the cover.
Indeed relative chains take invariants under the compact kernel, so a
nontrivial product character would kill the source chains.

Let $k$ be the Archimedean base field. The defining spaces $V,V'$ are right modules
over a division algebra $\mathbb D$ with involution, with nondegenerate forms of signs
$\epsilon,-\epsilon$ respectively. We take $k$ to be the fixed field in the centre.
Thus $k=\RR$ for the real unitary and quaternionic pairs. The groups $G,G'$ are the
isometry groups. All maps between the defining spaces are $\mathbb D$-linear, and
$\langle Av,w'\rangle_{V'}=\langle v,A^*w'\rangle_V$ defines the adjoint. For a map
between these two spaces $(A^*)^*=-A$. Endomorphisms of either space have the usual
double adjoint. In particular $A^*A$ and $AA^*$ are skew-adjoint.

Throughout this section $\operatorname{Tr}$ denotes the trace $\operatorname{Tr}_k$ of
the underlying $k$-linear map, as in \cite[(2.1)]{GZ}. For $\mathbb D=\HH$ it is
four times the real part of the matrix trace. Fix a nontrivial unitary additive
character $\psi$ of $k$. The oscillator space $W$ and the two Lie algebra pairings are
\[
 W=\Hom(V,V'),\qquad \Omega(A,B)=\operatorname{Tr}(A^*B),\qquad
 \kappa(R,S)=\tfrac12\operatorname{Tr}(R^*S).
\]
The oscillator uses the underlying real vector space $W_{\RR}$ with
\[
 \Omega_{\psi,\RR}(A,B)=\frac{1}{2\pi i}d\psi\bigl(\Omega(A,B)\bigr),
 \qquad \operatorname{Mp}(W)=\operatorname{Mp}(W_{\RR},\Omega_{\psi,\RR}).
\]
We use the real additive character $x\mapsto e^{2\pi i x}$, so
$e^{2\pi i\Omega_{\psi,\RR}(A,B)}=\psi(\Omega(A,B))$. Similarly the real pairing
for the exactness theorem is given by $2\pi i\langle R,S\rangle=d\psi(\kappa(R,S))$.
Both real forms are nondegenerate. Indeed, when $k=\CC$, for any nonzero complex
value $z$ of either form over $k$, at least one of $d\psi(z),d\psi(iz)$ is nonzero.
Both values are tested by varying the second argument. When $k=\RR$ the passage
to real forms only rescales by a nonzero real number.

In each orthogonal symplectic decomposition, including those obtained by
truncating the weight spaces, we use the convention of Section~\ref{sec:theta-prelim}.
A zero summand contributes the genuine line of $\operatorname{Mp}(0)=\{\pm1\}$.
Thus a change of lift on that summand still contributes its sign to the product.

For example, take a positive real line and a symplectic plane with form
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. The column
$T=(t,0)^t$ gives $TT^*=t^2\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$.
Every nonzero frame is conjugate on the target to one of these. Reversing the
target pairing alone would label the same Whittaker character by $-TT^*$, which
lies in the other nonzero real nilpotent orbit for $t\ne0$.

Let $\gamma=(X,H,Y)$ and $\gamma'=(X',H',Y')$ be neutral triples. Write $V_i,V'_i$
for the $H,H'$-weight spaces. A frame matching the triples satisfies
\begin{equation}\label{gz:frames}
   T^*T=X,\qquad TT^*=X',\qquad T(V_i)\subseteq V'_{i+1}.
\end{equation}
We start with $T$ injective as in \cite[\S5]{GZ}. Let $N,N'$ be the groups of
negative grading and $U,U'$ their subgroups of grades at most $-2$. The covers split
canonically on these unipotent groups. The characters on $U,U'$ are
$\chi_\gamma(\exp R)=\psi(\kappa(X,R))$ and
$\chi_{\gamma'}(\exp R')=\psi(\kappa(X',R'))$. The source oscillator
$S_{\check\gamma}$ has inverse central character $\chi_\gamma^{-1}$.
The target oscillator $S_{\gamma'}$ has central character $\chi_{\gamma'}$,
and $S_{\gamma'}^\vee$ denotes its smooth contragredient. We regard these
representations as modules of $N$ or $N'$ via the Heisenberg quotients.

The restrictions below fix a frame on each successive graded space. For
$n\in N$ we have $(n-1)V_i\subseteq\bigoplus_{j<i}V_j$, so the component of
$Tn$ sending $V_i$ to $V'_{i+1}$ is $T|_{V_i}$. Thus $N$ preserves these
graded data even when $Tn\ne T$. For injective $T$ only the identity
fixes the map itself. Equation~\eqref{gz:graded-stabilizer} describes both
groups when the kernel is nondegenerate.

The two signs can be read off from the infinitesimal oscillator action.
For a graded symplectic space $\mathcal W=\mathcal W_+\oplus\mathcal W_0\oplus\mathcal W_-$
use Schwartz functions of $x\in\mathcal W_+$ with values in the oscillator of
$\mathcal W_0$. The generators $a,b,c$ of the three summands act respectively by
$\partial_a$, $d\rho_0(b)$ and multiplication by $d\psi(\Omega(x,c))$.
For a symplectic Lie algebra element $D$ that strictly lowers the grading,
\begin{equation}\label{gz:lowering}
 (d\omega(D)f)(x)=-df_x((Dx)_+)+d\rho_0(-(Dx)_0)f(x)
                     -\tfrac12d\psi(\Omega(x,Dx))f(x).
\end{equation}
Indeed the commutators with the three generators give the Heisenberg actions of
$Da,Db,Dc$. The quadratic and middle terms use $\Omega(a,Dx)=\Omega(x,Da)$
and $\Omega(-Dx,b)=\Omega(x,Db)$, respectively. The difference commutes with
all translations and modulations in a full polarization. Its kernel is therefore
a constant multiple of the identity kernel. Covariance under the grading
dilation excludes such a scalar on every strictly negative weight. The diagonal
block of $D$ on $\mathcal W_+$ also has trace zero.

For target weight minus source weight, $T$ has weight one. If
$D(A)=R'A-AR$ with $(R,R')\in\mathfrak n\oplus\mathfrak n'$, then $(DT)_+=0$.
Using $\Omega(T,DT)=\operatorname{Tr}(X'R')-\operatorname{Tr}(XR)$ in
\eqref{gz:lowering} gives
\begin{equation}\label{gz:frame-frequency}
 \ev_T d\omega(R,R')=
 \bigl[d\rho_0(TR_{-1}-R'_{-1}T)+
 d\psi\bigl(\kappa(X',R'_{-2})-\kappa(X,R_{-2})\bigr)\bigr]\ev_T .
\end{equation}
The subscripts denote graded components. The target summand $-R'_{-1}T$
differs from that of \cite[Lemma~5.8]{GZ} by the symplectic map $-1$ on
that summand. Parity in the Schr\"odinger model implements this map and
commutes with the triple centralizer. It fixes the centre. The central
characters $\chi_{\gamma'}$ and $\chi_\gamma^{-1}$ follow separately from
the scalar term of \eqref{gz:frame-frequency}. The calculation also applies
to graded frames with nondegenerate kernel.

\subsection{Removing the non-surjective maps}

We compute first with $U'$, where the Whittaker coefficient acts by a character.
The central equations in the oscillator model are quadratic and may have singular
solutions. Before applying Lemma~\ref{gz:regular}, we show that the other operators
of $U'$ kill every homology class on the singular strata. The following observation
allows us to check this on the fibers, even though restriction to a closed stratum
also involves all normal derivatives. For a Fr\'echet space $E$, let $\mathcal S(M;E)$
denote Schwartz sections of the trivial bundle on a Nash manifold $M$.

\begin{lemma}\label{gz:jets}
Let $\mathfrak a$ be a real nilpotent Lie algebra, $\lambda$ a complex
character of $\mathfrak a$ and $Z$ a closed Nash submanifold of $M$.
Assume that $\mathfrak a$ acts on a trivial tempered Fr\'echet bundle
over $M$ by a smooth family of fiber operators $\rho_x$, tempered with
all derivatives in $x$. Assume a finite Nash open cover $(Z_i)$ of $Z$
admits Nash maps $R_i:Z_i\to\mathfrak a_\CC$ with
$\rho_z(R_i(z))=0$ and $\lambda(R_i(z))=1$.
Then extension by zero from $M\setminus Z$ induces a quasi-isomorphism
on the Schwartz chains for the action $\rho-\lambda$.
\end{lemma}
\begin{proof}
By \cite[Propositions~8.2--8.3]{CS} the quotient by extension by zero
is the complete space of normal jets. On the graded term of order $k$,
the coefficient is the original fiber tensored with $\operatorname{Sym}^k
N^*_{Z/M}$. Since the operators differentiate only in the fiber, the action
is $\rho_z-\lambda$ on the first factor and trivial on the second.
On $Z_i$ let $\varepsilon_i$ be exterior multiplication by $R_i$ and
$B_i$ the derivation of the exterior algebra induced by
$\operatorname{ad}R_i$. The chain identity in the left convention gives
\[
 d\varepsilon_i+\varepsilon_i d=-1+B_i,\qquad
 h_i=-\varepsilon_i\sum_{\nu=0}^{m-1}B_i^\nu,\qquad dh_i+h_id=1 .
\]
Indeed $B_i$ commutes with $d$ by the first identity. A basis adapted
to the lower central series makes $\operatorname{ad}R_i$ strictly
triangular, so $B_i^m=0$ with $m$ independent of $z$ and of $k$.

For the finite cover take the tempered partition $(\alpha_i)$ used
before Lemma~\ref{gz:regular}. If $j_i:Z_i\hookrightarrow Z$ is inclusion,
then $h(f)=\sum_i j_{i!}h_i((\alpha_i f)|_{Z_i})$ is continuous on the
graded Schwartz space. Here $j_{i!}$ denotes extension by zero. Each
$h_i$ has Nash coefficients on its patch, and all base multipliers
commute with the differential. Thus $dh+hd=1$ on every graded term.
The finite jet projections are onto and the filtration is complete.
Lemma~\ref{gz:complete-filtered-acyclic} now gives acyclicity of the
entire jet quotient, proving the assertion.
\end{proof}

For $j\ge0$ let $V_{(j)}=\bigoplus_{|s|\le j}V_s$, and use the same notation on
the target. Let $G_{(j)}$ be the isometry group of $V_{(j)}$, and let
$\mathcal Y_{(i),(j)}$ be the smooth oscillator on $\Hom(V_{(i)},V'_{(j)})$.
Write $T_j=T|_{V_j}$, extended by zero on the other weights. Since $T$ is
injective, $T^*$ is onto, so $\im T=\im X'$. The neutral raising map
$X':V'_{j-1}\to V'_{j+1}$ is onto for $j\ge0$. It follows that
$T_j:V_j\to V'_{j+1}$ is an isomorphism for those $j$.

Consider a step where the spaces are $V_{(r)},V'_{(r+1)}$, with $r>0$.
Let $U'_{(r+1)}$ be the group of grades at most $-2$ on $V'_{(r+1)}$.
The map to $U'_{(r)}$ that deletes the two extreme blocks has kernel
$U'_{r+1}$. Its Lie algebra $\mathfrak a$ consists of the central subspace
$\mathfrak z'_{r+1}$ of skew-adjoint maps from $V'_{r+1}$ to $V'_{-r-1}$ and
the elements $R-R^*$ for
$R:V'_{r+1}\to V'_{(r-1)}\oplus V'_{-r}$. There is no component from the top
to $V'_r$ because its degree would be $-1$.

Give the two extreme target spaces weights $1,-1$ and the remaining spaces weight zero.
The resulting mixed model is the space of Schwartz functions of
$A\in\Hom(V_{(r)},V'_{r+1})$ with values in $\mathcal Y_{(r),(r)}$.
By \eqref{gz:lowering}, $R-R^*$ acts on this fiber by the infinitesimal
Heisenberg operator of $-RA$. For $Z\in\mathfrak z'_{r+1}$ the action is a
scalar shear. In coordinates $(x,\xi)$ with symplectic form
$\eta(x)-\xi(y)$ on the pair $(x,\xi),(y,\eta)$, a shear
$(x,\xi)\mapsto(x,\xi+B x)$ acts by $f(x)\mapsto\psi(-B(x,x)/2)f(x)$.
This follows by conjugating the translations $f(x)\mapsto f(x+y)$
and the multiplications $f(x)\mapsto\psi(\eta(x))f(x)$.
In these coordinates the $k$-valued form on the matrix space gives
\[
 -B(A,A)=\Omega(ZA,A)=\operatorname{Tr}_k((ZA)^*A)
                   =-\operatorname{Tr}_k(ZAA^*) .
\]
The last equality uses $Z^*=-Z$ and cyclicity of the trace. Applying
$d\psi$ to half this identity gives the infinitesimal multiplier
\[
 -\tfrac12 d\psi(\operatorname{Tr}_k(ZAA^*))=d\psi(\kappa(AA^*,Z)).
\]
Twisting by $\chi_{\gamma'}^{-1}$ changes it to $d\psi(\kappa(AA^*-X',Z))$.
For $r>0$ the character is trivial on this subspace since $Z$ has degree $-2r-2$.

\begin{lemma}\label{gz:remove-deficient}
For $r>0$ the extension by zero from the open set of surjective maps $A$ induces a
quasi-isomorphism on the $\mathfrak a$-chains twisted by $\chi_{\gamma'}^{-1}$.
\end{lemma}
\begin{proof}
If $A$ is deficient in rank, let $P_A$ be orthogonal projection
onto the complement of its image for an auxiliary positive definite
Hermitian form over the division algebra on $V'_{r+1}$. In particular
$P_A$ is division-algebra linear and varies Nash on each constant-rank
stratum. The raising map $X':V'_{r-1}\to V'_{r+1}$ is surjective.
Choose a fixed right inverse $J_0$ and let $R=J_0P_A$, a map into
$V'_{r-1}$. Then $RA=0$ and cyclicity of the trace gives
$\operatorname{Tr}(RX')=\operatorname{Tr}(P_A)$, a positive multiple
of the corank. The operator of $R-R^*$ on the fiber vanishes since it
is the Heisenberg operator of $-RA$. Its character derivative is
$-d\psi(\operatorname{Tr}(P_A))$, since $X'^*=-X'$. For $k=\CC$ replace
$R$ by $iR$ if necessary, forming $iR-(iR)^*$ before differentiating. In every
case $\operatorname{Tr}(P_A)=(\dim_k\mathbb D)\operatorname{corank}_{\mathbb D}(A)$.
Dividing the resulting generator in the complexified Lie algebra by its constant
nonzero character derivative gives a global Nash
section on each fixed-rank stratum. In fact, where the columns of $B$
are a basis selected from the columns of $A$, the projection is
$1-B(B^\dagger B)^{-1}B^\dagger$, with $\dagger$ the auxiliary positive
adjoint. These finitely many formulas agree, and for rank zero $P_A=1$.
The mixed-model operators are polynomial in $A$ with fixed continuous
Schwartz operators on the fiber by \eqref{gz:lowering}. Hence all the
hypotheses of Lemma~\ref{gz:jets} hold. All deficient rank strata
can be removed. Let the open domains be $\{A:\operatorname{rank}A\ge s\}$,
whose consecutive differences are closed smooth rank strata in
the larger open domain. Lemma~\ref{gz:jets} applies to each
in succession. This step does not require regularity of the Gram
equations at deficient rank.
\end{proof}

\subsection{The two regular systems of equations}

Let $N_r$ be the unipotent radical of the source parabolic stabilizing
$V_{-r}$ in $V_{(r)}$. Let $D_r=N_r\rtimes G_{(r-1)}$ and let
$\widetilde D_r\subset\widetilde G_{(r)}$ be its full inverse image on the
source cover for this step. The first system of equations describes an
orbit of $G_{(r)}$, and the second cuts out an affine space over one point
of that orbit.

\begin{lemma}\label{gz:outer-rank}
For $r>0$ the twisted $\mathfrak a$-homology of $\mathcal Y_{(r),(r+1)}$
is concentrated in degree zero, where it is
\[
 \operatorname{ind}_{\widetilde D_r}^{\widetilde G_{(r)}} B_r,
 \qquad
 B_r=\mathcal S\bigl(\Hom(V_{-r},V'_{-r});\mathcal Y_{(r-1),(r)}\bigr).
\]
The fiber action is obtained by restriction at $A=T_r$ and then along
$T_{-r}+\Hom(V_{-r},V'_{-r})$. The covering kernel acts on $B_r$ by the
oscillator character.
\end{lemma}
\begin{proof}
By Lemma~\ref{gz:remove-deficient} it suffices to compute homology on the
open set of surjections. We first work with Schwartz functions on this open set.
Here $A\mapsto AA^*$ is a submersion onto its image in the space of
skew-adjoint maps $V'_{-r-1}\to V'_{r+1}$. Indeed $A^*$ is injective and the
differential sends $B$ to $BA^*+AB^*$.
With opposite Hermitian signs one has $(BA^*)^*=-AB^*$, so for any
skew-adjoint prescribed value $D$ take $BA^*=D/2$ by extending $B$
from $\im A^*$. This gives $AB^*=D/2$ as required. The pairing with
$\mathfrak z'_{r+1}$ is nondegenerate by duality of opposite grades for the real
form $d\psi\circ\kappa$. Lemma~\ref{gz:regular} thus computes central homology
by restriction to $AA^*=0$, in degree zero. This equation says that the
injection $A^*$ has totally isotropic image. Witt extension identifies its
solution space with the orbit of $T_r$. The pointwise stabilizer of the
frame $T_r^*$ on $V_{-r}$ is $N_r\rtimes G_{(r-1)}$.

It remains to compute with the abelian quotient $\mathfrak a/\mathfrak z'_{r+1}$.
At $T_r$ take the polarization in which the variable is
$S\in\Hom(V_{-r},V'_{(r)})$, with values in $\mathcal Y_{(r-1),(r)}$,
as in \cite[(6.50)--(6.52), version~3]{GZ}. The Heisenberg generator $-RT_r$
is in the opposite polarization. Its multiplier uses
$\Omega(S,-RT_r)=-\operatorname{Tr}(RT_rS^*)$.
Since $\kappa(X',R-R^*)=-\operatorname{Tr}(RX')$, the twisted operator is
\begin{equation}\label{gz:affine-frequency}
     S\longmapsto -d\psi\bigl(\operatorname{Tr}(R(T_rS^*-X'))\bigr).
\end{equation}
We use the coordinates and frame restrictions of G\'omez and Zhu, with
both multipliers computed from \eqref{gz:lowering}. In our convention
their untwisted phases are $-\operatorname{Tr}(ZAA^*)/2$ and
$-\operatorname{Tr}(RT_rS^*)$. These carry the opposite signs to the
printed phases in \cite[(6.27), (6.49)--(6.50), version~3]{GZ}.
The Heisenberg parameter is $-RT_r$ as in (6.28) there, whereas (6.50)
uses $RT_r$. The character subtracted in \eqref{gz:affine-frequency}
has phase $-\operatorname{Tr}(RX')$ in the same convention.

Here $T_r$ identifies $V_r$ with $V'_{r+1}$, and $S^*$ ranges over all maps
$V'_{(r)}\to V_r$. The linear parts indexed by a real basis of the $R$-space
are therefore independent. Indeed the trace pairs opposite rectangular matrix
spaces perfectly over $k$, and for $k=\CC$ both $R$ and $iR$ are available
as real directions. Applying $d\psi$ consequently preserves nondegeneracy
over $\RR$.

The equations prescribe $T_rS^*$ on $V'_{(r-1)}\oplus V'_{-r}$.
A particular solution is $S=T_{-r}$ by \eqref{gz:frames}. The free part
of $S^*$ has domain $V'_r$, so the solutions are precisely
$T_{-r}+\Hom(V_{-r},V'_{-r})$. Lemma~\ref{gz:regular} computes the remaining
Koszul homology by restriction. The source action carries this calculation
over the whole orbit of $T_r$. The orbit is the Nash homogeneous space
$G_{(r)}/D_r$, so the orbit map has local Nash sections on a finite Nash open cover
\cite[proof of Proposition~6.7]{CS}.
After transport by these sections the second system is the same fiberwise
Koszul complex on each patch. The oscillator action and its inverse
are tempered in these coordinates by moderate growth. Thus
Proposition~\ref{pre:cs} identifies the resulting spaces with Schwartz
induction and preserves the strict sequences of cycles and boundaries.
Hochschild--Serre for $\mathfrak z'_{r+1}$ now gives homology in degree
zero alone on the open set. The two successive restrictions give a
continuous map onto the induced space with kernel the boundaries.
It is open by the Fr\'echet open mapping theorem.

We return to the whole matrix space $M=\Hom(V_{(r)},V'_{r+1})$.
Let $j:U_{\rm surj}\hookrightarrow M$ be the open inclusion and write
$C_\bullet^{\rm open},C_\bullet$ for the twisted complexes on the two
spaces. Extension by zero induces the isomorphism of
Lemma~\ref{gz:remove-deficient}. In particular for each $f\in C_0$
we can choose $f_{\rm open}\in C_0^{\rm open}$ and $b\in C_1$ with
\[
 f=j_!f_{\rm open}+\partial b .
\]
Let $\operatorname{ev}_{r,g}$ denote the two evaluations at the reference
frame after acting by the source element $g$ on the chosen cover.
At this frame the central multiplier vanishes by $T_rT_r^*=0$ and the remaining multipliers
vanish by \eqref{gz:affine-frequency}. Since $g$ commutes with the twisted
$\mathfrak a$-action, $\operatorname{ev}_{r,g}(\partial b)=0$ for every $g$.
Hence $\operatorname{ev}_{r,g}(f)=\operatorname{ev}_{r,g}(j_!f_{\rm open})$.
In particular these values form a Schwartz section. If $\Phi_{\rm open}$
denotes the isomorphism from $H_0(C_\bullet^{\rm open})$ just constructed,
the full evaluation of \cite[Lemma~6.6]{GZ} is the composite
\[
 C_0\longrightarrow H_0(C_\bullet)
 \xrightarrow{\,H_0(j_!)^{-1}\,} H_0(C_\bullet^{\rm open})
 \xrightarrow{\,\Phi_{\rm open}\,}
 \operatorname{ind}_{\widetilde D_r}^{\widetilde G_{(r)}}B_r.
\]
The middle arrow is a homeomorphism by Lemma~\ref{pre:strict}. This proves
continuity and the quotient topology without restricting a general Schwartz
function on $M$ to a Schwartz function on $U_{\rm surj}$.
\end{proof}

\begin{proposition}\label{gz:J}
For an injective frame as in \eqref{gz:frames}, the continuous complex
$C_\bullet(\mathfrak u';\omega^\infty\otimes\chi_{\gamma'}^{-1})$ has
homology concentrated in degree zero. Its augmentation in that degree is
the successive frame evaluation of \cite[Proposition~6.5]{GZ}, and all
boundary images are closed.
\end{proposition}
\begin{proof}
We induct on the largest nonnegative source weight $r$, skipping empty
extreme blocks. For $r=0$ the group is abelian and the equation is
$AA^*=X'|_{V'_{-1}}$. The right side is invertible, so every solution
is surjective. The differential computation of Lemma~\ref{gz:outer-rank}
and Lemma~\ref{gz:regular} give a strict augmentation by restriction.
If $V'=V'_{(0)}$, there are no target nilpotent directions.

For $r>0$ apply Lemma~\ref{gz:outer-rank} to the ideal
$\mathfrak a=\operatorname{Lie}(U'_{r+1})$. Let
$\mathfrak v=\operatorname{Lie}(U'_{(r)})_{\CC}$, with $\chi_r$ the
restriction of $\chi_{\gamma'}$ to $U'_{(r)}$. This group commutes
with the source. It fixes $T_{-r}+S$ pointwise for
$S\in\Hom(V_{-r},V'_{-r})$, since every element of its Lie algebra
lowers weights by at least two and the image lies in
$V'_{-r+1}\oplus V'_{-r}$. Its substitution on the full argument
space has determinant one by unipotence. Thus it acts on $B_r$ through
the smaller oscillator alone, as in \cite[(6.54), version~3]{GZ}.

To specify the smaller neutral grading, retain $H'$ on the middle
interval of each string and project the raising operator to that
interval. Complete these two operators to a new triple. Indeed, on a
retained string of length $m$ with projected raising blocks
$v_i\mapsto v_{i-1}$ for $2\le i\le m$,
let the new lowering operator send $v_i$ to $i(m-i)v_{i+1}$ for $i<m$
and kill $v_m$. The bracket of the raising and lowering operators has eigenvalues
$m+1-2i$. The coefficients at $i$ and $m-i$ are equal, so the new
lowering operator is skew-adjoint. The form pairs opposite weights
on strings of the same original length and the successive pairings in this
basis differ by a minus sign by skew-adjointness of the raising operator.
Thus the new triple has the grading and raising blocks used in $\mathfrak v$
and $\chi_r$. Truncating the source strings in the same way preserves the
frame identities, since $T$ and $T^*$ raise weight
by one and each product that stays in the retained interval factors
through a retained weight in the other space.

Let $B_r^\circ=B_r\otimes\chi_r^{-1}$. Taking the exterior factors
inside a section gives the isomorphism of complexes
\[
 C_\bullet\bigl(\mathfrak v;
       \operatorname{ind}_{\widetilde D_r}^{\widetilde G_{(r)}}B_r^\circ\bigr)
 \simeq
 \operatorname{ind}_{\widetilde D_r}^{\widetilde G_{(r)}}
               C_\bullet(\mathfrak v;B_r^\circ),
 \qquad \xi\otimes F\longmapsto \bigl[g\mapsto\xi\otimes F(g)\bigr].
\]
It is bicontinuous because the exterior powers are finite dimensional.
The brackets and the fiber operators both act pointwise. Before induction
the complex on the right, as a complex of spaces, is
\[
 \mathcal S(\Hom(V_{-r},V'_{-r}))\widehat\otimes
 C_\bullet(\mathfrak v;\mathcal Y_{(r-1),(r)}\otimes\chi_r^{-1}).
\]
By induction the smaller complex has a strict augmentation and zero
positive homology. Tensoring by the nuclear Schwartz space preserves
these properties by Lemma~\ref{pre:nuclear-tensor}. For the resulting
complex $C_\bullet$ with cycles $Z_q$ and boundaries $B_q^{\rm bd}$,
the sequences
\[
 0\to Z_q\to C_q\to B_{q-1}^{\rm bd}\to0,\qquad
 0\to B_q^{\rm bd}\to Z_q\to H_q(C_\bullet)\to0
\]
are strict and $\widetilde D_r$-equivariant. Proposition~\ref{pre:cs}
preserves them under induction. Thus the residual chains also have
homology only in degree zero, with the induced quotient topology.
Hochschild--Serre for $\mathfrak a$ proves the assertion in every degree.

The degree-zero identifications are the successive frame restrictions
from \cite[Proposition~6.5]{GZ}. At the identity of the inducing group
these restrictions evaluate the positive-weight variables at $T$. Indeed the first
variable at each step has positive weight and the second has nonnegative weight,
with only $\Hom(V_{-r},V'_{-r})$ of weight zero. Equation~\eqref{gz:frame-frequency}
therefore gives both Heisenberg actions. For the source action on the frame
fiber, retain the phase in \cite[(6.34)]{GZ}. For a central source
generator $Z$ at the $r$th step it is
$\psi(\operatorname{Tr}((T_{-r}+S)^*(T_{-r}+S)Z)/2)$.
Here $S$ has weight zero and $T_{-r}$ has weight one.
As $Z$ has weight $-2r$, the terms involving $S$ have negative weight and
zero trace. For $r>1$ the other term vanishes as well, while for $r=1$ it is
$\psi(\operatorname{Tr}(XZ)/2)=\chi_\gamma(\exp Z)^{-1}$.
This gives the inverse source central character also in the
degree-$-2$ centre at that step. Since this augmentation has closed
kernel, the degree-zero quotient and all positive boundary images
are closed.
\end{proof}

Before passing from $U'$ to $N'$, we describe the action on the quotient.
Let $\mathfrak u'_{\chi_{\gamma'}}\omega^\infty$ be the span of
$(d\omega(Z)-d\chi_{\gamma'}(Z))v$ for $Z\in\mathfrak u'$ and $v\in\omega^\infty$.
Let
\begin{equation}\label{gz:target-U-quotient}
 Q_{\gamma'}=\omega^\infty/\mathfrak u'_{\chi_{\gamma'}}\omega^\infty
   =H_0(\mathfrak u';\omega^\infty\otimes\chi_{\gamma'}^{-1}).
\end{equation}
Since $[\mathfrak n',\mathfrak u']$ has grades at most $-3$, conjugation by
$N'$ preserves $\chi_{\gamma'}$. Thus $n'[v]=[\omega(n')v]$ defines an $N'$-action
on $Q_{\gamma'}$. In this action $u'[v]=\chi_{\gamma'}(u')[v]$ for $u'\in U'$.
Indeed, for $u'=\exp Z$, integrating the derivative of
$e^{-s\,d\chi_{\gamma'}(Z)}\omega(\exp sZ)v$ gives
\[
 \chi_{\gamma'}(u')^{-1}\omega(u')v-v
   =(d\omega(Z)-d\chi_{\gamma'}(Z))
        \int_0^1e^{-s\,d\chi_{\gamma'}(Z)}\omega(\exp sZ)v\,ds .
\]
Only the character on $U'$ enters \eqref{gz:target-U-quotient}. When
$\mathfrak g'_{-1}\ne0$, the form
$(R,S)\mapsto d\chi_{\gamma'}([R,S])=2\pi i\langle X',[R,S]\rangle$
on this grade is nondegenerate by the neutral grading.
Hence $\chi_{\gamma'}$ cannot extend to a character of $N'$ in this case.

Whenever the twisted $\mathfrak u'$-chains have closed boundaries,
Lemma~\ref{pre:nuclear-tensor} gives
\[
 H_0(\mathfrak u';\omega^\infty\widehat\otimes S_{\gamma'}^\vee)
    \simeq Q_{\gamma'}\widehat\otimes S_{\gamma'}^\vee .
\]
Indeed $S_{\gamma'}^\vee$ is nuclear and $U'$ acts on it by
$\chi_{\gamma'}^{-1}$. The map sends $[v\otimes s]$ to $[v]\otimes s$.
It intertwines the $N'$-actions, and the two $U'$-characters cancel on the
right. This diagonal action therefore factors through $N'/U'$. Its differential
is the quotient action in the Hochschild--Serre sequence.

\begin{theorem}\label{gz:derived-thm}
Let $T$ be an injective frame satisfying \eqref{gz:frames}. For a smooth nuclear
Fr\'echet source coefficient $E$ of moderate growth with matching genuine character,
the joint complex \eqref{eq:joint-chains} has a natural comparison
\[
 D_{\gamma'}(E)\simeq C_\bullet(\mathfrak n;S_{\check\gamma}\widehat\otimes E|_N).
\]
If $E$ is Casselman--Wallach, the degree-$j$ homology on the right is
$\operatorname{Wh}_{X'}(Z_j(E))$.
\end{theorem}
\begin{proof}
Proposition~\ref{gz:J} gives strictness and vanishing in positive degrees for
the twisted $\mathfrak u'$-chains. Tensoring with the nuclear space
$S_{\gamma'}^\vee$ preserves both properties by Lemma~\ref{pre:nuclear-tensor}.
The only remaining coefficient in Hochschild--Serre is therefore
$Q_{\gamma'}\widehat\otimes S_{\gamma'}^\vee$. To identify $Q_{\gamma'}$ let
$W_0=\bigoplus_i\Hom(V_i,V'_i)$.
The map $(R,R')\mapsto TR-R'T$ identifies the source space of grade $-1$
with opposite form and the target space of grade $-1$ with the two orthogonal
symplectic summands of $W_0$ \cite[Lemma~5.8]{GZ}. Formula~\eqref{gz:frame-frequency}
therefore gives the fiber $S_{\check\gamma}\widehat\otimes S_{\gamma'}$.
Thus, as in \cite[Lemma~6.1 and Proposition~6.5]{GZ},
\[
 Q_{\gamma'}
 \simeq \operatorname{ind}_{\widetilde N}^{\widetilde G}
           (S_{\check\gamma}\widehat\otimes S_{\gamma'}),
 \qquad \widetilde N=CN .
\]
Here $C$ acts by the ambient oscillator character. Formula~\eqref{gz:frame-frequency}
gives the $N'$-action on the second factor at the identity, and hence at every
point since $N'$ commutes with $\widetilde G$. On tensoring with
$S_{\gamma'}^\vee$, Proposition~\ref{pre:cs} moves this nuclear factor into
the fiber. The diagonal action described after \eqref{gz:target-U-quotient}
is now an action of the vector group $N'/U'$. In a polarization of its
symplectic vector space, $S_{\gamma'}\widehat\otimes S_{\gamma'}^\vee$
consists of Schwartz functions $f(x,y)$. One Lagrangian acts by simultaneous
translation of $x,y$ and the other by multiplication by the character
of $x-y$ for the complementary translations. Change variables
to $(x+y)/2,x-y$ and apply Fourier transform in the second
variable. The action becomes regular translation on the
whole vector group, and its Chevalley--Eilenberg complex augments
by integration, with no positive-degree homology. This follows
also by Fourier transform in all variables and evaluation at
zero in Lemma~\ref{gz:regular}. The invariant pairing of the two Heisenberg
representations fixes the normalization of the augmentation. When
$\mathfrak g'_{-1}=0$ the vector group is trivial and the pairing is the product
of the two lines. The remaining fiber $S_{\check\gamma}$ is nuclear. Tensoring
with it preserves the strict augmentation, and taking the finite exterior
powers inside the sections as in Proposition~\ref{gz:J} shows that Schwartz
induction preserves it by Proposition~\ref{pre:cs}. Thus Hochschild--Serre
gives $\operatorname{ind}_{\widetilde N}^{\widetilde G}S_{\check\gamma}$
in degree zero and no higher homology. The map from degree zero is the
continuous composite of frame evaluation and the invariant pairing.
Its kernel, the space of boundaries, is therefore closed.

Since $E$ is nuclear, the strict sequences of cycles and boundaries remain
strict after tensoring with $E$ by Lemma~\ref{pre:nuclear-tensor}. The tensor identity
of Proposition~\ref{pre:cs} moves $E$ into the inducing fiber, where the two
characters of $C$ cancel. Thus the sections descend to $N\backslash G$ with coefficient
$S_{\check\gamma}\widehat\otimes E|_N$. Relative source chains commute with the
comparison, since compact invariants are exact and the wedge
factors are finite dimensional. The groups $G,N$ are unimodular,
so Proposition~\ref{joint:descent} gives the displayed comparison with
$\delta_{G/N}=1$. The last assertion follows from Proposition~\ref{thm:joint-edge}.
\end{proof}

\subsection{Descent with a nondegenerate kernel}

We first recall the two geometric facts that specify the residual pair. A frame
with nondegenerate kernel exists for every target triple in the moment-map image.

\begin{proposition}\label{gz:lift-exists}
Let $\gamma'$ be a neutral triple with $X'=AA^*$ for some $A:V\to V'$.
There are a neutral source triple $\gamma$ and a map $T$ satisfying
\eqref{gz:frames} with nondegenerate kernel.
\end{proposition}
\begin{proof}
\cite[Proposition~3.2.4, version~2]{ZhuNotes}.
\end{proof}

Fix such a frame. Let $V_*=\ker T$ and let $V'_*$ be the sum of the
trivial $\gamma'$-summands in $V'$. The group $L=\operatorname{Isom}(V_*)$
acts by the identity on $V_*^\perp$. Since $\ker T$ is $H$-stable and
contained in $\ker X$, all its weights are nonnegative. The form pairs
opposite weights and is nondegenerate on $\ker T$, so $V_*\subseteq V_0$.
A weight-zero vector killed by $X$ generates a trivial summand. Thus $L$
centralizes the triple and normalizes $N$.

The stabilizer of the individual map $T$ in $G$ is $L$. The subgroup
$J=N\rtimes L$ arises from the successive stabilizers of the graded frames in
the mixed oscillator model. Its unipotent radical acts on the resulting fiber
through the source Heisenberg representation.

Indeed, if $Tg=T$, taking adjoints gives $g^{-1}T^*=T^*$. Thus $g$ fixes
$\im T^*=V_*^\perp$ pointwise. In the orthogonal decomposition
$V=V_*\oplus V_*^\perp$ it follows that $g\in L$. Conversely every $l\in L$
satisfies $Tl=T$. Let $P^-=N\rtimes Z_G(H)$ be the parabolic preserving the
filtration by $\bigoplus_{j\le i}V_j$, and let
$\gr:P^-\to Z_G(H)$ be its action on the successive quotients, identified
with the weight spaces. This Levi projection has kernel $N$. Since
$L\subseteq Z_G(H)$, we obtain
\begin{equation}\label{gz:graded-stabilizer}
 \operatorname{Stab}_G(T)=L,\qquad
 J=\{g\in P^-:T\gr(g)=T\}=\gr^{-1}(L)=N\rtimes L .
\end{equation}

For example, take $(G,G')=(\operatorname{Sp}_2(\RR),\operatorname O(2,1))$
with form matrices $J_0,Q$ and map $T$ given by
\[
 J_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 Q=\begin{pmatrix}0&0&-1\\0&1&0\\-1&0&0\end{pmatrix},\qquad
 T=\begin{pmatrix}1&0\\0&1\\0&0\end{pmatrix}.
\]
Then $T^*=J_0^{-1}T^tQ=\left(\begin{smallmatrix}0&-1&0\\0&0&-1\end{smallmatrix}\right)$,
so $T^*T=-E_{12}$ and $TT^*=-E_{12}-E_{23}$. The neutral elements
$H=\operatorname{diag}(1,-1)$ and $H'=\operatorname{diag}(2,0,-2)$ give
\eqref{gz:frames}. Here $L=1$, whereas $N$ consists of the matrices
$n_s=\left(\begin{smallmatrix}1&0\\s&1\end{smallmatrix}\right)$ for $s\in\RR$.
For $s\ne0$ we have $Tn_s\ne T$ and $T\gr(n_s)=T$.

Returning to the general frame, let
\[
 W_{00}=\bigoplus_j\Hom(V_j,V'_j),\qquad
 W_\mathrm{res}=\Hom(V_*,V'_*).
\]
Both spaces carry the restricted symplectic form. The former is the weight-zero
space for the grading by target weight minus source weight.

\begin{lemma}\label{gz:orthogonal-sum}
For a frame as in Proposition~\ref{gz:lift-exists}, the map
$(R,R')\mapsto TR+R'T$ embeds $-\mathfrak g_{-1}\oplus\mathfrak g'_{-1}$
symplectically into $W_{00}$ with orthogonal complement $W_\mathrm{res}$.
Here the minus sign reverses the source symplectic form.
\end{lemma}
\begin{proof}
\cite[Lemma~3.13, version~2]{CZ19} and \cite[Lemma~3.3.3, version~2]{ZhuNotes}.
\end{proof}

Let $\mathcal Y_{00}$ be the smooth oscillator on $W_{00}$. Let
$\mathcal Y_{\mathrm{src}}$ be the oscillator on the symplectic complement of
$\mathfrak g'_{-1}T$ in $W_{00}$. Give it the action of $\widetilde J$ obtained
by evaluation of the mixed oscillator at $T$. This includes a scalar coming
from the positive-weight coordinates. We compute the scalar explicitly in
\eqref{gz:actual-frame-L-action}.

\begin{theorem}\label{gz:noninj}
Let $T$ be a frame as in Proposition~\ref{gz:lift-exists} and let $E$ be a smooth
nuclear Fr\'echet source coefficient of moderate growth with matching genuine
character. There is a natural comparison
\[
 D_{\gamma'}(E)\simeq
 C_\bullet(\mathfrak j,K_L;\mathcal Y_{\mathrm{src}}\widehat\otimes E|_J)
\]
for a maximal compact subgroup $K_L$ of $L$. As a space,
$\mathcal Y_{\mathrm{src}}$ is the completed tensor product of
$S_{\check\gamma}$ and the oscillator on $W_\mathrm{res}$. The group $N$ acts
on the first factor only. On the two symplectic summands, $L$ acts respectively
by its action on the source Heisenberg space and by its action on $W_\mathrm{res}$.
The tensor action on the cover includes the frame evaluation scalar.
For a Casselman--Wallach coefficient, Proposition~\ref{thm:joint-edge}
identifies this homology with the Whittaker quotients of the individual
theta homology groups.
\end{theorem}

\begin{proof}
The nondegeneracy of $V_*$ gives
$V=\ker T\oplus\im T^*$ and hence $\im T=\im TT^*=\im X'$.
Since $V_*\subseteq V_0$, each $T_j$ with $j\ne0$ is injective.
The raising maps of the target triple are surjective onto $V'_{j+1}$ for
$j\ge0$. Consequently each $T_j$ for $j>0$ is an isomorphism onto
$V'_{j+1}$ and $T_0:V_0\to V'_1$ is onto. The two equations at each positive
step of Lemma~\ref{gz:outer-rank} use only the blocks $T_r,T_{-r}$.
The same proof therefore applies up to the terminal map $T_0$, as in
\cite[(3.4.9)--(3.4.13), version~2]{ZhuNotes}. Let
$\mathcal X=\{A:V_0\to V'_1\mid AA^*=X'|_{V'_{-1}}\}$.
Since $X':V'_{-1}\to V'_1$ is invertible, every $A\in\mathcal X$ is surjective.
The differential calculation of Lemma~\ref{gz:outer-rank} gives regularity at $A$.
For $v',w'\in V'_{-1}$ we have
\[
 \langle A^*v',A^*w'\rangle_V=\langle X'v',w'\rangle_{V'}
                         =\langle T_0^*v',T_0^*w'\rangle_V .
\]
The middle pairing is nondegenerate, so $T_0^*v'\mapsto A^*v'$ is an isometry
between nondegenerate subspaces of $V_0$. Witt extension gives a single
$G_{(0)}$-orbit. The stabilizer of $T_0$ fixes $\im T_0^*$ pointwise and acts
on its orthogonal complement $V_*$ as $L$. The two parametrizations
\[
 L\backslash G_{(0)}\longrightarrow\mathcal X,\quad Lg\longmapsto T_0g,
 \qquad
 G_{(0)}/L\longrightarrow\mathcal X,\quad gL\longmapsto T_0g^{-1}
\]
correspond under $Lg\mapsto g^{-1}L$. We use the first for induction.
Indeed, the substitution by a source lift $g$ evaluates the argument at
$T_0\bar g$, where $\bar g$ denotes its projection to $G_{(0)}$. Thus
$f_0(g)=(\omega_{(0),(1)}(g)f)(T_0)$ satisfies
$f_0(lg)=\sigma_0(l)f_0(g)$ for $l\in\widetilde L$, with $\sigma_0$ the
action on the fiber $\mathcal Y_{(0),(0)}$ at $T_0$. This is the Schwartz
induction from $\widetilde L$ in
\cite[p.~28, following (3.4.13), version~2]{ZhuNotes}.

We now identify the successive inducing subgroups. Let $N_{(r)}$ be the
negative-grade subgroup of $G_{(r)}$. At each nonempty outer step $r>0$,
the first restriction has stabilizer $D_r=N_r\rtimes G_{(r-1)}$ by
Lemma~\ref{gz:outer-rank}. It fixes the frame $T_r^*$ in $V_{-r}$ pointwise
and acts on $V_{-r}^{\perp}/V_{-r}\simeq V_{(r-1)}$, where the perpendicular
is taken in $V_{(r)}$. The kernel of this action is $N_r$. Its off-diagonal
blocks lower weights. Conversely every element of $N_{(r)}$ fixes $V_{-r}$
pointwise and acts on this quotient through $N_{(r-1)}$. Thus
\[
 N_{(r)}=N_r\rtimes N_{(r-1)},\qquad
 \{g\in D_r:\bar g\in N_{(r-1)}\rtimes L\}=N_{(r)}\rtimes L ,
\]
where $\bar g$ denotes the action on the quotient. Starting with $L$ at
$r=0$ gives precisely $J$ in \eqref{gz:graded-stabilizer}.

For the fiber action, take the full inverse image $\widetilde D_r$ and
restrict to the inverse image of $G_{(r-1)}$. Take compatible lifts on
$\Hom(V_{(r-1)},V'_{(r)})$ and its symplectic complement with product the
given ambient lift. On the first space the action is that of the smaller
oscillator. On the complement it is a polarized substitution fixing the
evaluated frame, with its scalar. Changing both signs leaves the product
unchanged. Thus the tensor action uses the ambient inverse image of the
subgroup at each step. At the identity of the remaining frames the joint
evaluation of the positive-weight variables is $\ev_T$. For a lowering
operator $R-R^*$ in the first radical, \eqref{gz:frame-frequency} gives the
linear action of $T(R-R^*)_{-1}$ and the scalar of the grade-$-2$ component.
In particular the central generator $Z$ of $\mathfrak n_r$ has grade $-2r$.
Its phase is trivial for $r>1$ and is
$\psi(\operatorname{Tr}(XZ)/2)=\chi_\gamma(\exp Z)^{-1}$ for $r=1$.
Thus $N_r$ acts on $\mathcal Y_{00}$ through the source Heisenberg group
with inverse central character. This uses $T^*T=X$ and holds even when
$T_0$ has a kernel.

For a lift $g$ of an element of $G_{(r-1)}$ and $n\in N_r$, the equality
$gn=(gng^{-1})g$ shows that $n$ acts on the value of a section at $g$
by the fiber operator of $gng^{-1}$. This is precisely the action on
induction from the full inverse image of $N_r\rtimes(N_{(r-1)}\rtimes L)$
to $\widetilde D_r$.
On the terminal fiber an element $l\in L$
fixes $T_0$ and all higher frames. The ambient oscillator operator at
evaluation is the product of the oscillator on $W_{00}$ and the
scalar on the evaluated variables. The latter scalar is given in
\eqref{gz:actual-frame-L-action}.
For induction in stages a section $f$ with values in sections gives
$F(g)=f(g)(1)$, with inverse $f(g)(h)=F(hg)$
\cite[Proposition~7.2]{CS}. As in Proposition~\ref{gz:J}, all the restrictions
are strict and all positive twisted $\mathfrak u'$-homology vanishes. Applying
the section maps at each level gives
\[
 Q_{\gamma'}
   \simeq\operatorname{ind}_{\widetilde J}^{\widetilde G}\mathcal Y_{00},
 \qquad J=N\rtimes L .
\]
This agrees with \cite[Proposition~3.8, version~2]{CZ19}.
The model in \cite[Remark~3.4.3(b) and (3.4.16), version~2]{ZhuNotes}
is written over $N\backslash\widetilde G$. In our notation
$\operatorname{Lie}(N)_{\CC}=\bigoplus_{j<0}\mathfrak g_j$ and $L\subseteq Z_G(H)$.
Thus $\log N$ contains no nonzero vector fixed by $H$ and $L\cap N=\{1\}$.
The terminal condition $f_0(lg)=\sigma_0(l)f_0(g)$ is preserved by every
map $F(g)=f(g)(1)$ in induction in stages. We impose the Schwartz
condition on $\widetilde J\backslash\widetilde G$. The pullback to
$N\backslash\widetilde G$ is a smooth $\widetilde L$-equivariant section.
It need not decay along the $L$-fibers. For example, if $X'=0$ then
$\im T=\im X'=0$,
$N=1$ and $L=G$. Evaluation at the identity identifies
$\operatorname{ind}_{\widetilde G}^{\widetilde G}\mathcal Y_{00}$
with the original oscillator. The pullback of $v$ is $g\mapsto\omega(g)v$,
whose Hilbert norm is constant.

The source and target Heisenberg actions on $W_{00}$ come from
$(R,R')\mapsto TR-R'T$ in \eqref{gz:frame-frequency}. Changing the
target sign by parity leaves the symplectic subspace unchanged.
Lemma~\ref{gz:orthogonal-sum} gives the two oscillator factors and their
symplectic complement $W_\mathrm{res}$. The orthogonality with
$W_\mathrm{res}$ can also be seen directly. The map $TR$ has image in
$\operatorname{im} X'$, orthogonal to $V'_*$, and $R'T$ vanishes
on $V_*$. Thus source $N$ acts trivially on the residual oscillator.
For $l\in L$ we have
$TRl^{-1}=T\operatorname{Ad}(l)R$ and $R'Tl^{-1}=R'T$.
It follows that $L$ acts on the source Heisenberg summand through
its adjoint action and fixes the target Heisenberg summand.
On $Q_{\gamma'}$ the target $N'$ acts through the oscillator on
$\mathfrak g'_{-1}T$, with $U'$ acting by $\chi_{\gamma'}$. Since the
twisted boundaries are closed, the $\mathfrak u'$-homology after tensoring
with $S_{\gamma'}^\vee$ is $Q_{\gamma'}\widehat\otimes S_{\gamma'}^\vee$
in degree zero alone, as explained after \eqref{gz:target-U-quotient}.
The diagonal $N'/U'$-action on the paired oscillators is the translation
action of Theorem~\ref{gz:derived-thm}. On the graded fiber $N$ acts
through the source Heisenberg group, while $L$ fixes the target summand
pointwise. We can therefore take the identity lift on the target factor
and include the ambient sign in the action on $\mathcal Y_{\mathrm{src}}$.
The invariant pairing is then
$\widetilde J$-equivariant.
The same strict augmentation therefore leaves the $\widetilde J$-coefficient
$\mathcal Y_{\mathrm{src}}$ in degree zero.

Finally $J$ is unimodular. The group $N$ is unipotent and $L$ is
reductive and unimodular. Among the graded blocks of
$\mathfrak n$, the only nontrivial $L$-action is on blocks between
a nonzero grade and $V_*\subset V_0$, with their paired adjoints.
Their absolute determinant is one because $L$ preserves the
form on $V_*$. Thus the semidirect modular character is trivial.
Since $E$ is nuclear, the tensor identity of Proposition~\ref{pre:cs} moves
$E$ into the inducing fiber, where the characters of $C$ cancel. Both $J$
and $G$ are unimodular, so
Proposition~\ref{joint:descent} gives the asserted relative chains on $J$
with no further character.
\end{proof}

\begin{corollary}\label{gz:outside}
If $X'$ is outside the image of $A\mapsto AA^*$, the joint derived
Whittaker complex is acyclic.
\end{corollary}
\begin{proof}
The outer-ideal computation can start with the target grading alone,
as in \cite[Remark~3.4.11]{ZhuNotes}. Let $r+1>1$ be its highest
weight. At deficient rank the same generator with $R=J_0P_A$ contracts
the jets, since the argument uses only surjectivity of
$X':V'_{r-1}\to V'_{r+1}$. At full rank the Gram equations
either have no solution, giving an acyclic Koszul complex, or
give a surjective null map. By Witt extension choose a representative
of the latter with a hyperbolic source frame $V_{-r}\oplus V_r$ and let
$T_r:V_r\to V'_{r+1}$ be its invertible block. Its orthogonal
complement becomes the source of the next step. The independent
linear equations in the second polarization give either an empty
fiber or the particular block
$T_{-r}:V_{-r}\to V'_{-r+1}$, with
$T_rT_{-r}^*=X'|_{V'_{r-1}}$. In \cite[Lemma~6.7]{GZ} the only
shift of the retained variable for a generator $R'$ of the next
target group is $R'^*T_{-r}$. For a generator in the next $U'$,
the range of $R'$ excludes $V'_{r-1}$, whose contribution has
degree $-1$. Hence $R'^*$ kills $\operatorname{im}(T_{-r})
\subset V'_{-r+1}$. The next $U'$ acts only on the smaller
oscillator. On each truncated string keep the grading and the surviving
raising blocks, and choose the lowering operator anew by the formula in
the proof of Proposition~\ref{gz:J}. The original lowering coefficients
need not survive truncation. For example, in the middle two places of a
string of length four the coefficient $4$ becomes $1$. Induct on the
highest target weight, skipping vacant slots. At the final step
$T_0T_0^*=X'|_{V'_{-1}}$, so again the level is regular when
nonempty because the right side is invertible.

If at any stage the fiber is empty, the corresponding outer
twisted complex is acyclic, and the iterated
Hochschild--Serre sequence proves the assertion. Otherwise
take the direct sum of the blocks $T_j$. The equations
$T_jT_{-j}^*=X'|_{V'_{j-1}}$ for $j>0$ and the final $T_0$
equation give all nonnegative steps of $TT^*=X'$. The negative
steps are their adjoints, since both sides are skew-adjoint.
This contradicts the assumption on $X'$. The acyclic twisted
$\mathfrak u'$-complex has closed boundaries since its boundaries are
cycles. Tensoring with the nuclear $S_{\gamma'}^\vee$ preserves acyclicity
by Lemma~\ref{pre:nuclear-tensor}. Hochschild--Serre for
$\mathfrak u'\subseteq\mathfrak n'$ and Proposition~\ref{joint:descent}
then give the assertion for the joint complex.
\end{proof}

\subsection{Residual theta homology}

\begin{theorem}\label{gz:residual-theta-factor}
Let $E$ be a Casselman--Wallach source coefficient with matching genuine
character and assume $X'$ is in the real moment-map image. Retain the descended data of
Theorem~\ref{gz:noninj}. On the compatible cover of $L$ define
$W_\gamma(E)=H_0(\mathfrak n;S_{\check\gamma}\widehat\otimes E)$,
with the compatible action from the source Heisenberg factor including
the frame evaluation scalar in \eqref{gz:actual-frame-L-action}.
This is a nuclear Fr\'echet representation of moderate growth. There is a natural
quasi-isomorphism
\[
 D_{\gamma'}(E)\simeq C_\bullet\bigl(\mathfrak l,K_L;
                  \omega_{\mathrm{res}}^\infty\widehat\otimes W_\gamma(E)\bigr).
\]
In particular its homology in degree $j$ is the residual Schwartz theta
homology $H_j^{\mathcal S}(L;\omega_{\mathrm{res}}^\infty\widehat\otimes W_\gamma(E))$
with the genuine actions prescribed by the descent.
\end{theorem}

\begin{proof}
Theorem~\ref{gz:noninj} identifies the joint complex with the relative
complex for $J=N\rtimes L$. Let $B=\omega_{\mathrm{res}}^\infty$.
The Lie algebra splitting and $K_L\subseteq L$ identify the latter with
\[
 \operatorname{Tot}C_\bullet\bigl(\mathfrak l,K_L;
       B\widehat\otimes C_\bullet(\mathfrak n;S_{\check\gamma}\widehat\otimes E)\bigr).
\]
In the exterior factorization the bracket of two source negative-grade
vectors remains in $\mathfrak n$, and the bracket of two Levi vectors
remains in $\mathfrak l$. Brackets involving both act on the
$\mathfrak n$-chains by the Levi action, including its action on their
exterior factors. Since $N$ acts trivially on $B$, these are precisely the
two differentials in the displayed total complex.

Apply Theorem~\ref{gz:whittaker-exact}
to the neutral source triple $\gamma$ with the inverse frequency on its
Heisenberg factor. The augmentation of the inner complex to $W_\gamma(E)$ in
degree zero is equivariant on the compatible cover of $L$ and has strictly
acyclic kernel. Its quotient is nuclear Fr\'echet since the boundaries are closed.
The action is smooth because the orbit map of a lift descends to the orbit map of
that vector. Moderate growth follows by taking quotient seminorms in
the growth estimates for the tensor representation on
$S_{\check\gamma}\widehat\otimes E$.

On a common cover of $L$, the ambient lift is the product of the
positive-weight lift, the source Heisenberg lift, and the residual lift.
The kernel signs on these three factors act on $E|_L$ by their product.
The first sign also acts on the frame scalar and the second sign also
acts on the source Heisenberg oscillator. They cancel in $W_\gamma(E)$.
Thus $W_\gamma(E)$ descends to the residual cover, where it is genuine.
The residual oscillator is genuine on the same cover, so the combined
coefficient descends to $L$.

The space $B$ is nuclear Fr\'echet, so completed tensoring preserves the
strictly acyclic kernel. Each relative chain term applies a finite
exterior factor and takes compact invariants, which preserve exactness
by averaging. Hence the augmentation induces a quasi-isomorphism on the
bounded total complexes. The relative homology on the resulting complex
is Schwartz homology by \cite[Theorem~7.7, version~2]{CS}.
\end{proof}

\begin{corollary}\label{gz:height-transfer}
Let $\gamma'$ be a neutral target triple for an ordered real type I
dual pair. Let $E$ be a Casselman--Wallach source coefficient with
matching genuine character and let
$Z_j=H_j^{\mathcal S}(G;\omega^\infty\widehat\otimes E)$. If $X'$ lies in
the real moment-map image, use the descended data $\gamma,J,K_L$ and the
residual oscillator of Theorem~\ref{gz:noninj}. Let $W_\gamma(E)$ be the
source Whittaker quotient of Theorem~\ref{gz:residual-theta-factor}. For every
$j$ the edge map
gives
\[
 H_0(\mathfrak n';Z_j\widehat\otimes S_{\gamma'}^\vee)
 \simeq
 H_j^{\mathcal S}(L;\omega_{\mathrm{res}}^\infty\widehat\otimes W_\gamma(E)).
\]
For $X'$ outside the image, the Whittaker quotient vanishes for every $j$.
\end{corollary}
\begin{proof}
Proposition~\ref{thm:joint-edge} identifies the Whittaker quotient with
$H_j(D_{\gamma'}(E))$. In the moment-map image, apply
Theorem~\ref{gz:residual-theta-factor}. Outside the image, apply
Corollary~\ref{gz:outside}.
\end{proof}

\subsection{The action of the target triple centralizer}

We now keep track of an element of the target that preserves the triple.
The element can move the chosen frame $T$. A compensating source isometry
brings $T$ back, and a factor from the positive-weight part of the oscillator
remains after evaluation.

Retain the frame $T$ and its compatible triples $\gamma=(X,H,Y)$ and
$\gamma'=(X',H',Y')$ of Theorem~\ref{gz:noninj}. Let $C'=Z_{G'}(\gamma')$,
$V_* = \ker T$, and $V'_*$ be the target trivial summand of the triple.
Let $W_d$ consist of the maps carrying $V_j$ to $V'_{j+d}$ for each $j$,
and let $W_+=\bigoplus_{d>0}W_d$, $W_-=\bigoplus_{d<0}W_d$.
The symplectic space $W_+\oplus W_-$ is polarized by $W_+$ and $W_-$.
In $W_0$ write $W_s=T\mathfrak g_{-1}$,
$W_t=\mathfrak g'_{-1}T$, and $W_r=\Hom(V_*,V'_*)$. By the symplectic
decomposition used in Theorem~\ref{gz:noninj},
$W_0=W_s\oplus W_t\oplus W_r$ orthogonally. Here $W_s$ carries the opposite
source form and $W_t$ the target form.

For $c'\in C'$ let $k=\alpha_T(c')$ act on $V_*^\perp$ by $T^{-1}c'T$
and by the identity on $V_*$. The map is defined since
$\operatorname{im}T=\operatorname{im}X'$ is $C'$-stable. On $V_*^\perp$,
the identity $kT^*=T^*c'$ follows by applying $T$ and using $X'c'=c'X'$.
For $v',w'\in V'$ it follows that
$\langle kT^*v',kT^*w'\rangle_V=\langle T^*v',T^*w'\rangle_V$,
because both pairings are computed by $X'$ on the target and $c'$ is an
isometry. Thus $k$ is an isometry. It commutes with $X$ and $H$, by the
moment and grading identities. In the adjoint $\mathfrak{sl}_2$-module a
vector of weight zero killed by $X$ is killed by $Y$ as well. Applying
this observation to the adjoint action on endomorphisms shows that $k$
lies in $Z_G(\gamma)$. This is the homomorphism in
\cite[Definition~3.2.12, arXiv:2511.07849v2]{ZhuNotes}.

Let $d_{c'}$ act on $W$ by $A\mapsto c'Ak^{-1}$. This map fixes $T$,
preserves $W_\pm$, and acts on $W_s,W_t,W_r$ respectively by
\[
 TR\longmapsto T\operatorname{Ad}(k)R,\qquad
 R'T\longmapsto (\operatorname{Ad}(c')R')T,\qquad
 A\longmapsto c'|_{V'_*}A .
\]
We specify the cover on which the four oscillator factors act. Let $d$ be the
homomorphism $c'\mapsto d_{c'}$. For $\nu=+,s,t,r$ let $d_\nu$ be its restriction
to the symplectic summand $W^{(\nu)}$, where $W^{(+)}=W_+\oplus W_-$ and
$W^{(\nu)}=W_\nu$ for $\nu=s,t,r$. Let $B_\nu=d_\nu^*\operatorname{Mp}(W^{(\nu)})$,
including the sign cover for a zero summand.
Over $C'$ consider the fiber products
\[
 A=\alpha_T^*\widetilde G\times_{C'}\widetilde G'|_{C'},\qquad
 B=B_+\times_{C'}B_s\times_{C'}B_t\times_{C'}B_r .
\]
Both groups map to $d^*\operatorname{Mp}(W)$. The first map multiplies
the commuting ambient lifts $\widetilde k,\widetilde c'$. The second takes the
product of the four lifts $a_+,a_s,a_t,a_r$ on orthogonal summands, acting by
the tensor product of the oscillator operators. The common cover is
\[
 \widehat C'=A\times_{d^*\operatorname{Mp}(W)}B,\qquad
 \widetilde k\widetilde c'=a_+a_sa_ta_r .
\]
If the lifts change by central signs, the defining relation becomes
\begin{equation}\label{gz:cover-signs}
 \varepsilon_k\varepsilon_{c'}=\varepsilon_+\varepsilon_s\varepsilon_t\varepsilon_r .
\end{equation}
For the target Whittaker oscillator we use $a_t$. The projection
\[
 \widehat C'\longrightarrow
 C'_{\mathrm{act}}:=\widetilde G'|_{C'}\times_{C'}d_t^*\operatorname{Mp}(W_t),
 \qquad (c',\widetilde k,\widetilde c',a_+,a_s,a_t,a_r)
              \longmapsto (c',\widetilde c',a_t)
\]
is surjective. Given $\widetilde c'$ and $a_t$, choose $\widetilde k,a_s,a_r$
and adjust the sign of $a_+$ to give the required product. We use double covers
throughout. A splitting after extension of the centre to the circle gives the same
formulas with the corresponding scalar characters included in the coefficients.

There is a character of the metaplectic inverse image of the linear
group preserving $W_+,W_-$. For a lift $a_+$ of a linear map $A_+$ on
$W_+$ define $\epsilon_+(a_+)$ by its Schr\"odinger action
\[
 (\omega_+(a_+)f)(u)
   =\epsilon_+(a_+)|\det_{\mathbb R}A_+|^{-1/2}f(A_+^{-1}u).
\]
The scalar is a character since the normalized substitutions themselves
form a representation and implement the same Heisenberg automorphisms.
Write $\kappa_T(a_+)=\epsilon_+(a_+)|\det_{\mathbb R}A_+|^{-1/2}$ for
the value on evaluation at $T$. The determinant has absolute value one
for the simultaneous triple centralizers. Indeed an operator commuting
with a triple has equal determinants on opposite weight spaces by the
Weyl element of the triple. The invariant pairing gives reciprocal
absolute determinants, and the weight-zero space is nondegenerate.
Apply this to the source and target and then to the summands of $W_+$.

For $l\in L=\operatorname{Isom}(V_*)$ the source substitution fixes $T$ and
acts trivially on $W_t$. Choose the identity lift there and write
$\widetilde l=a_{+,l}a_{s,l}a_{r,l}$ in the ambient cover. The action on
$\omega_r^\infty\widehat\otimes W_\gamma(E)$ in the residual complex is
\begin{equation}\label{gz:actual-frame-L-action}
 \kappa_T(a_{+,l})\omega_r^\infty(a_{r,l})\otimes
 H_0\bigl(\operatorname{Ad}(l),
          S_{\check\gamma}(a_{s,l})\otimes E(\widetilde l)\bigr).
\end{equation}
Here $H_0(\operatorname{Ad}(l),-)$ means the map of the source Whittaker
quotient induced by the indicated coefficient operator and the action
of $l$ on the source exterior chains. By the product relation,
$\varepsilon_{+,l}\varepsilon_{s,l}\varepsilon_{r,l}=\varepsilon_l$.
The factor $E(\widetilde l)$ changes by $\varepsilon_l^{-1}$. Thus
\eqref{gz:actual-frame-L-action} defines an action of $L$ on the combined
coefficient. One can equivalently include the evaluation character in the
action on the source Whittaker quotient.

\begin{theorem}\label{gz:equivariant-derived-transfer}
For the Type I descent with nondegenerate kernel in
Theorem~\ref{gz:noninj}, let $E$ be Casselman--Wallach with matching genuine
character and let
$Z_j=H_j^{\mathcal S}(G;\omega^\infty\widehat\otimes E)$. Equip the
residual complex of Theorem~\ref{gz:residual-theta-factor} with the action
\eqref{gz:actual-frame-L-action}. The comparison with $D_{\gamma'}(E)$ is a
sequence of continuous $C'_{\mathrm{act}}$-equivariant quasi-isomorphisms.
For $(c',\widetilde c',a_t)\in C'_{\mathrm{act}}$, choose any lift to
$\widehat C'$. The operator on the residual complex is
\begin{equation}\label{gz:actual-frame-C-action}
 \kappa_T(a_+)\omega_r^\infty(a_r)\otimes
 H_0\bigl(\operatorname{Ad}(k),
         S_{\check\gamma}(a_s)\otimes E(\widetilde k)\bigr).
\end{equation}
In particular for every $j$ the edge isomorphism
\[
 \operatorname{Wh}_{X'}(Z_j)
   \simeq H_j^{\mathcal S}\bigl(L;
              \omega_r^\infty\widehat\otimes W_\gamma(E)\bigr)
\]
identifies these actions on the quotient topologies. The result includes
the disconnected components of $C'$, which represent the components of the
nilpotent centralizer because its unipotent radical is connected.
\end{theorem}

\begin{proof}
The mixed oscillator model in the proof of Theorem~\ref{gz:noninj}
may be written as $\mathcal S(W_+)\widehat\otimes\mathcal Y_{00}$.
Indeed at step $r$ its first coordinate space
$\Hom(V_{(r)},V'_{r+1})$ is entirely of positive weight $i-j$.
In its second space $\Hom(V_{-r},V'_{(r)})$ the positive weight terms are
those with target grade strictly greater than $-r$. The remaining
space $\Hom(V_{-r},V'_{-r})$ belongs to the polarization of $W_0$.
The terminal space $\Hom(V_0,V'_1)$ is again of positive weight.
The successive restrictions therefore give evaluation at $T$ in
$W_+$, with the oscillator in $W_0$ unchanged. These are the frame
coordinates in \cite[(3.4.15)--(3.4.16), arXiv:2511.07849v2]{ZhuNotes}.

For a simultaneous lift $(\widetilde k,\widetilde c')$, evaluation in
$W_+$ is intertwined by $\kappa_T(a_+)$ because $d_{c'}T=T$. The
action on $\mathcal Y_{00}$ is the tensor of the three oscillator
operators on $W_s,W_t,W_r$. This follows by the orthogonal symplectic
decomposition and the central product rule for oscillator
representations. In particular this gives the coefficient action
on the fixed fiber directly, including the phase on disconnected
components. The same calculation for $(\widetilde l,1)$ gives the
three factors used in \eqref{gz:actual-frame-L-action} before taking
source Whittaker homology.

Before tensoring with $E$, the sections of $Q_{\gamma'}$ are
$F(g)=\operatorname{ev}_T(\omega(g)f)$ for $g\in\widetilde G$, with left
$\widetilde J$-equivariance and right $\widetilde G$-translation. Let $B_{c'}$
be the simultaneous fiber operator just computed. The target action is
$F(g)\mapsto B_{c'}F(\widetilde k^{-1}g)$, since the source and target
actions commute. The Casselman--Wallach coefficient $E$ is nuclear.
The tensor identity of Proposition~\ref{pre:cs} sends $F(g)\otimes v$
to $F(g)\otimes E(g)v$. Thus Lemma~\ref{joint:normalizer} inserts
$E(\widetilde k)$ in the fiber formula. These operators
give the action on the $U'$-augmentation. The $U'$-action and its
character are preserved, so the augmentation is equivariant.
Positive $U'$-homology vanishes by the outer-ideal calculation of
Theorem~\ref{gz:noninj}.

The remaining target chains pair the $W_t$ oscillator with
$S_{\gamma'}^\vee$. Their degree-zero augmentation is the invariant
pairing, and it is equivariant since $a_t$ acts on the two factors
by dual operators. Positive homology vanishes by the Schwartz
translation calculation of Theorem~\ref{gz:derived-thm}.

Successive frame evaluation followed by the invariant pairing gives
a continuous augmentation from the target complex to
$\operatorname{ind}_J^G U$ in degree zero, where
$U=\mathcal Y_{\mathrm{src}}\widehat\otimes E|_J$. Here we have already
moved $E$ into the fiber. The central signs of the source oscillator and
$E$ cancel, so we can use $G$ and $J$ themselves. The augmentation kills
boundaries because it first divides out $\mathfrak u'$ and then
$\mathfrak n'/\mathfrak u'$.
By the proof of Theorem~\ref{gz:noninj} the target complex has zero positive
homology and the augmentation induces an isomorphism on $H_0$. The target
action on its exterior factors is $\bigwedge^\bullet\operatorname{Ad}(c')$.
The augmentation is equivariant by the preceding evaluations, and its kernel
is strictly acyclic. Applying the source relative chains thus gives an
equivariant quasi-isomorphism $D_{\gamma'}(E)\to C_G(\operatorname{ind}_J^G U)$
by Lemma~\ref{pre:strict}.

On the induced space the operator has the form $F(g)\mapsto bF(k^{-1}g)$,
where, in the order of factors $W_r,W_s,E$,
\[
 b=\kappa_T(a_+)\,\omega_r^\infty(a_r)\otimes
                    S_{\check\gamma}(a_s)\otimes E(\widetilde k).
\]
It satisfies $b(ju)=(kjk^{-1})b(u)$ by the simultaneous action on the
frame and the tensor identity. For $\alpha=\operatorname{Ad}(k)$ we have
$\alpha(J)=J$ and $\alpha|_L=1$. In particular $\alpha(K_L)=K_L$, and
$K_L$ is maximal compact in $J=N\rtimes L$. The quotient Jacobian
$j_G(\alpha)/j_J(\alpha)$ is one. Indeed $G$ is unimodular and on each
negative adjoint grade the invariant pairing and the Weyl element of
the source triple give absolute determinant one for $k$. We also have
$\delta_{G/J}=1$ by Theorem~\ref{gz:noninj}.

Apply Lemma~\ref{joint:normalizer-complex} for $J\subset G$.
In \eqref{joint:equivariant-comparison} we use the identity on $R_G$
and the pushforward by $\alpha$ on $R_J$. Thus the action on $C_J(U)$
is $\bigwedge^\bullet d\alpha\otimes b$, for any choice of $K$ in $G$.
The exterior action preserves the decomposition into $\mathfrak n$ and
$\mathfrak l/\mathfrak k_L$ and is the identity on the latter. The ambient
lifts of $k$ and $L$ commute because they act through the two orthogonal
symplectic summands defined by $V=V_*^\perp\oplus V_*$. The target lifts
also commute with the source action. It follows that on the inner
$\mathfrak n$-complex of Theorem~\ref{gz:residual-theta-factor} the action
is conjugation on the exterior factors together with the stated coefficient
operator. The strict augmentation to $W_\gamma(E)$ intertwines this action
with the induced map on degree-zero homology. Tensoring by the residual
oscillator and taking $L$-relative chains gives
\eqref{gz:actual-frame-C-action}. All arrows preserve quotient topologies
by Lemma~\ref{pre:strict}, and the edge map of Proposition~\ref{thm:joint-edge}
is equivariant by its construction from target-degree-zero cycles.

Finally a change of lifts multiplies the coefficient operator by
\[
 \varepsilon_+\varepsilon_s\varepsilon_r\varepsilon_k^{-1}
      =\varepsilon_{c'}\varepsilon_t^{-1}
\]
by \eqref{gz:cover-signs}. This is precisely the sign on the target
oscillator tensored with $S_{\gamma'}^\vee$. In particular all operators
are unchanged on the kernel of $\widehat C'\to C'_{\mathrm{act}}$, even
when the compensating source lift changes. Reversing the Whittaker lift
alone on $C'_{\mathrm{act}}$ acts by $-1$.
\end{proof}

\subsection{Vanishing bounds and concentration in one degree}

\begin{corollary}\label{gz:residual-theta-vanishing}
Let $Z_j=H_j^{\mathcal S}(G;\omega^\infty\widehat\otimes E)$ in
Theorem~\ref{gz:residual-theta-factor}. The following bounds apply to its
neutral Whittaker quotient at $X'$ in the moment-map image.
\begin{enumerate}
\item\label{gz:bound-support} The quotient is zero in every degree if $W_\gamma(E)=0$.
In particular
this holds if the complex orbit of $X$ lies outside the annihilator variety
of $E$.
\item\label{gz:bound-dimension} The quotient is zero for
$j>\dim(\mathfrak l/\mathfrak k_L)$. If $L$
is compact, the degree-zero quotient is
$(\omega_{\mathrm{res}}^\infty\widehat\otimes W_\gamma(E))^L$. For a real
unitary pair with source dimension $n$, a nonzero quotient in degree $j$
requires $\operatorname{rank}_{\mathbb C}X'\leq n-\lceil\sqrt{2j}\rceil$.
\item\label{gz:bound-pd} If both residual defining spaces have positive dimension
and $W_\gamma(E)$ is Casselman--Wallach for the residual source, the quotient
vanishes for $j>d_{\mathrm{res}}$, where $d_{\mathrm{res}}$ is the projective
dimension of the algebraic oscillator for that source in the category of
$(\mathfrak l,K_L)$-modules on its cover.
\end{enumerate}
\end{corollary}

\begin{proof}
Corollary~\ref{gz:height-transfer} identifies the Whittaker quotient with
the indicated residual homology. For \ref{gz:bound-support}, a nonzero Hausdorff
source quotient admits a nonzero continuous functional. After polarization
this gives a nonzero functional $\ell$ on $E$ transforming by $\chi_\gamma$
on $U$. With $\varphi_X(R)=(2\pi i)^{-1}d\psi(\kappa(X,R))$ the parameters
of \cite[Theorem~3.3.5, version~5]{GGS17} are $(-H,-\varphi_X)$.

We give the symbol argument also for the cover. Let $P$ be in the annihilator
of the Harish--Chandra module of $E$, of PBW degree $d$. By density it kills
$E$. Only its component of $H$-weight $-2d$ can contribute to its principal
symbol at $\varphi_X$, which kills all grades except $-2$. This component
still annihilates $E$ since the ideal is stable under $\operatorname{ad}H$.
Order the PBW factors by increasing grade. Any monomial with a factor of
grade below $-2$ then has such a leftmost factor and is killed by $\ell$.
The remaining monomials of weight $-2d$ have exactly $d$ factors, all of
grade $-2$. Applying $\ell$ to the action of that component on $v\in E$
therefore gives $(2\pi i)^d\sigma_d(P)(\varphi_X)\ell(v)=0$.
Since $\ell\ne0$, the principal symbol vanishes at $\varphi_X$.
The annihilator variety is invariant under the complex adjoint action.
Under the fixed pairing the covector corresponds to $X$, and changing
the sign or rescaling on each complex simple factor preserves its complex
orbit by the triple. This proves \ref{gz:bound-support}.

For \ref{gz:bound-dimension}, the relative
complex has no chains above $\dim(\mathfrak l/\mathfrak k_L)$.
It has only degree zero when $K_L=L$. In particular, for injective descent $L=1$,
and the target Whittaker quotients vanish in every positive theta degree.
For the unitary rank bound, write
$L=\mathrm U(u,v)$. Since $T$ is injective on $V_*^\perp=\operatorname{im}T^*$,
$\operatorname{rank}X'=\operatorname{rank}T=n-u-v$. Nonvanishing requires
$j\leq 2uv\leq(u+v)^2/2$, giving the bound.

For \ref{gz:bound-pd}, the residual space $W_\gamma(E)$ is genuine on the
residual cover and of finite length by hypothesis. Take the Harish--Chandra
contragredient of its compact-finite part as the input of
\cite[Theorems~3.6 and~4.13, Corollary~4.14]{HT}. The projective dimension
bound gives zero algebraic homology above $d_{\mathrm{res}}$. The comparison
then gives zero in every compact type of the smooth homology in these
degrees. Hence the smooth homology vanishes by
Proposition~\ref{prop:schwartz-finiteness}.
\end{proof}

We now give a family in which the ordinary lift vanishes. Let
$V=\RR^p\oplus\RR$ with form $|x|^2-t^2$, let $G=\OO(p,1)$ and
let $K=\OO(p)\times\OO(1)$. The inclusion $K\hookrightarrow G$
induces a bijection on components by the Cartan decomposition. Thus
$\det_p\boxtimes\operatorname{sgn}^{p-1}$ extends uniquely to a character
$\chi_p$ trivial on $G^\circ$. For $G'=\operatorname{Sp}_2(\RR)$ the
Schr\"odinger model on $\mathcal S(V)$ has source action
$\epsilon_G(g)f(g^{-1}v)$, where $\epsilon_G$ is a genuine character of the
source cover. The coefficient $E=\epsilon_G^{-1}\chi_p$ cancels this scalar.

\begin{lemma}\label{gz:one-degree-chains}
For $p\ge2$ the relative complex for $Z_\bullet(E)$ has only the terms
$C_p$ and $C_{p-1}$. Its boundary $C_p\to C_{p-1}$ is injective and
has nonzero cokernel.
\end{lemma}
\begin{proof}
Identify the complexified noncompact summand $\mathfrak p$ with
$\CC^p\boxtimes\operatorname{sgn}$. By compact averaging the chains are
$K$-equivariant Schwartz functions on $V$ with values in
\[
 \bigwedge^i\mathfrak p\otimes\chi_p
 \simeq \bigwedge^{p-i}\CC^p\boxtimes\operatorname{sgn}^{p-1+i}.
\]
At $(x,t)$ with $x\ne0$ the value is fixed by the full orthogonal group
of $x^\perp$. In the decomposition $\CC^p=\CC x\oplus x^\perp_{\CC}$,
each exterior monomial of degree at least two uses a vector in
$x^\perp_{\CC}$. Reflections in the individual basis vectors of this
space kill every invariant coefficient. Thus $C_i=0$ for $i<p-1$ by
continuity at $x=0$.

In degree $p$ a chain is a scalar function $F$, invariant under $\OO(p)$
and odd in $t$. In degree $p-1$ it is an $\OO(p)$-equivariant vector
function $h$ even in $t$. Choose the signs of the omitted basis vectors
by contraction with the volume form. Up to an overall sign the boundary is
\[
 (d_pF)_i=(t\partial_{x_i}+x_i\partial_t)F,\qquad 1\le i\le p .
\]
Indeed the displayed vector fields generate the boosts, the character
has zero differential and brackets of boosts lie in $\mathfrak k$.
If $d_p F=0$, then $F$ is constant on each $\mathrm{SO}_0(p,1)$-orbit.
For any nonzero $(x,t)$ choose $i$ with $(x_i,t)\ne(0,0)$. The boost
multiplies $x_i+t$ and $x_i-t$ by reciprocal positive factors, so the
orbit is unbounded. Rapid decay and continuity give $F=0$.

Let $u(t)=\sqrt{1+t^2}$ and define a continuous functional on $C_{p-1}$ by
\[
 \ell(h)=\int_{\RR}h_1(u(t)e_1,t)\,\frac{dt}{u(t)}.
\]
Since $u'(t)=t/u(t)$, the integrand for $\ell(d_pF)$ is, up to sign,
the derivative of $F(u(t)e_1,t)$. Both limits are zero. On the cycle
$h(x,t)=x\exp(-|x|^2-t^2)$ the functional takes the positive value
$\int_{\RR}\exp(-1-2t^2)\,dt$. Hence this cycle survives in homology.
\end{proof}

\begin{theorem}\label{gz:one-degree}
Let $j\ge1$, $p=j+1$ and $E=\epsilon_G^{-1}\chi_p$ for
$(\OO(p,1),\operatorname{Sp}_2(\RR))$. Then $Z_i(E)=0$ for $i\ne j$
and $Z_j(E)\ne0$. For a rank-one frame $T$ with kernel perpendicular
to a positive line, $X'=TT^*$ satisfies
$\dim\operatorname{Wh}_{X'}(Z_j(E))=1$.
\end{theorem}
\begin{proof}
Lemma~\ref{gz:one-degree-chains} proves both assertions about the lifts.
The image of $T$ is isotropic, so $X=T^*T=0$. The restriction of the
form to $(\ker T)^\perp$ is nondegenerate, so $TT^*$ has rank one.
Hence the target triple has a single string of length two. There is
no residual oscillator space, and $L=\OO(p-1,1)$. Evaluation at the
frame contributes $\epsilon_G|_L$, which cancels the inverse phase in $E$.
Theorem~\ref{gz:residual-theta-factor} identifies the quotient in degree
$j$ with $H_j^{\mathcal S}(L,\chi_p|_L)$. On
$K_L=\OO(p-1)\times\OO(1)$ the character is
$\det_{p-1}\boxtimes\operatorname{sgn}^{p-1}$, the determinant of the
action on $\mathfrak l/\mathfrak k_L$. This space has dimension $j$.
The relative differential is zero since the character is locally
constant and the pair is symmetric. The top exterior power tensored
with the character is trivial, giving one copy of $\CC$.
\end{proof}

For $p=2$ the target phase can also be read off from the frame.
Here $G=\OO(2,1)$, $L=\OO(1,1)$ and $\chi_2=\det_G$.
In the principal target grading, $W_+=\Hom(V,V'_1)$ has real dimension
three and $W_0=0$. The residual coefficient $\det_L$ is the character
on the one-dimensional space $\mathfrak l/\mathfrak k_L$.

In $C'=\{\pm I\}$ the element $-I$ descends to the reflection $k$ of
the chosen source line. Since $W_t=0$, we choose $a_t=1$ for the target
Whittaker lift, and choose the identity lifts on $W_s=W_r=0$ as well. Both
ambient lifts preserve the polarization. Their phases multiply and the source
phase cancels against $\epsilon_G^{-1}$. Thus the operator
\eqref{gz:actual-frame-C-action} at the target lift $\widetilde{-I}$ is
$-\epsilon_+(\widetilde{-I})$ on the degree-one line, where the sign
comes from $\det_G(k)=-1$. The target element acts by $-I$ on three
symplectic planes. A lift of $-I$ on each plane has square the central sign,
so the square of their product is $(-1)^3=-1$. The phase is $i$ or $-i$.
Thus $\operatorname{Wh}_{X'}(Z_0)=0$ and
$\dim\operatorname{Wh}_{X'}(Z_1)=1$ with the indicated genuine character.
Choosing the other lift $a_t$ multiplies the character on this line by $-1$.

\section{Derived Whittaker transfer for Type II dual pairs}\label{glt:section}

For general linear groups we solve the moment equations one column at
a time, starting with the last column of the target Jordan diagram.
Each column after the first selects a frame in the remaining source
space. Its length is the height of the column. The equations cut out
a regular level at each step, so the target complex has homology only
in degree zero.

In this section write $\mathbb D$ for $F=\RR,\CC$ or $\HH$. Let
$V=\mathbb D^a$, $B=\mathbb D^b$, and
$(G,G')=(\GL(V),\GL(B))$. We use the half-density action \eqref{pre:density} on
$\mathcal S(\Hom(B,V))$. In this section $\operatorname{Tr}$ is the real part
of the matrix trace over $\mathbb D$. It is cyclic and pairs opposite rectangular
matrix spaces nondegenerately over $\RR$. Let $\psi(t)=e^{2\pi i t}$ and let $d(g)$
be the absolute real determinant of $g$ on its defining space. We assume $b>0$.
For $b=0$ the target test is at zero and the joint complex reduces to the source
relative chains with coefficient $E$.

Fix a neutral target triple $(e,H,f)$. Choose strings for the triple with $e$ sending
each vector after the first to the preceding one. The space $B_j$ spanned by the
$j$th vectors of all strings is the $j$th column of the diagram. Let $t$ be the
largest string length, $b_j=\dim_{\mathbb D}B_j$ and $e_j=e|_{B_{j+1}}$. Thus
\[
 B=\bigoplus_{j=1}^t B_j,\qquad e_j:B_{j+1}\hookrightarrow B_j,\qquad
 c=\operatorname{rank}_{\mathbb D}e=\sum_{j=2}^t b_j=b-b_1.
\]
For instance, for the partition $(3,2,1)$ the columns have dimensions $3,2,1$.
A source of dimension $a$ must supply $2+1$ independent directions. After deleting
the first column, the nonempty strings have lengths $2,1$. The remaining $a-3$
source directions give strings of length one when $a\ge3$.

Let $N'$ be the group of negative neutral grades. Its Whittaker oscillator $S_e$
has character $\chi_e(\exp R)=\psi(\operatorname{Tr}(eR))$ on the grades at most
$-2$. The neutral grading depends on both the column and the length of a string.
We first replace it by a grading that depends only on the column.

\subsection{A comparison of Whittaker polarizations}

Let $Z$ act on a chain of length $m$ by the scalar $1-m$.
It commutes with the triple. The operator $H_s=H+sZ$ for
$0\le s\le1$ assigns weight $m+1-2j+s(1-m)$ to column $j$
of that chain. Let $\mathfrak n_s$ consist of the $H_s$-grades
at most $-1$, and let $\mathfrak z_s$ consist of grades less than
$-1$. At $s=1$ the group $N_1=\exp\mathfrak n_1$ is the lower
block unipotent in the column decomposition, and there is no
grade $-1$. Its character is
\begin{equation}\label{glt:col-char}
 \chi_1(n)=\psi\left(\sum_{j=1}^{t-1}
                        \operatorname{Tr}(e_j n_{j+1,j})\right)
       \qquad(n\in N_1).
\end{equation}

\begin{lemma}\label{glt:polar}
For any smooth moderate-growth coefficient $A$ of $G'$, with a
commuting source action if present, there is a chain comparison
\[
 C_\bullet(\mathfrak n';A\widehat\otimes S_e^\vee)
             \simeq C_\bullet(\mathfrak n_1;A\otimes\chi_1^{-1}).
\]
It is natural in $A$ after choosing compatible normalizations for
the intervening Heisenberg representations.
\end{lemma}
\begin{proof}
For maps from strings of length $m$ to strings of length $l$ the
neutral highest weights are at least $|l-m|$. The shift by $sZ$ adds
$s(m-l)$, so all weights on $\ker\operatorname{ad}e$ remain nonnegative.
The crossing argument of \cite[proof of Corollary~3.16]{AMW} therefore applies.
Here the weights are $(1-s)(l-m)$ plus even integers. At a crossing of
$-1$ there is no zero slope. The positive and negative slopes are
complementary Lagrangians for $\operatorname{Tr}(e[R,S])$ and are invariant
under the triple centralizer, since it acts on string multiplicities.

At each wall let $M$ be the exponential of the grades below
$-1$ together with either Lagrangian, and $U=\exp\mathfrak n_s$.
The inverse oscillator is $\operatorname{ind}_M^U\chi^{-1}$ with
$\chi(\exp R)=\psi(\operatorname{Tr}(eR))$. Both groups are unipotent.
Proposition~\ref{pre:cs} applies because the inducing character is nuclear,
and Theorem~\ref{si:shapiro} identifies the $U$-chains with the polarized
$M$-chains for every smooth coefficient $A$ of moderate growth.
The two choices give the polarized groups on the two sides
of the wall. At $s=0$ use the one-sided comparison and at $s=1$ use
\eqref{glt:col-char}. Composition proves the claim. Section~\ref{glt:centralizer}
computes the determinants for the normalizer actions.
\end{proof}

\subsection{The matrix coefficient on the source}

For $a\ge c$, fix a decomposition
\[
          V=V_t\oplus\cdots\oplus V_2\oplus W,\qquad V_j\simeq B_j .
\]
Let $J\subset G$ be the block upper triangular subgroup in this
order with identity on each $V_j$ diagonal block and last
diagonal block $g_W\in\GL(W)$. For $k>l\ge2$ write
$u_{k,l}:V_l\to V_k$ for the indicated block and let
$u_{2,W}:W\to V_2$ be the last-column block in row $2$.
Let $\mathcal P$ be the space $\mathcal S(\Hom(W,B_1))$ with
source action
\begin{equation}\label{glt:fibre}
 (gF)(Q)=d(g_W)^{b/2-c}
      \psi\left(-\sum_{j=3}^t\operatorname{Tr}(e_{j-1}u_{j,j-1})\right)
                   F(Qg_W+e_1u_{2,W}).
\end{equation}
When $t=1$ use $J=G$, $W=V$, and omit the translation and
the character. All the factors in \eqref{glt:fibre} come from
the original half-density oscillator, as proved below.

We isolate the geometric step in the elimination. Let $2\le j\le t$,
let $V^{(j)}$ be a right $\mathbb D$-space and let $G^{(j)}=\GL(V^{(j)})$.
Consider variables $X_j:B_j\to V^{(j)}$ and $Y_i:V^{(j)}\to B_i$ for $i<j$.
Let $\mathcal Z_j$ be the common solution space of
\begin{equation}\label{glt:col-eq}
  Y_iX_j=0\quad(i<j-1),\qquad Y_{j-1}X_j=e_{j-1}.
\end{equation}

\begin{lemma}\label{glt:frame-bundle}
The equations \eqref{glt:col-eq} define a regular level. It is empty if
$\dim_{\mathbb D} V^{(j)}<b_j$. Otherwise fix an injection $x_j:B_j\to V^{(j)}$,
let $J_j$ be its stabilizer in $G^{(j)}$ and let $\mathcal F_j$ be the affine
space of solutions over $x_j$. Then
\[
 \mathcal Z_j\simeq G^{(j)}\times_{J_j}\mathcal F_j,\qquad
 \mathcal S(\mathcal Z_j)\simeq
       \operatorname{ind}_{J_j}^{G^{(j)}}\mathcal S(\mathcal F_j).
\]
The first isomorphism is Nash and the second is a topological isomorphism
for the pullback actions.
\end{lemma}
\begin{proof}
The last equation forces $X_j$ to be injective because $e_{j-1}$ is.
Conversely, one can prescribe all $Y_i$ on $\im X_j$ as required and extend
them to a complement. At any solution the variations $\delta Y_i$ on
$\im X_j$ give arbitrary values of $\delta Y_i X_j$ independently. Hence the
joint differential is surjective, including when the equations are viewed over
$\RR$.

The action on points is $g(X_j,(Y_i))=(gX_j,(Y_i g^{-1}))$. The projection
to injections is equivariant and the base is the orbit of $x_j$. The first
map sends $[g,z]$ to $gz$. On the open set of injections whose projection
onto a chosen set of $b_j$ coordinate rows is invertible, append the remaining
coordinate vectors to the columns of $X_j$. With a fixed completion of $x_j$
this gives a Nash choice $s(X_j)$ of matrix taking $x_j$ to $X_j$. These
finitely many open sets cover the injection space, also over $\HH$ by
elimination over the division algebra. The local inverse is
$z\mapsto[s(X_j),s(X_j)^{-1}z]$.

In a splitting $V^{(j)}=V_j\oplus V^{(j-1)}$ with $V_j=\im x_j$, restriction
to the second summand identifies the fiber with
$\bigoplus_{i<j}\Hom(V^{(j-1)},B_i)$. Its stabilizer consists of
$\left(\begin{smallmatrix}1&u\\0&g_0\end{smallmatrix}\right)$.
On functions the substitutions are
\[
  Y_i\longmapsto Y_i g_0\quad(i<j-1),\qquad
  Y_{j-1}\longmapsto Y_{j-1}g_0+e_{j-1}u .
\]
These affine substitutions and their inverses have Nash coefficients.
The chain rule bounds every Schwartz seminorm of the pullback by finitely
many Schwartz seminorms with polynomial growth in $u,g_0,g_0^{-1}$.
The same estimates hold after differentiation in the group variables.
Thus $\mathcal S(\mathcal F_j)$ is a smooth moderate-growth $J_j$-module.

On a base chart $O$ the product formula identifies the Schwartz space with
$\mathcal S(O)\widehat\otimes\mathcal S(\mathcal F_j)$. The transition maps
are the tempered substitutions just described. A tempered partition on the
base and extension by zero therefore identify the global space with the
Schwartz sections of the associated bundle. Indeed the projections in the
product charts pull the partition back to multipliers on the total space,
and the sum of the localized extensions is the identity. The maps in both
directions are continuous by the finite sum description of Schwartz sections.
Proposition~\ref{pre:cs} identifies these sections with induction. In the left
equivariant convention the section attached to $f$ is
$g\mapsto(z\mapsto f(g^{-1}z))$ for $z\in\mathcal F_j$.
\end{proof}

We describe the source action as the columns are removed. Fourier transform
from $X:B\to V$ to $Y:V\to B$ with kernel $\psi(-\operatorname{Tr}(YX))$.
The substitution $X=gX_0h^{-1}$ has Jacobian $d(g)^b d(h)^{-a}$, so
\eqref{pre:density} becomes
\begin{equation}\label{glt:initial-fourier}
 ((g,h)F)(Y)=d(g)^{b/2}d(h)^{-a/2}F(h^{-1}Yg).
\end{equation}
For $1\le j\le t$ let $U^{(j)}$ be the lower block unipotent group on
$\bigoplus_{i\le j}B_i$, with Lie algebra $\mathfrak u^{(j)}$ and character
$\chi^{(j)}$ given by \eqref{glt:col-char} on these blocks.

For any $a$ let $a_j=a-\sum_{k>j}b_k$ for $1\le j\le t$. We start with
$V^{(t)}=V$ and define $V^{(j)}$ only after choosing the frames
$x_t,\ldots,x_{j+1}$ in successive quotients. Then
$\dim_{\mathbb D} V^{(j)}=a_j$. At a stage $j\ge2$ with $a_j\ge b_j$ choose
an injection $x_j:B_j\to V^{(j)}$, let $V_j=\im x_j$ and split the quotient map
to $V^{(j-1)}=V^{(j)}/V_j$. If $0\le a_j<b_j$, Lemma~\ref{glt:frame-bundle}
gives $\mathcal Z_j=\varnothing$ and we stop, without defining $V^{(j-1)}$.

At each stage reached, let $P_j$ be the simultaneous stabilizer of the frames
already chosen. In the splitting $V=V_t\oplus\cdots\oplus V_{j+1}\oplus V^{(j)}$
its matrices are block upper triangular with diagonal $(1,\ldots,1,g_j)$,
where $g_j\in G^{(j)}$. We identify $V_k$ with $B_k$ via $x_k$ for $k>j$ and
write $u_{k,l}:V_l\to V_k$ for the blocks with $k>l>j$. For $j<t$ let
$v_j:V^{(j)}\to V_{j+1}$ be the last off-diagonal block in row $j+1$.
For $j=t$ we have $P_t=G$ and the term $e_jv_j$ below means zero.

\begin{lemma}\label{glt:earlier-frames}
Suppose the frames with indices $k>j$ have been chosen. Start with the
$U^{(t)}$-chains for \eqref{glt:initial-fourier}, twisted by $(\chi^{(t)})^{-1}$.
For $k=t,\ldots,j+1$, take inverse Fourier transform in
$Y_k$, restrict to $\mathcal Z_k$ and keep the chains of $U^{(k-1)}$ on the
fiber at $x_k$. With the frame variables restored by induction, the resulting
complex is
\[
 \operatorname{ind}_{P_j}^G C_\bullet\bigl(\mathfrak u^{(j)};
   \mathcal S(\textstyle\bigoplus_{i\le j}\Hom(V^{(j)},B_i))
                      \otimes(\chi^{(j)})^{-1}\bigr).
\]
Here $U^{(j)}$ acts by $F(Y)\mapsto F(h^{-1}Y)$. Let
$\beta_j=b/2-\sum_{k>j}b_k$. An element $p\in P_j$ acts on the fiber by
\begin{equation}\label{glt:partial-action}
 (pF)(Y)=d(g_j)^{\beta_j}
    \psi\left(-\sum_{k=j+2}^t\operatorname{Tr}(e_{k-1}u_{k,k-1})\right)
    F\bigl((Y_i g_j)_{i<j},Y_jg_j+e_jv_j\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The initial case is \eqref{glt:initial-fourier}. For the step from $j$ to $j-1$
assume $j\ge2$ and $a_j\ge b_j$. The translations in \eqref{glt:partial-action}
take values in $B_j$, which $U^{(j)}$ fixes pointwise. They therefore commute
with its pullback action.
In the inverse Fourier integral with kernel $\psi(\operatorname{Tr}(Y_jX_j))$
make the change $Y'_j=Y_jg_j+e_jv_j$. The argument $X_j$ becomes $g_j^{-1}X_j$,
and the additional factor is
\[
 d(g_j)^{-b_j}\psi\bigl(-\operatorname{Tr}(e_jv_jg_j^{-1}X_j)\bigr).
\]
The products $Y_iX_j$ are unchanged, so restriction to $\mathcal Z_j$ intertwines
the transformed action. On the base of injections $P_j$ acts through $G^{(j)}$,
and the inverse image of $J_j$ is $P_{j-1}$. For $p\in P_{j-1}$ we have
$g_j^{-1}x_j=x_j$. For $j<t$ the new phase consequently depends only on
$v_jx_j=u_{j+1,j}$, and every block of $v_j$ on $V^{(j-1)}$ drops out.
At $j=t$ there is no phase. The exponent becomes $\beta_j-b_j=\beta_{j-1}$
since $d(g_j)=d(g_{j-1})$.

On the fiber at $x_j$, the last block of $g_j$ above the diagonal is
$v_{j-1}$. Lemma~\ref{glt:frame-bundle} gives the substitutions
$Y_i\mapsto Y_i g_{j-1}$ for $i<j-1$ and
$Y_{j-1}\mapsto Y_{j-1}g_{j-1}+e_{j-1}v_{j-1}$. The earlier adjacent
blocks in the phase are unchanged. The remaining group $U^{(j-1)}$ fixes
$B_{j-1}$ pointwise and acts by the same pullback on the free maps.
This proves \eqref{glt:partial-action} at $j-1$. The adjacent blocks between
identity diagonal blocks add under multiplication, and the last affine
substitution composes by the block multiplication rule.

To recover the sections, let $\rho$ denote the transformed action after
restriction. The map $f\mapsto[p\mapsto(\rho(p)f)|_{X_j=x_j}]$ identifies
the restricted space with induction from $P_{j-1}$ to $P_j$. Indeed
$P_{j-1}\backslash P_j=J_j\backslash G^{(j)}$, and on the block diagonal
copy of $G^{(j)}$ the section map is the one of Lemma~\ref{glt:frame-bundle}
times the determinant character. Both this character and its inverse have
polynomial growth, as do the derivatives of the phase above. The section
map and its inverse are thus continuous on Schwartz spaces. The construction
applies in each remaining chain degree and commutes with the differential.
Induction in stages \cite[Proposition~7.2]{CS} gives the asserted complex.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}\label{glt:matrix}
The target generalized Whittaker chain complex
\[
 C_\bullet\left(\mathfrak n';
  \mathcal S(\Hom(B,V))\widehat\otimes S_e^\vee\right)
\]
is acyclic if $a<c$. If $a\ge c$, it has homology only in
degree zero, with degree-zero module
$\operatorname{ind}_J^G\mathcal P$.
Let $E$ be a smooth Fr\'echet source coefficient of moderate growth.
If $a\ge c$, there is a comparison
\[
 \operatorname{Tot}C_\bullet\left(\mathfrak n';
    C_\bullet\left(\mathfrak g,K;
            \mathcal S(\Hom(B,V))\widehat\otimes S_e^\vee\widehat\otimes E
                    \right)\right)
 \simeq
 C_\bullet\left(\mathfrak j,K_W;
      (\mathcal P\otimes d(g_W)^c)\widehat\otimes E|_J\right),
\]
where $K_W$ is a maximal compact
subgroup of $\GL(W)$. The scalar in the coefficient on the right
is $d(g_W)^{b/2}$ in place of the factor in \eqref{glt:fibre}.
If $a<c$, the joint complex on the left is acyclic.
\end{theorem}
\begin{proof}
Lemma~\ref{glt:polar} allows us to use the column subgroup and character.
We prove that each restriction in Lemma~\ref{glt:earlier-frames} computes
the homology for the last row. At stage $j\ge2$ the variables are
$Y_i:V^{(j)}\to B_i$ for $i\le j$. The last-row ideal
$\mathfrak a_j=\Hom(\bigoplus_{i<j}B_i,B_j)$ in the Lie algebra of
the column group is abelian. For $R\in\mathfrak a_j$ the element
$\exp R$ acts by replacing
$Y_j$ by $Y_j-RY_{<j}$, with $Y_{<j}$ the list of earlier maps.
Inverse Fourier transform in $Y_j$ alone gives a variable
$X_j:B_j\to V^{(j)}$ and changes this action to multiplication by
$\psi(\operatorname{Tr}(RY_{<j}X_j))$. The twisted boundary is
the coordinate Koszul boundary for \eqref{glt:col-eq}. Indeed the pairing with
$R$ tests all real coordinates of the list $(Y_iX_j)_{i<j}$, and the inverse
character subtracts $e_{j-1}$ in the final slot. Lemmas~\ref{gz:regular}
and~\ref{glt:frame-bundle} give precisely $\mathcal S(\mathcal Z_j)$ in
degree zero, including the zero space if no injection exists.

Let $\mathcal M_j$ be the Schwartz coefficient in the variables $(X_j,Y_{<j})$
after the inverse Fourier transform. The splitting
$\mathfrak u^{(j)}=\mathfrak a_j\rtimes\mathfrak u^{(j-1)}$
gives a map of complexes
\[
 C_\bullet(\mathfrak u^{(j)};\mathcal M_j\otimes(\chi^{(j)})^{-1})
 \longrightarrow
 C_\bullet(\mathfrak u^{(j-1)};
              \mathcal S(\mathcal Z_j)\otimes(\chi^{(j-1)})^{-1}).
\]
It kills the terms of positive $\mathfrak a_j$-degree and sends
$\xi\otimes f$ of ideal degree zero to $\xi\otimes f|_{\mathcal Z_j}$.
The Koszul multipliers vanish on $\mathcal Z_j$. Moreover $U^{(j-1)}$
fixes $B_{j-1}$ pointwise, so its substitution on $Y_{<j}$ preserves
the column $(0,\ldots,0,e_{j-1})$ in \eqref{glt:col-eq}. Restriction
therefore intertwines the remaining differential, with the truncated
character. The mixed brackets preserve ideal degree. This proves the
chain identity. Taking ideal homology first shows that this augmentation
is a quasi-isomorphism.

If $a<c$, there is a first stage $j$ in descending order with
$\sum_{k>j}b_k\le a<\sum_{k\ge j}b_k$. Here $0\le a_j<b_j$, so the
Koszul complex for the last row is acyclic. The augmentation at this stage
has zero target. If $a\ge c$, then $a_j\ge b_j$ for all $j\ge2$ and we reach
$j=1$, where the differential is zero.

At each preceding stage Lemma~\ref{glt:earlier-frames} identifies the target
of the augmentation with induction of the next fiber complex from $P_{j-1}$
to $P_j$. Starting at either endpoint and working back to $t$, the
positive boundaries at each step are the cycles, and the degree-zero
boundaries are the kernel of the composite augmentation onto a Fr\'echet
space. Indeed Schwartz induction is exact on the strict cycle and boundary
sequences by Proposition~\ref{pre:cs}, and each restriction just proved is
a continuous surjection in degree zero inducing an isomorphism on homology.
Thus the boundaries are closed, and the composite augmentation is strict
by the open mapping theorem.

It follows that the target complex is acyclic for $a<c$. For $a\ge c$ the
last fiber has $P_1=J$, $V^{(1)}=W$ and $Q=Y_1$. Formula~\eqref{glt:partial-action}
at $j=1$ is exactly \eqref{glt:fibre}, with exponent $\beta_1=b/2-c$.
When $t\ge2$ the translation $e_1u_{2,W}$ remains because the last variable
$Y_1$ has undergone no inverse Fourier transform. For $t=1$ the first Fourier
transform gives the asserted formula with no translation or phase.

By Lemma~\ref{pre:strict}, the comparisons with the neutral
polarization preserve the quotient topologies. Composing the
projection of the original degree-zero chains onto homology with
the resulting isomorphism gives a strict equivariant augmentation.
The fiber $\mathcal P=\mathcal S(\Hom(W,B_1))$ is nuclear. Thus
Proposition~\ref{joint:descent} applies to every smooth Fr\'echet
coefficient $E$ of moderate growth, using Lemma~\ref{pre:nuclear-tensor}
on the target chains.
The modular character in
\cite[(6) and Proposition~6.6]{CS} is
$\delta_J(g)=d(g_W)^{-c}$ because the adjoint action on the
blocks $\Hom(W,V_j)$ is by precomposition with $g_W^{-1}$,
and all other unipotent blocks have determinant one.
Thus $\delta_{G/J}=d(g_W)^c$, which changes $b/2-c$ to $b/2$. This is the
first of two modular factors in the calculation.
\end{proof}

\subsection{The shortened partition and the individual lifts}

Suppose $t\ge2$ and $a\ge c$. Let $e_V$ be the operator on $V$
given by $e_{j-1}:V_j\to V_{j-1}$ for $j\ge3$, extended by zero
on $V_2\oplus W$. The Jordan partition of $e_V$ is obtained by
subtracting one from every part of the partition of $e$, omitting
zeros, and adjoining $\dim_{\mathbb D}W$ parts of size one.
In the two-map moment description, take $X:B\to V$ to kill $B_1$
and identify $B_j$ with $V_j$ for $j\ge2$. Let $Y:V\to B$ kill
$W$ and restrict to $e_{j-1}$ on $V_j$. Then $YX=e$ and $XY=e_V$.
Write $N_V$ for the column unipotent of $e_V$, with blocks
$V_t,\ldots,V_3,V_2\oplus W$ in this order. Let $D$ denote the
group of matrices $\left(\begin{smallmatrix}1&u\\0&g_W\end{smallmatrix}\right)$
on $V_2\oplus W$, acting trivially on the other blocks. Then
$J=N_V\rtimes D$. The adjacent-block character of $N_V$
is $\chi_V(\exp R)=\psi(\operatorname{Tr}(e_VR))$.
It is invariant under $D$ since $D$ commutes with $e_V$.

\begin{corollary}\label{glt:shortened}
Choose $B_0$ complementary to $e_1(V_2)$ in $B_1$ and let
$\omega_{W,B_0}^\infty$ be the residual oscillator in the dual matrix
model. The descended complex in Theorem~\ref{glt:matrix} is
quasi-isomorphic to the total complex
\begin{equation}\label{glt:residual-chains}
 C_\bullet\bigl(\mathfrak{gl}(W),K_W;
     C_\bullet(\mathfrak n_V;E\otimes\chi_V^{-1})
      \widehat\otimes\omega_{W,B_0}^\infty
                     \otimes d^{(b-b_1-b_2)/2}\bigr).
\end{equation}
In particular, if $a=c$, it is the neutral derived generalized
Whittaker complex of $E$ for the shortened partition.
\end{corollary}
\begin{proof}
Write $Q=e_1Q_2+Q_0$ in the chosen decomposition of $B_1$.
The translations $u$ act transitively on the coordinate $Q_2$,
by $Q_2\mapsto Q_2+u$. The stabilizer of its origin is
$J_0=N_V\rtimes\GL(W)$, since $N_V$ acts by the character alone.
At the origin the remaining oscillator space is
$\mathcal S(\Hom(W,B_0))$, with the $\GL(W)$-action
$F(Q_0)\mapsto d(g_W)^{b/2}F(Q_0g_W)$ and the
$N_V$-action $\chi_V^{-1}$. Thus the coefficient from
Theorem~\ref{glt:matrix}, before tensoring with $E$, is the
Schwartz induction of this fiber from $J_0$ to $J$.
The inducing fiber $\mathcal S(\Hom(W,B_0))$ is nuclear. Thus
Proposition~\ref{pre:cs} moves $E$ into the fiber for every smooth
Fr\'echet coefficient of moderate growth. Apply Theorem~\ref{si:shapiro}
to $J_0\subset J$.
The relative modular factor $\delta_J|_{J_0}\delta_{J_0}^{-1}$
is $d^{-b_2}$, from the adjoint action on $\Hom(W,V_2)$.
This second modular factor changes the exponent to $b/2-b_2$.
The residual oscillator on $\mathcal S(\Hom(W,B_0))$ already contributes
$d^{\dim_{\mathbb D}(B_0)/2}$. The remaining twist is therefore
\[
 d^{b/2}\,d^{-b_2}\,d^{-(b_1-b_2)/2}=d^{(b-b_1-b_2)/2}.
\]

For $J_0=N_V\rtimes\GL(W)$, decompose the exterior powers of
$\mathfrak j_0$ by the two summands. The mixed bracket terms
are exactly the action of $\mathfrak{gl}(W)$ on the inner chains.
The compact group acts there by its action on the coefficient
and by conjugation on $\mathfrak n_V$. This gives the asserted
total complex. When $a=c$ there is no residual group or oscillator
variable. Lemma~\ref{glt:polar} for $e_V$ then identifies its
column chains with the neutral ones.
\end{proof}

\subsection{The neutral centralizer action in Type II}\label{glt:centralizer}

Use the notation of Corollary~\ref{glt:shortened} and let $w=a-c$. If $M_l$ is
the multiplicity space of strings of length $l$, choose
$B_j=\bigoplus_{l\ge j}M_l$ for $j\ge1$ and $B_0=M_1$. The triple centralizer
is $C_B=\prod_l\GL(M_l)$. For $h\in C_B$ let $h_j$ denote its action on $B_j$,
including $h_0$ on $M_1$. Let $k(h)$ act by $h_j$ on $V_j$ for $j\ge2$ and
by the identity on $W$. It commutes with the shortened triple and with
$\GL(W)$. When $t=1$ let $W=V$ and $k(h)=1$.

In the neutral Heisenberg model choose the Lagrangians with opposite $Z$-slopes
of Lemma~\ref{glt:polar}. On the argument space $D$ the centralizer acts by
$f(x)\mapsto|\det_{\RR}(h|_D)|^{-1/2}f(h^{-1}x)$. Fourier transform intertwines
the two choices. Write $\operatorname{Wh}^{\mathrm n}$ for the resulting neutral
action and $\operatorname{Wh}^{\mathrm{col}}$ for conjugation and coefficient
action alone in the column model. For a column group $N$ let
$\Delta_N(h)=|\det_{\RR}(\operatorname{Ad}(h)|_{\operatorname{Lie}N})|$.

\begin{lemma}\label{glt:convert-lemma}
For either group the comparison of Lemma~\ref{glt:polar} identifies the
neutral quotient with a twist of the column quotient. As representations of
the triple centralizer,
\begin{equation}\label{glt:conversion}
 \operatorname{Wh}^{\mathrm n}\simeq
 \operatorname{Wh}^{\mathrm{col}}\otimes\Delta_N^{-1/2}.
\end{equation}
\end{lemma}
\begin{proof}
At one crossing let $U$ have all the grades at most $-1$, and let $M$ be a
polarized subgroup. Write $L$ for the Lagrangian used in $M$ and $D$ for
its complementary Lagrangian, so $D$ is the argument space for the oscillator.
For a fixed centralizer element write $\Delta(L),\Delta(D)$ for its absolute
real determinants on these spaces. They satisfy $\Delta(L)\Delta(D)=1$
by the symplectic pairing. In the passage from $U$ to $M$, the oscillator
contributes $\Delta(D)^{-1/2}$. Lemma~\ref{joint:normalizer} for $M\subset U$
contributes the determinant $\Delta(D)$ on $\operatorname{Lie}(U)/\operatorname{Lie}(M)$.
The product is $\Delta(L)^{-1/2}$.

For the two Lagrangians at the same crossing, the grades below $-1$ are
identical. Multiplying both comparisons by the inverse square root of their
common determinant gives the twist by the full determinant of each polarized
algebra. These comparisons compose along the path of Lemma~\ref{glt:polar}.
At the neutral end each full negative grade has absolute determinant one.
Indeed the trace pairing identifies its dual with the opposite grade, and a
Weyl element of the triple identifies the two grades equivariantly. At the
column end the polarized algebra is $\operatorname{Lie}N$. This gives
\eqref{glt:conversion}, including on disconnected components.
\end{proof}

\begin{theorem}\label{glt:neutral}
Let $E$ be a Casselman--Wallach representation of $\GL(V)$ and let $e$ have
rank $c$ over $\mathbb D$. Let $Z_j(E)=H_j^{\mathcal S}(G,\omega^\infty
\widehat\otimes E)$. If $a<c$ then $\operatorname{Wh}_e(Z_j(E))=0$
for all $j$. If $a\ge c$, let $W$ have dimension $a-c$ and $B_0=M_1$.
Let $e_V$ have the strings of $e$ shortened by one, with empty strings
omitted and $\dim_{\mathbb D}W$ strings of length one adjoined. For every
$j\ge0$ there is a $C_B$-equivariant topological isomorphism
\begin{equation}\label{glt:neutral-formula}
 \operatorname{Wh}^{\mathrm n}_e(Z_j(E))\simeq
 H_j^{\mathcal S}\bigl(\GL(W),\omega_{W,B_0}^\infty\widehat\otimes
                        \operatorname{Wh}^{\mathrm n}_{e_V}(E)\bigr).
\end{equation}
On the right $h$ acts through $h_0$ on the half-density oscillator and
through $k(h)$ on the source quotient. When $c=a$, degree zero is pullback
along $k$ with trivial $\GL(M_1)$-action and the positive degrees vanish.
\end{theorem}
\begin{proof}
For $a<c$ the target complex is acyclic by Theorem~\ref{glt:matrix}.
The assertion follows from Propositions~\ref{joint:descent} and~\ref{thm:joint-edge}.
When $t=1$ both nilpotents are zero, $B_0=B$ and $W=V$. In this case
\eqref{glt:neutral-formula} is the definition of $Z_j(E)$ in the Fourier model.
Assume henceforth that $a\ge c$ and $t\ge2$.

Let $\Delta_B=\Delta_{N_1}$ and $\Delta_V=\Delta_{N_V}$. The only moving
slots of $\mathfrak n_V$ under $g\in\GL(W)$ are the maps $W\to V_j$ for
$j\ge3$. Thus $\Delta_V(g)=d(g)^{-\sum_{j\ge3} b_j}$, and
$d^{(b-b_1-b_2)/2}$ in \eqref{glt:residual-chains} is precisely the source
correction in Lemma~\ref{glt:convert-lemma}. By Lemma~\ref{glt:polar},
Theorem~\ref{gz:whittaker-exact}, the source
column complex has no positive homology and has closed boundaries in degree zero.
By Lemma~\ref{pre:strict} the augmentation remains a quasi-isomorphism
after tensoring with the nuclear oscillator, the finite-dimensional exterior
power and the character, and then taking $K_W$-invariants. The outer
complex is bounded, so its total map is again a quasi-isomorphism. Thus
Corollary~\ref{glt:shortened} computes the joint complex with the stated
$\GL(W)$-coefficient, and Proposition~\ref{thm:joint-edge} gives
\eqref{glt:neutral-formula} as an isomorphism of topological vector spaces.

To check $C_B$-equivariance let $k=k(h)$. The simultaneous substitution
by $(k,h)$ fixes each successive reference injection and its affine equations.
Let $k^{(j)}$ act on $V^{(j)}=W\oplus\bigoplus_{2\le i\le j}V_i$. Recall that
$a_j=\dim_{\mathbb D} V^{(j)}=a-\sum_{i>j}b_i$. The initial scalar in the dual matrix model
is $d(k)^{b/2}d(h)^{-a/2}$. Inverse Fourier transform in $Y_j$ introduces
the inverse Jacobian of $Y_j\mapsto h_j^{-1}Y_j k^{(j)}$. On the final fiber at
$Q_2=0$ the product is
\begin{equation}\label{glt:scalar}
 \begin{aligned}
 F(h)&=d(k)^{b/2}d(h)^{-a/2}
                \prod_{j=2}^t d(h_j)^{a_j}d(k^{(j)})^{-b_j}\\
     &=\Delta_B(h)^{1/2}\Delta_V(k)^{1/2}d(h_0)^{-w/2}.
 \end{aligned}
\end{equation}
For the second equality let $z_i=\log d(h_i)$, $K_0=\sum_{i\ge2}z_i$, taking
$z_2=0$ if $t=1$. Each rectangular block contributes the determinant of its
left action divided by that of its right action. Hence
\[
 \log\Delta_B(h)=\sum_{j>i\ge1}(b_i z_j-b_j z_i),\qquad
 \log\Delta_V(k)=\sum_{j>i\ge2}(b_i z_j-b_j z_i)+w\sum_{j\ge3}z_j .
\]
Their sum minus $w(z_1-z_2)$ equals
$(a+b)K_0-az_1-4\sum_{j>i\ge2} b_j z_i-2\sum_{j\ge2} b_j z_j$.
Since $a_j=a-\sum_{i>j}b_i$, this is twice the logarithm of the first line
of \eqref{glt:scalar}.
For the target action alone the simultaneous fiber operator is accompanied
by $F_1(g)\mapsto F_1(k^{-1}g)$ on the section induced from $J$ to $G$.
Let $\alpha=\operatorname{Ad}(k)$. It normalizes $J$ and
$J_0=N_V\rtimes\GL(W)$ and fixes $\GL(W)$ pointwise.
Thus $K_W$ is a preserved maximal compact subgroup for both stabilizers.
The coefficient $E$ is Casselman--Wallach and hence nuclear. For $J\subset G$
use the first case of Lemma~\ref{joint:normalizer-complex} after the tensor
identity has inserted $E(k)$.

For $J_0\subset J$ use the second case. Indeed the variable $Q_2$ in
Corollary~\ref{glt:shortened} transforms by $Q_2\mapsto h_2^{-1}Q_2$
in the pullback on functions. This is precisely the pullback by
$\alpha^{-1}$ on $J_0\backslash J$, as one sees on the translation
block $u:W\to V_2$. The coefficient already contains $E(k)$.
The two Jacobians therefore multiply to
\[
 \frac{j_G(\alpha)}{j_J(\alpha)}
 \frac{j_J(\alpha)}{j_{J_0}(\alpha)}
 =\Delta_V(k)^{-1},
\]
since $G$ is unimodular and $d\alpha$ is the identity on $\mathfrak{gl}(W)$.
The exterior action on the inner chains is conjugation by $k$.
Including the neutral target correction now leaves
\[
 F(h)\Delta_V(k)^{-1}\Delta_B(h)^{-1/2}
 =\Delta_V(k)^{-1/2}d(h_0)^{-w/2}.
\]
The two factors give the neutral source correction and the half-density for
$Q_0\mapsto h_0^{-1}Q_0$. When $c=a$ the residual group is trivial and
the oscillator is a line with trivial action. This proves the last assertion.
\end{proof}

We check the central action in \eqref{glt:neutral-formula}. Let $z$ be a nonzero
element of the center of $\mathbb D$ and let $h=zI_B$. A central element of a
group acts trivially on the Schwartz homology of that group. Indeed, its action
on each term of a strong relatively projective resolution lifts the coefficient
endomorphism and becomes the identity on coinvariants. On the left of
\eqref{glt:neutral-formula} we can therefore combine $h$ with the source
action of $zI_V$. By \eqref{pre:density} the pair $(zI_V,zI_B)$ acts trivially
on the oscillator, since the substitution is the identity and the two
determinant factors cancel.

On the right we may similarly combine $h$ with $zI_W$ acting through
$\GL(W)$. Let $\iota:\GL(W)\to\GL(V)$ extend an operator by the identity
on the chosen frames. Then
\[
 k(h)\iota(zI_W)=zI_V,\qquad
 \omega_{W,B_0}^\infty(zI_W,zI_{B_0})=1 .
\]
Scalar matrices act trivially by conjugation on the Whittaker groups and
their Heisenberg spaces. Thus on both sides the action of $h$ is induced
by $E(zI_V)$. In particular, if $E$ has central character $\chi_E$, the
scalar is $\chi_E(zI_V)$ in every degree.

\subsection{Consequences for individual lifts}

\begin{corollary}\label{glt:minimal-degree}
Let $E$ be Casselman--Wallach and $c=\operatorname{rank}_{\mathbb D} e$.
If $a<c$, then $\operatorname{Wh}_e(Z_j(E))=0$ in all degrees.
For $a=c$ one has $\operatorname{Wh}_e(Z_j(E))=0$ for $j>0$ and
$\operatorname{Wh}^{\mathrm n}_e(Z_0(E))\simeq\operatorname{Wh}^{\mathrm n}_{e_V}(E)$
with the pullback action of Theorem~\ref{glt:neutral}.
\end{corollary}
\begin{proof}
For $a<c$ the target chains in Theorem~\ref{glt:matrix} are acyclic.
Propositions~\ref{joint:descent} and~\ref{thm:joint-edge} give vanishing.
For $a=c$ the residual group is trivial and the oscillator of its zero
symplectic space is the trivial line. Apply \eqref{glt:neutral-formula}.
\end{proof}

\section{Wavefront cycles of individual homological theta lifts}\label{sec:cycles}

The transfer formulas give a test for each target orbit in a fixed homological
degree. We apply the Archimedean M\oe glin--Waldspurger theorem to determine
which of these tests compute cycle multiplicities. We then calculate the
same multiplicities for induced representations by counting real flags.

\subsection{Associated cycles and the leading character}\label{gz:richardson}

Let $G$ be the group of real points of a reductive algebraic group. For a nilpotent $e$ fix
a neutral grading $H$ with $[H,e]=2e$. Recall that $\mathfrak n_e$ is the sum
of the negative grades and
$\operatorname{Wh}_e(A)=H_0(\mathfrak n_e;A\widehat\otimes S_e^\vee)$.
The differential of $S_e^\vee$ on grades at most $-2$ is
$-2\pi i\langle e,-\rangle$. We use the invariant pairing to identify adjoint
and coadjoint orbits.

Let $\mathfrak p$ be the complexified noncompact summand for $G$ and let
$K_{\CC}$ be the complexification of its full maximal compact subgroup.
For a Harish--Chandra module $M$ choose a good $K$-stable filtration,
so that $\gr M$ is finitely generated over $\operatorname{Sym}(\mathfrak p)$.
Its associated variety is $\Supp\gr M\subset\mathfrak p^*$. Let
$\operatorname{AC}(M)$ be the cycle of the components of largest dimension in
this support, weighted by the lengths of the localizations of $\gr M$ at their
generic points.
For a real nilpotent orbit $\mathcal O$ write $\mathcal Q=\operatorname{KS}(\mathcal O)$
for the Kostant--Sekiguchi orbit corresponding to $2\pi i\mathcal O$
in the Fourier convention below. In particular,
$\mathcal Q=\KS_{\rm AMW}^{-1}(\mathcal O)$ with the orbit labels of
\cite{AMW}. If $\mathcal Q=\coprod_\alpha\mathcal Q_\alpha$
is its decomposition into $K_{\CC}^{\circ}$-orbits, our convention is
\[
 [\overline{\mathcal Q}]=\sum_\alpha[\overline{\mathcal Q_\alpha}],
 \qquad m_{\mathcal Q}(\operatorname{AC}(M))
       =m_{\mathcal Q_\alpha}(\operatorname{AC}(M)).
\]
Indeed $K_{\CC}$ permutes the components transitively and transports the
localized modules isomorphically. The common coefficient is zero if the
component is absent. For a smooth representation we use its compact-finite module.

Let $\Theta_A$ denote the distribution character. We use the Fourier kernel
$e^{2\pi i\langle\xi,Y\rangle}$ for a real covector $\xi$ and a Lie algebra
element $Y$. On a real orbit $\mathcal O$ of dimension $2d$ let $d\beta_{\mathcal O}$
be the absolute value of the $d$-th exterior power of the Kirillov form divided
by $d!$. Thus scaling the orbit to $2\pi i\mathcal O$ and dividing its symplectic
volume by $(2\pi i)^d$ gives the same normalization.

Only the germ of the character at the identity enters the argument.
Let $\mathfrak g_{\RR}$ be the real Lie algebra, let $U$ be a neighborhood
of zero on which $\exp$ is a diffeomorphism onto its image and choose
$\chi\in C_c^\infty(U)$ equal to one near zero. For $t>0$ and an exponent
$d$ let
\begin{equation}\label{eq:scaled-character}
 \Theta^{(d)}_{A,t}(Y)=t^d\chi(tY)\Theta_A(\exp(tY)).
\end{equation}
We pull back the character on $t^{-1}U$ and extend the product by zero.
Equivalently, for a compactly supported smooth test density $f(Y)\,dY$,
\[
 \langle\Theta^{(d)}_{A,t},f\,dY\rangle
 =t^d\Theta_A\bigl((\exp\circ\delta_t)_*(\chi(tY)f(Y)\,dY)\bigr),
 \qquad \delta_tY=tY .
\]
For any two choices of $U$ and $\chi$, the dilated support of a fixed test
density lies in both neighborhoods where the cutoffs equal one for all
sufficiently small $t$. Both pushforwards then use the same exponential map.
The limit is independent of the cutoff and of the choice of the exponential neighborhood.

For a simple Casselman--Wallach representation $S$, let $m_{\mathcal O}(S)$
denote the coefficient of $[\overline{\mathcal O}]$ in $\WC(S)$, with zero
assigned to missing orbits. For finite-length $A$ let
$\WF(A)=\bigcup_{[A:S]>0}\Supp\WC(S)$ with ordinary real closures.
Let $\WC(A)$ be the sum of the terms of largest dimension in
$\sum_S[A:S]\WC(S)$. Both the support and cycle of zero are empty.

\begin{theorem}\label{thm:amw}
Let $G$ and $A$ be as above, with $A$ Casselman--Wallach, and let
$\mathcal O=Ge$ be a real nilpotent orbit. Then
\[
 \operatorname{Wh}_e(A)\ne0\quad\Longleftrightarrow\quad
 \mathcal O\subseteq\WF(A).
\]
If $\mathcal O$ is maximal in $\WF(A)$ for the real closure order, then
$\dim\operatorname{Wh}_e(A)=\sum_S[A:S]m_{\mathcal O}(S)$.
For simple $L$ one has
$m_{\mathcal O}(L)=m_{\KS(\mathcal O)}(\AC(L))$.
If $d$ is the complex dimension of the associated variety of $L$, then
\begin{equation}\label{eq:leading-cycle}
 \lim_{t\downarrow0}\Theta^{(d)}_{L,t}
 =\sum_{\dim_\RR\mathcal O=2d}
   m_{\operatorname{KS}(\mathcal O)}(\AC(L))\,\widehat{d\beta_{\mathcal O}} .
\end{equation}
\end{theorem}
\begin{proof}
\cite[Theorems~7.3, 7.5 and~8.3]{AMW} and
\cite[Theorem~1.4, (7.7), (7.10) and (7.17)--(7.21)]{SV00}.
\end{proof}

To check the normalization in \eqref{eq:leading-cycle}, let the covector
$\xi$ correspond to $e$ under our pairing. The real covector of
\cite{AMW} is $2\pi\xi$. Conjugation by $\exp((\log t)H/2)$ takes $e$
to $te$ for $t>0$. Thus this change preserves the real orbit, including
its sign. The map $\xi\mapsto 2\pi i\xi$ to the imaginary dual multiplies
the Kirillov form by $2\pi i$, since the form on action vectors $A,B$
is $\langle\xi,[A,B]\rangle$. Its $d$th power divided by $(2\pi i)^d d!$
therefore gives $d\beta_{\mathcal O}$ with the symplectic orientation.
The exponential Jacobian factor in \cite[(7.7)]{SV00} tends to one
smoothly on compact sets under $Y\mapsto tY$. Multiplying a convergent
family of distributions by this factor preserves the limit, by uniform
boundedness on each compact test space.

For a finite-length $A$ one must fix the dimension before adding coefficients.
At the largest associated dimension $d$ of its simple factors, the factors of
dimension $d_L<d$ contribute zero, since
$\Theta^{(d)}_{L,t}=t^{d-d_L}\Theta^{(d_L)}_{L,t}$ and the second factor
converges by \eqref{eq:leading-cycle}. The same rule
holds for $\AC(A)$ by localization of a compatible filtration at a generic
point of dimension $d$. In particular, coefficients at that dimension are
nonnegative and cannot cancel in an actual representation.

\subsection{The residual homology in each degree}

Let $(G,G')$ be a classical pair as in Sections~\ref{gz:derived}
and~\ref{glt:section}, and let $E$ be Casselman--Wallach with the matching
central character. For a neutral target triple $\gamma'$ define
$\mathcal R_{\gamma'}(E)$ as follows.

\begin{enumerate}
\item In Type~I the complex is zero if $X'$ is outside the image of
$T\mapsto TT^*$. Otherwise choose the descent of Theorem~\ref{gz:noninj}
and let $L$ be the isometry group of $\ker T$. With
$W_\gamma(E)=H_0(\mathfrak n; S_{\check\gamma}\widehat\otimes E)$
and the action in \eqref{gz:actual-frame-L-action}, let
\[
 \mathcal R_{\gamma'}(E)=C_\bullet(\mathfrak l,K_L;
               \omega_{\mathrm{res}}^\infty\widehat\otimes W_\gamma(E)).
\]
\item In Type~II let $c$ be the rank of $X'=e$ and $a$ the source size.
If $c>a$ the complex is zero. Otherwise let $W$ have dimension $a-c$
and let $B_0$ be the multiplicity space of strings of length one. Shorten
each string by one, discard empty strings and adjoin $\dim_F W$ singletons
to obtain $e_V$. For a maximal compact $K_W$ of $\GL(W)$ let
\[
 \mathcal R_{\gamma'}(E)=C_\bullet\bigl(\mathfrak{gl}(W)_{\CC},K_W;
    \omega_{W,B_0}^\infty\widehat\otimes\operatorname{Wh}^{\mathrm n}_{e_V}(E)\bigr).
\]
\end{enumerate}

For the cycle comparison let $G'$ be the real points of a reductive
algebraic group. Fix $j\ge0$. Let $\tau$ be a character of the target cover such that
$Z_j(E)\otimes\tau$ descends to a representation $A_j$ of $G'$. In the linear
model of Type~II we use a character of $G'$ itself. We may take $\tau=1$
whenever the target action is already linear.

\begin{theorem}\label{glt:all-target-multiplicities}
In either type, fix $j\ge0$ and let $A_j$ be the linear target representation
just specified. For every target orbit $\mathcal O'=G'X'$ we have
\[
 \mathcal O'\subseteq\WF(A_j)
 \quad\Longleftrightarrow\quad H_j(\mathcal R_{\gamma'}(E))\ne0.
\]
For $\mathcal O'$ maximal under real closure in $\WF(A_j)$,
\[
 \dim H_j(\mathcal R_{\gamma'}(E))
    =\sum_S[A_j:S]m_{\KS(\mathcal O')}(\AC(S)).
\]
Let $\mathcal T_j$ be the orbits of greatest dimension with nonzero
$H_j(\mathcal R_{\gamma'}(E))$. Then
\begin{align*}
 \WC(A_j)&=\sum_{\mathcal O'\in\mathcal T_j}
   \dim H_j(\mathcal R_{\gamma'}(E))\,[\overline{\mathcal O'}],\\
 \AC(A_j)&=\sum_{\mathcal O'\in\mathcal T_j}
   \dim H_j(\mathcal R_{\gamma'}(E))\,[\overline{\KS(\mathcal O')}].
\end{align*}
\end{theorem}
\begin{proof}
Proposition~\ref{prop:schwartz-finiteness} makes $Z_j(E)$ Casselman--Wallach.
A scalar twist has zero differential on the derived Lie algebra, which
contains the negative grades. The connected group $N'$ acts trivially on
the twisting line. Thus the twist preserves nonvanishing and dimension
of the Whittaker quotient. The normalization in Type~II only changes
the action on this quotient.

In Type~I Corollary~\ref{gz:height-transfer} and
Theorem~\ref{gz:equivariant-derived-transfer} identify the quotient before
twisting with $H_j(\mathcal R_{\gamma'}(E))$, including the vanishing
outside the image. In Type~II this is Theorem~\ref{glt:neutral}. Applying
Theorem~\ref{thm:amw} to $A_j$ gives the support test and the dimension at
each maximal orbit. Orbits in $\mathcal T_j$ are maximal, since a proper
boundary orbit has smaller dimension. At their dimension the coefficients
add in both cycles by \eqref{eq:leading-cycle} and localization. If no
test is nonzero, the test at $X'=0$ gives $A_j=0$, as required.
\end{proof}

\subsection{The compact stabilizer at a maximal orbit}\label{sec:compact-transfer}

Let $A$ be a finite-length Casselman--Wallach representation of $G'$.
Fix an orbit $\mathcal O'=G'X'$ maximal in $\WF(A)$ for real closure.
We first describe the action on its Whittaker quotient. We then take $A=A_j$
and identify this action on the residual homology.

Let $\theta'$ be a Cartan involution of $G'$, let $K'=(G')^{\theta'}$, and
let $\kappa_0$ be the Killing form on the derived Lie algebra. On this algebra
define $\mathcal D$ by
$\kappa_0(\mathcal D X,Y)=2\pi\langle X,Y\rangle$.
The two forms are invariant and nondegenerate there, so $\mathcal D$ is
invertible and commutes with $\operatorname{Ad}(G')$. In particular
$[\mathcal D X,Y]=\mathcal D[X,Y]=[X,\mathcal D Y]$. Thus
\begin{equation}\label{eq:compact-triple}
 (e_0,h_0,f_0)=(\mathcal D^{-1}Y',-H',\mathcal D X')
\end{equation}
is a triple with the same centralizer $C'=Z_{G'}(\gamma')$. Indeed
$[e_0,f_0]=[Y',X']=-H'$ and the weights of $e_0,f_0$ under $-H'$ are $2,-2$.
The positive grades for $h_0$ are our negative grades for $H'$. On them
$\kappa_0(f_0,Z)=2\pi\langle X',Z\rangle$. In particular this equality
on brackets identifies the two Heisenberg forms after rescaling the central
coordinate by $2\pi$.

Choose the representative and triple so that $\theta'e_0=-f_0$ and
$\theta'h_0=-h_0$. To do this, first choose a compatible triple for the orbit
of $i\mathcal D X'$ by \cite[(6.4)--(6.7)]{SV00} and then invert
\eqref{eq:compact-triple}. The homomorphism with upper, diagonal and lower
generators $f_0,-h_0,e_0$ gives
\[
 \zeta'=-h_0+i(e_0+f_0),\qquad
 \mathcal Q'=K'_{\CC}\zeta'=\KS(\mathcal O'),\qquad C'_K=C'\cap K'.
\]
We view $\zeta'$ as a covector via $\kappa_0$, extended by zero on the center.
An element of $K'$ fixing $\zeta'$ fixes $h_0$ and $e_0+f_0$, hence also
$[h_0,e_0+f_0]/2=e_0-f_0$. Thus $K'_{\zeta'}=C'_K$.

Let $p_K:\widetilde C'_K\to C'_K$ be the pullback of the metaplectic cover
for the action on $W'=\mathfrak g'_{-1}$ with form
$(u,v)\mapsto\kappa_0(f_0,[u,v])$. For $W'\ne0$ let
$D_0=-\theta'\operatorname{ad} f_0$ on $W'$. With
$(u,v)_{\theta'}=-\kappa_0(u,\theta'v)$ we have
$(D_0u,v)_{\theta'}=\kappa_0(f_0,[u,v])$. Thus $D_0$ is invertible and
skew-adjoint. Let $B'\subset S_{\gamma'}$ be the Gaussian line for the
positive complex structure $D_0(-D_0^2)^{-1/2}$. The group $C'_K$ commutes
with $D_0$, so its cover preserves $B'$. For $W'=0$ let $p_K$ be the identity
and $B'$ the trivial line.

For a simple factor $S$ of $A$ with $\mathcal O'\subseteq\WF(S)$, let
$N_S$ be the associated graded of its Harish--Chandra module for a good
$K'$-stable filtration. The orbit $\mathcal O'$ is maximal in $\WF(S)$,
since $\WF(S)\subseteq\WF(A)$. By Theorem~\ref{thm:amw} the nonzero
dimension of $\operatorname{Wh}_{X'}(S)$ equals the coefficient of
$\mathcal Q'$ in $\AC(S)$. The orbit therefore has the dimension of
$\Supp N_S$. Since the support is a finite union of nilpotent orbits,
$\mathcal Q'$ is open in it. On an invariant open neighborhood where the support is
$\mathcal Q'$, let $\mathcal I$ be its ideal. Write $R(C'_K)$ for the
ring of finite-dimensional complex representations. As in \cite[(10.3)]{AMW},
the restriction of the associated character is
\[
 \AC^{\mathrm{eq}}_{\mathcal Q'}(S)|_{C'_K}
 =\sum_{a\ge0}
   \left[(\mathcal I^a N_S/\mathcal I^{a+1}N_S)(\zeta')|_{C'_K}\right]
 \quad\text{in } R(C'_K).
\]
Here $(\zeta')$ denotes the fiber. The sum is finite since a power of
$\mathcal I$ kills $N_S$ on this neighborhood. We take the fiber at this
one point even when $\mathcal Q'$ is disconnected. In the sums below we
omit factors $S$ with $\mathcal O'\not\subseteq\WF(S)$.

\begin{theorem}\label{thm:compact-simple}
Let $G'$ be the full group of real points of a reductive algebraic group,
let $K'$ be its full maximal compact subgroup and let $S$ be an irreducible
Casselman--Wallach representation of $G'$. If $\mathcal O'$ is maximal among
its real Whittaker orbits, then for the metaplectic action on the quotient,
\[
 [\operatorname{Wh}_{X'}(S)|_{\widetilde C'_K}]
  =[B'^\vee]\,p_K^*\bigl(\AC^{\mathrm{eq}}_{\mathcal Q'}(S)|_{C'_K}\bigr).
\]
\end{theorem}
\begin{proof}
\cite[\S10, Theorem~10.16 and Corollary~10.17]{AMW}.
\end{proof}

Here we use the version of \cite{AMW} containing the compact stabilizer
comparison in Section~10. Its Corollary~10.17 applies to the full group of
real points, including the full even orthogonal group. The construction
uses a filtration stable under the full $K'$ and an equivariant map for
the inverse image of $K'_{\zeta'}=C'_K$. Thus the identity holds on every
component of $\widetilde C'_K$. Restriction to the identity component
alone would lose this information.

\begin{lemma}\label{lem:compact-series}
Let $A$ be a finite-length Casselman--Wallach representation of $G'$ and
let $\mathcal O'$ be maximal in $\WF(A)$ for real closure. Then
\begin{equation}\label{eq:compact-series}
 [\operatorname{Wh}_{X'}(A)|_{\widetilde C'_K}]
  =[B'^\vee]\,p_K^*\left(
       \sum_S[A:S]\,\AC^{\mathrm{eq}}_{\mathcal Q'}(S)|_{C'_K}\right).
\end{equation}
\end{lemma}
\begin{proof}
Choose a composition series $0=A^0\subset\cdots\subset A^m=A$ with
$S_i=A^i/A^{i-1}$. The sequences are strict in the Casselman--Wallach
category. Theorem~\ref{gz:whittaker-exact} gives exact sequences
\[
 0\longrightarrow\operatorname{Wh}_{X'}(A^{i-1})
 \longrightarrow\operatorname{Wh}_{X'}(A^i)
 \longrightarrow\operatorname{Wh}_{X'}(S_i)\longrightarrow0 .
\]
Every arrow commutes with the diagonal action on the coefficient tensored
with $S_{\gamma'}^\vee$. By Theorem~\ref{thm:amw} the last term is zero
if $\mathcal O'$ is absent from $\WF(S_i)$. Otherwise $\mathcal O'$ is
maximal there and hence maximal among the Whittaker orbits of $S_i$.
The quotient is finite dimensional, and \eqref{eq:compact-triple} gives
the character and the grading of Theorem~\ref{thm:compact-simple}.
Adding the classes in the exact sequences gives \eqref{eq:compact-series}.
\end{proof}

We now take $A=A_j$. Since $\mathcal O'\subseteq\WF(A_j)$,
Theorem~\ref{glt:all-target-multiplicities} gives nonzero residual homology.
Thus a frame $T$ exists in Type~I, and $c\le a$ in Type~II.

In Type~I, $u\mapsto-uT$ identifies $W'$ with $W_t$ after scaling the
central coordinate by $2\pi$. The identity $cT=T\alpha_T(c)$ shows
that this map intertwines the two actions of $C'$. For
$\widetilde c=(c,a_t)\in\widetilde C'_K$ choose a lift $\widetilde c'$ of
$c$ in the ambient target cover. Let $\rho_j(c,\widetilde c',a_t)$ denote
the action of \eqref{gz:actual-frame-C-action} on residual homology. If
$W'=0$, use $a_t=1$ in the sign cover of the zero summand.
In Type~II let $\rho_j^{\mathrm n}$ be the action on the right of
\eqref{glt:neutral-formula}.

\Needspace{12\baselineskip}
\begin{theorem}\label{thm:compact-residual}
Let $(G,G')$ be a classical dual pair of Type~I or II and let $E$ be a
Casselman--Wallach representation with matching central character. Suppose
$G'$ is the group of real points of a reductive algebraic group. Fix $j\ge0$
and a character $\tau$ for which $Z_j(E)\otimes\tau$ descends to $A_j$ on $G'$.
Let $\mathcal O'$ be maximal in $\WF(A_j)$ for real closure, with the compatible
choice in \eqref{eq:compact-triple}. Let $\mathcal H_j=H_j(\mathcal R_{\gamma'}(E))$ and
$\mathcal Q'=\KS(\mathcal O')$.
\begin{enumerate}
\item In Type~I give $\mathcal H_j$ the action
$\rho_j^\tau(\widetilde c)=\tau(\widetilde c')\rho_j(c,\widetilde c',a_t)$.
Then in $R(\widetilde C'_K)$,
\begin{equation}\label{eq:compact-I}
 [(\mathcal H_j,\rho_j^\tau)]
  =[B'^\vee]\,p_K^*\left(
       \sum_S[A_j:S]\,\AC^{\mathrm{eq}}_{\mathcal Q'}(S)|_{C'_K}\right).
\end{equation}
\item In Type~II use the linear model \eqref{pre:density}. Then in $R(C'_K)$,
\begin{equation}\label{eq:compact-II}
 [(\mathcal H_j,\rho_j^{\mathrm n})|_{C'_K}\otimes\tau|_{C'_K}]
       =\sum_S[A_j:S]\,\AC^{\mathrm{eq}}_{\mathcal Q'}(S)|_{C'_K}.
\end{equation}
\end{enumerate}
\end{theorem}
\begin{proof}
Proposition~\ref{prop:schwartz-finiteness} gives finite length, so
Lemma~\ref{lem:compact-series} applies to $A_j$. The character $\tau$ is
trivial on $N'$. It therefore tensors the action on the Whittaker quotient
by its restriction to the stabilizer.

In Type~I, \eqref{gz:cover-signs} shows that changing the ambient lift by
a sign $\varepsilon$ multiplies $\rho_j$ by $\varepsilon$. Since the twisted
action descends, $\tau$ contributes $\varepsilon^{-1}$. Thus the product is
independent of the ambient lift. Changing $a_t$ alone by a sign retains
the inverse sign of the dual oscillator. By
Theorem~\ref{gz:equivariant-derived-transfer},
the resulting action is the action on $\operatorname{Wh}_{X'}(A_j)$.
Equation~\eqref{eq:compact-series} gives \eqref{eq:compact-I}.

In Type~II the centralizer preserves the two Lagrangians of
Section~\ref{glt:centralizer}. On the argument space $D$ let
$U(c)\phi(x)=|\det_{\RR}(c|_D)|^{-1/2}\phi(c^{-1}x)$.
Both $U(c)$ and the dual metaplectic operator $\Omega^\vee(\widetilde c)$
implement the action of $c$ on the same irreducible Heisenberg representation.
By Schur's lemma $\Omega^\vee(\widetilde c)=b(\widetilde c)U(c)$ for a scalar
$b(\widetilde c)$. For $c\in C'_K$ the determinant
has absolute value one, so $U(c)$ fixes evaluation at zero. A generator
$\beta^*$ of $B'^\vee$ has nonzero value at zero. Indeed its annihilation
equations have the form $\partial_x\beta^*=-Qx\beta^*$ in real coordinates,
with $Q$ complex symmetric and $\operatorname{Re}Q>0$. Their solutions are
$\beta^*(0)\exp(-x^t Qx/2)$.
Evaluating $\Omega^\vee(\widetilde c)\beta^*$ at zero shows that the
scalar $b(\widetilde c)$ is the value of the character of $B'^\vee$.
For $W'=0$ both operators are the identity.
Thus Theorem~\ref{glt:neutral} gives
\[
 \operatorname{Wh}_{X'}(A_j)|_{\widetilde C'_K}
 \simeq B'^\vee\otimes
 p_K^*\bigl((\mathcal H_j,\rho_j^{\mathrm n})|_{C'_K}\otimes\tau|_{C'_K}\bigr).
\]
Cancel the line in \eqref{eq:compact-series}. Pullback is injective on
representation rings since $p_K$ is surjective. This proves
\eqref{eq:compact-II}. At $X'=0$ the quotient is $A_j$, $C'_K=K'$ and
the line is trivial. Maximality of zero forces all factors to be finite
dimensional, so the formula reduces to additivity of their $K'$-classes.
\end{proof}

\subsection{Induced characters and real flags}

Let $Q=MU$ be a real parabolic subgroup with Levi factor $M$ and
unipotent radical $U$. Let $X=G/Q$, $d=\dim_\RR X$ and
$I(\sigma)=\operatorname{Ind}_Q^G(\sigma)$ with normalized induction.
In this calculation $\mathfrak m_\RR$ and $\mathfrak u_\RR$ denote the
real Lie algebras of $M$ and $U$. We use the scaled characters of
\eqref{eq:scaled-character} on both groups. We use the finite-dimensional case of
the following lemma to count flags and its general form to compare
multiplicities in
Corollary~\ref{glt:top-cycle-induction}.

\begin{lemma}\label{glt:levi-limit}
Let $\sigma$ be a Casselman--Wallach representation of $M$. Suppose that
$\Theta^{(h)}_{\sigma,t}$ converges as $t\downarrow0$ to a distribution $B$
on the real Lie algebra of $M$. Then
$\Theta^{(d+h)}_{I(\sigma),t}$ converges to a limit depending linearly
on $B$. In particular, equal limits at exponent $h$ on $M$ give equal
limits at exponent $d+h$ on $G$.
\end{lemma}
\begin{proof}
Fix a compactly supported smooth density $f(a)\,da$ on $\mathfrak g_\RR$.
For small $t>0$ the cutoff $\chi(ta)$ is one on its support. For
$A=I(\sigma)$ the character identity to be evaluated is
\[
 \langle\Theta^{(d+h)}_{A,t},f\,da\rangle
 =t^{d+h}\operatorname{Tr}\left(\int_{\mathfrak g_\RR}
                         f(a)\pi_A(\exp(ta))\,da\right).
\]
In a coordinate patch of $X$ choose a smooth local section $s$ of
$G\to X$. Localize the trace in $x$ by a partition of unity with compact
supports inside these patches. If $a$ lies in the support of $f$ and $t$
is small, $y=\exp(-ta)x$ belongs to the same patch as $x$.
The element $q=s(x)^{-1}\exp(ta)s(y)$ fixes the base point of $X$ and
thus lies in $Q$. The map from the fiber at $y$ to that at $x$ is
$\sigma(q_M)$ times the normalization character of $q$, where $q_M$ is
the Levi projection. The scalar tends smoothly to one.

Change variables from $a$ to
\[
 v=\frac{y-x}{t},\qquad Y=\frac{\log q_M}{t},\qquad
 u=\operatorname{pr}_{\mathfrak u_\RR}(\operatorname{Ad}(s(x)^{-1})a).
\]
The subtraction uses the chart, and the projection uses a fixed
complement containing $\mathfrak m_\RR$. Both numerators vanish at $t=0$,
so the map extends smoothly. Let $a_X$ be the infinitesimal action of $a$.
At $t=0$ the first component is $-a_X(x)$, surjective by transitivity.
On its kernel we have $\operatorname{Ad}(s(x)^{-1})a\in\mathfrak q_\RR$
and $y=x$ for every $t$. There $Y,u$ are exactly the two projections of
$\operatorname{Ad}(s(x)^{-1})a$ onto $\mathfrak m_\RR,\mathfrak u_\RR$.
Thus the limiting linear change of variables is invertible. By the
inverse function theorem and compactness, finitely many patches suffice
for all small $t$, after partitioning the support of $f$ as well.

Write $a_t(x,v,Y,u)$ for the local inverse and
$da=J_t(x,v,Y,u)\,dv\,dY\,du$ for its absolute Jacobian. Let
$F_t(x,v,Y,u)$ be the product of $f(a_t)$, $J_t$, the partition functions
and the normalization character. In each patch the integral operator
has kernel relative to $dy$ given by
\[
 t^{-d}\int_{\mathfrak m_\RR}\int_{\mathfrak u_\RR}
   F_t\bigl(x,(y-x)/t,Y,u\bigr)\,\sigma(\exp(tY))\,du\,dY .
\]
The factor $t^{-d}$ comes from $dv=t^{-d}dy$. The initial test
density was pushed forward from the Lie algebra, so the change of
variables to the group is already included in this integral.

For fixed $t>0$ the kernel in $(x,y)$ takes values in the operators of
trace class on a Hilbert globalization of $\sigma$. Indeed the fiber
operator is integration against a smooth family of compactly supported
test densities on $M$, using $Y\mapsto\exp(tY)$. The estimate of
\cite[(4.1)]{AMW} bounds its trace norm by a finite sum of $L^1$ norms
of derivatives of the density. It applies here because the compact
multiplicities of $\sigma$ are sums of those of its finitely many simple
factors and hence are polynomially bounded. Applying the same estimate
after differentiation in $x,y$ gives smoothness in trace norm. The trace
is the integral of the diagonal trace. To see this locally, cut the
kernel off in both variables and expand on coordinate cubes in a Fourier
series. Its coefficients decay rapidly in trace norm by differentiation,
so the diagonal sum and the operator trace converge absolutely and agree
term by term.

On the diagonal $v=0$. The power $t^d$ cancels the Jacobian above,
and the remaining factor $t^h$ scales the character of $M$.
Thus each patch contributes
\[
 \langle\Theta^{(h)}_{\sigma,t},f_t(Y)\,dY\rangle,\qquad
 f_t(Y)=\int_X\int_{\mathfrak u_\RR} F_t(x,0,Y,u)\,du\,dx ,
\]
where $dx$ is coordinate density on the patch and the integrand is
extended by zero. The functions $F_t$ are smooth down to $t=0$ and
supported in a common compact set in the new coordinates. In particular
the Levi cutoff is one on the relevant support for small $t$. We have
$f_t\to f_0$ in the test space. Uniform boundedness on this compact
test space gives the limit $\langle B,f_0\,dY\rangle$. The map
$f\mapsto f_0$ is continuous on each fixed compact support and independent
of $\sigma$. Summing the finitely many patches proves the lemma.
\end{proof}

The cotangent moment map $\mu:T^*X\to\mathfrak g_\RR^*$ is given by
$\langle\mu(x,\zeta),a\rangle=\zeta(a_X(x))$. Let $dL$ denote Liouville
measure on $T^*X$.

\begin{corollary}\label{gz:induced-leading-character}
Let $\sigma$ be a finite-dimensional smooth representation of $Q$ and
$A=\operatorname{Ind}_Q^G(\sigma)$. Then
\[
 \lim_{t\downarrow0}\Theta^{(d)}_{A,t}
       =(\dim\sigma)\widehat{\mu_*dL}
 \qquad\text{in }\mathcal D'(\mathfrak g_{\RR}).
\]
\end{corollary}
\begin{proof}
First suppose that $\sigma$ is inflated from $M$. Its character at
$\exp(tY)$ tends to $\dim\sigma$ on compact sets, so we may take $h=0$
and $B=\dim\sigma$ in Lemma~\ref{glt:levi-limit}. At $t=0$ the
normalization character is one. The restriction to $v=0$ with the
Jacobian $J_0$ integrates along the kernel of $a\mapsto-a_X(x)$.
Writing this restriction with the delta distribution and adding the
partition functions gives the limit on $f(a)\,da$ as
\[
 (\dim\sigma)\int_X\int_{\mathfrak g_{\RR}}
                  f(a)\delta_0(a_X(x))\,da\,dx.
\]
Here $\delta_0$ uses Lebesgue density in the tangent coordinates dual to
the cotangent coordinates. The product with $dx$ is independent of the chart.

To justify Fourier inversion, fix metrics on $X$ and $\mathfrak g_{\RR}$.
Transitivity makes $a\mapsto a_X(x)$ surjective, so its dual
$\mu_x=\mu|_{T_x^*X}$ is injective. For $d>0$ the function
$\|\mu_x(\zeta)\|$ has a positive minimum $c$ on the compact unit cosphere
bundle. Thus $\|\mu_x(\zeta)\|\ge c\|\zeta\|$, and $\mu$ is proper.
The inverse image of a ball of radius $R$ about zero lies in the disk
bundle of radius $R/c$, giving $(\mu_*dL)(B_R)=O(R^d)$ for $R\ge1$.
For $d=0$ the measure is a finite sum of point masses. In either case
$\mu_*dL$ is tempered. In particular $\widehat f(\mu_x(\zeta))$ is absolutely
integrable on $T^*X$. Fourier inversion on $T_xX$ gives
\[
 \int_{\mathfrak g_{\RR}} f(a)\delta_0(a_X(x))\,da
    =\int_{T_x^*X}\widehat f(\mu_x(\zeta))\,d\zeta .
\]
The fiber density dual to the coordinate density $dx$ satisfies
$dx\,d\zeta=dL$. Integration over $X$ proves the formula with the
normalization of \eqref{eq:leading-cycle}.

For general $\sigma$ let $V$ be its space and filter it by
$V_i=\mathfrak u_\RR^i V$, the spans of products of $i$ infinitesimal
actions on $V$. These are $Q$-stable. Choose a grading element in the
split center of $\mathfrak m_\RR$ with positive weights on
$\mathfrak u_\RR$. Each weight vector of $\mathfrak u_\RR$ raises
generalized weights on $V$ by a positive amount, so $V_i=0$ for large $i$.
The connected group $U$ acts trivially on each $V_i/V_{i+1}$.
Induction preserves this filtration and its quotients, since a local
smooth lift of a section over $X$ can be patched by a partition of unity.
Adding the characters of the successive quotients gives the formula
with coefficient $\sum_i\dim(V_i/V_{i+1})=\dim\sigma$.
\end{proof}

Let $Q_x$ be the stabilizer of $x\in X$ with
nilradical $\mathfrak n_{Q_x}$ in its Lie algebra.

\begin{lemma}\label{glt:flag-fiber}
If $\dim_\RR Ge=2d$, then the fiber $\mu^{-1}(e)$ identifies with
the finite set of flags $x$ such that $e\in\mathfrak n_{Q_x}$.
Every such flag is fixed by the neutral grading element $H$.
\end{lemma}
\begin{proof}
Let $d=\dim_\mathbb R X$. The cotangent fiber at $x$ maps injectively onto
$\mathfrak q_x^\perp=\mathfrak n_{Q_x}$ by the moment map. Thus $\mu^{-1}(e)$
is identified with the flags $x$ satisfying $e\in\mathfrak n_{Q_x}$.
These flags form a closed subset of the compact space $X$, since
$\mathfrak q_x^\perp$ is a vector subbundle of the trivial bundle
$X\times\mathfrak g^*$. At a cotangent point over $e$,
the differential of $\mu$ on the $G$-orbit tangent maps onto $T_e(Ge)$ by
equivariance. Since $\dim_\mathbb R(Ge)=2d=\dim_\mathbb R(T^*X)$, this
differential is injective on the entire tangent space of $T^*X$.
Hence the fiber is discrete and compact, so it is finite. The dilation
$\exp((\log t)H)$ preserves this finite set of flags, because it scales
$e$ by $t^2$. Therefore every flag in the fiber is fixed by the dilation.
\end{proof}

\begin{theorem}\label{gz:richardson-wh-multiplicity}
Let $G$ be the real points of a reductive algebraic group and $Q$ a
real parabolic subgroup. Let $A=\operatorname{Ind}_Q^G(\sigma)$
for a finite-dimensional smooth representation of its Levi,
inflated to $Q$. Let $X=G/Q$ and let $e$ be a real nilpotent
with $\dim_\mathbb R(G e)=2\dim_\mathbb R X$. Use the invariant
pairing to identify $e$ with a real covector. Then
\[
 \dim H_0(\mathfrak n_e;A\widehat\otimes S_e^\vee)
       =(\dim\sigma)\#\mu^{-1}(e)
       =m_{\operatorname{KS}(Ge)}\bigl(\operatorname{AC}(A)\bigr).
\]
If $\mu^{-1}(e)$ is empty, both coefficients are zero. If in addition
this induced representation $A$ is isomorphic to a lift $Z_j(E)$ with
Casselman--Wallach source coefficient $E$ and target $G$, then for a neutral
triple $\gamma'$ at $e$ the common value is $\dim H_j(D_{\gamma'}(E))$.
\end{theorem}
\begin{proof}
Let $d=\dim_\RR X$.
At a point $z\in\mu^{-1}(Ge)$ the infinitesimal $G$-action spans $T_z(T^*X)$
by the dimension argument of Lemma~\ref{glt:flag-fiber}. On two action vectors
the symplectic form evaluates, up to the choice of sign, as
$\langle\mu(z),[Y_1,Y_2]\rangle$. Thus each local sheet over $Ge$ carries
Liouville measure to the symplectic volume of the real orbit. Equivariance
makes the sheet count constant on $Ge$, so the restriction of $\mu_*dL$
to this orbit is $\#\mu^{-1}(e)\,d\beta_{Ge}$. By
Corollary~\ref{gz:induced-leading-character} the scaled character has a limit
at exponent $d$. No constituent can have associated dimension $d'>d$.
Otherwise, taking $d'$ largest and scaling at $d'$ would give zero, whereas
Equation~\eqref{eq:leading-cycle} would give the Fourier transform of a nonzero
positive measure. Additivity in dimension $d$ and Fourier inversion now
give the coefficient of $Ge$ in the formula. If $Ge$ occurs, it has
largest dimension, so Theorem~\ref{thm:amw} identifies the coefficient
with $\dim\operatorname{Wh}_e(A)$. If it is absent, no larger orbit can
contain it in its closure and the same theorem gives a zero quotient.
Proposition~\ref{thm:joint-edge} proves the assertion about a theta lift.
\end{proof}

\section{Rank bounds and full-rank multiplicities}\label{sec:theta-applications}

\subsection{Jordan forms and flags over a division algebra}

From now on let $G=\GL_b(F)$, where $F=\RR,\CC$ or $\HH$, acting on a
right $F$-space. Identify matrices and covectors using the real trace
pairing. Let $\mathcal O_\lambda^F$ be the orbit with Jordan row lengths
$\lambda=(\lambda_1,\lambda_2,\ldots)$ over $F$. We write $\lambda'$ for the
partition of column lengths and $\lambda\preceq\mu$ if
$\sum_{i\le k}\lambda_i\le\sum_{i\le k}\mu_i$ for every $k$.
For a finite-length representation $A$, let
$\mathcal V(A)\subset\mathfrak{gl}_b(F)_\CC^*$ be the zero set of the PBW
symbols of its annihilator.

For a simple $L$ let $\mathcal F(L)$ be the union of the real orbits
maximal under closure among those with nonzero coefficient in the leading
character expansion, as in \cite[\S4.1, version~2]{GS19}. We identify
covectors with matrices by the trace pairing.

\begin{lemma}\label{glt:ann-support}
For an irreducible Casselman--Wallach representation $L$ of $\GL_b(F)$,
$\mathcal V(L)=\overline{\mathcal F(L)}^{\,\mathrm{Zar}}$ is the closure
of one complex nilpotent orbit.
\end{lemma}
\begin{proof}
\cite[Theorem~4.1, version~2]{GS19}.
\end{proof}

We relate the two support conventions. Let $M_L$ be the compact-finite
module of $L$. In \eqref{eq:leading-cycle} the orbits with nonzero
coefficient all have dimension $2\dim\Supp\gr M_L$, so none lies in the boundary of another. Hence
$\operatorname{WF}(L)$ is the ordinary closure of $\mathcal F(L)$,
including $\{0\}$ when $L$ is finite dimensional. Changing the Fourier
sign or scale does not change the partition, since any nonzero real
multiple of a nilpotent Jordan block is conjugate to it. Taking ordinary
closure leaves the complex Zariski closure unchanged.

Write $\mathcal V(L)=\overline{\mathcal O_{\CC}}$. Each real orbit is
Zariski dense in its complexification, since the real group is Zariski
dense in its connected complexification. The stabilizer Lie algebra
complexifies as well, so the real dimension of the orbit is the complex
dimension of its complexification. There are only finitely many real
nilpotent orbits. By irreducibility, one of their closures in the finite
union $\overline{\mathcal F(L)}^{\,\mathrm{Zar}}$ must be all of
$\mathcal V(L)$. Its complex orbit is $\mathcal O_{\CC}$. Every other
leading orbit has the same dimension and hence the same complex orbit.

Over $\RR$ the complex partition is $\lambda$. Over $\CC$ the two
partitions are $(\lambda,\lambda)$, since the two factors see a matrix
and its conjugate. Over $\HH$ the partition is
$(\lambda_1,\lambda_1,\lambda_2,\lambda_2,\ldots)$, since
$\HH\otimes_\RR\CC=M_2(\CC)$ and a Jordan string acts on two copies.
These rules are injective, so $L$ has a unique leading real partition.
They also preserve and reflect dominance. For doubled rows the even
partial sums double those of $\lambda$, and each odd sum is the average
of the adjacent even sums.

\begin{lemma}\label{glt:partition-closure}
For $F=\RR,\CC,\HH$ the orbit $\mathcal O_\lambda^F$ belongs to the
ordinary closure of $\mathcal O_\mu^F$ if and only if $\lambda\preceq\mu$.
\end{lemma}
\begin{proof}
On the orbit of $\lambda$ the rank of the $s$th power is
$R_\lambda(s)=\sum_i\max(\lambda_i-s,0)$. Ranks cannot increase in a
limit. This gives dominance, since
$\sum_{i\le k}\lambda_i=\min_{s\ge0}(ks+R_\lambda(s))$, with equality at
$s=\lambda_k$ after padding by zeros.

Conversely suppose that $\lambda\preceq\mu$ with $\lambda\ne\mu$.
At the first unequal row $\mu$ has an excess. Let $j$ be the first row
with a deficit and $i$ the last row of the first block of equal lengths
with that excess. Then $i<j$ and
$u=\mu_i\ge\lambda_i+1\ge\lambda_j+1\ge\mu_j+2=v+2$.
The row $j$ starts a block of equal lengths, since otherwise the previous
row would also have a deficit. Decrease $u$ by one and increase $v$ by
one. The rows remain ordered, and every affected partial sum had excess at
least one. The new partition therefore still dominates $\lambda$, and the
sum of the absolute row differences from $\lambda$ decreases by two.

To realize the move over $F$, start with strings $x_1,\ldots,x_{u-1}$
and $y_1,\ldots,y_{v+1}$ in the new partition, with each vector mapping to
its predecessor and $x_0=y_0=0$. Replace the image of $y_{v+1}$ by
$y_v+t x_{u-1}$ for $t\in\RR$. For $t\ne0$ the vector $y_{v+1}$ generates
a string of length $u$. If $v>0$ the kernel on this summand is spanned
by $x_1,y_1$, so the other string has length $v$. If $v=0$ the first
string already spans the summand. Letting $t$ tend to zero proves the
closure inclusion for this move. Iteration proves the assertion.
\end{proof}

Write $\delta=\dim_\RR F$ and $d_F(\lambda)=\dim_\RR\mathcal O_\lambda^F$.
A map between two Jordan strings commuting with the nilpotent operator
is determined by the image of a cyclic vector. For strings of lengths
$\lambda_i,\lambda_j$ this allows $\min(\lambda_i,\lambda_j)$ entries of $F$.
The stabilizer is open in the commuting algebra, so its dimension is
$\delta\sum_{i,j}\min(\lambda_i,\lambda_j)=\delta\sum_k(\lambda'_k)^2$.
Consequently
\begin{equation}\label{glt:column-dimension}
 d_F(\lambda)=\delta\left(b^2-\sum_k(\lambda'_k)^2\right).
\end{equation}
For finite-length representations we will compare dimensions, since the
closure order need not compare the orbits. For instance, $(3,3,1)$ and
$(4,1,1,1)$ over $\RR$ give incomparable orbits of dimensions $32$ and $30$.
The leading character sees only the former if these are the only leading
orbits of the simple factors.

\begin{lemma}\label{glt:flag-uniqueness}
Let $X=G/Q$ be the variety of flags with successive increments
$b_1,\ldots,b_s$, and let $\lambda$ have these column lengths, arranged
in decreasing order. Then $d_F(\lambda)=2\dim_\RR X$. If $e$ has partition
$\lambda$, there is exactly one flag
$0=V_0\subset V_1\subset\cdots\subset V_s=F^b$ in $X$ satisfying
$e V_i\subset V_{i-1}$ for every $i$. No other orbit of dimension
$2\dim_\RR X$ admits such a flag.
\end{lemma}
\begin{proof}
The dimension follows from \eqref{glt:column-dimension} since
$\dim_\RR X=\delta\sum_{i<j}b_i b_j$. Fix one flag and let $\mathfrak u$
be its strictly upper block triangular algebra. Whenever $Y\in\mathfrak u$
has orbit dimension $2\dim_\RR X$, the orbit of $Y$ under $Q$ is open
in $\mathfrak u$. Indeed,
\[
 \dim_\RR QY\ \ge\ \dim_\RR Q-\dim_\RR G_Y
   =\dim_\RR GY-\dim_\RR X=\dim_\RR\mathfrak u.
\]
Hence the ranks of all powers of $Y$ are the largest possible on
$\mathfrak u$. A smaller rank would force the vanishing on an open set of
a nonzero minor in real coordinates. Similarly each adjacent rectangular
block has the largest possible rank, since its entries vary freely.

If the increments are decreasing, the kernel flag $V_i=\ker e^i$
has the required dimensions, and every such flag for $e$ must equal it
because $V_i\subset\ker e^i$. This includes the full flag, for which
$\lambda=(b)$ and $\dim_F\ker e^i=i$ for $0\le i\le b$.
For adjacent increments $a,b'$ consider
the square-zero map induced by $e$ on $V_{i+1}/V_{i-1}$. By the preceding
rank calculation it has rank $\min(a,b')$. Its image lies in the
intermediate subspace $V_i/V_{i-1}$, which lies in its kernel. For
$a<b'$ the subspace equals the image, and replacing it by the kernel
interchanges the increments. For $a>b'$ the reverse operation replaces
the kernel by the image. These are inverse bijections and leave all
other steps fixed. Sorting by these exchanges proves existence and
uniqueness for every ordering. Finally, all elements of $\mathfrak u$
with orbit dimension $2\dim_\RR X$ have the same ranks of powers, hence
the same partition, which we have just seen is $\lambda$.
\end{proof}

\begin{lemma}\label{glt:richardson-general-linear}
Let $F=\mathbb R,\mathbb C$ or $\mathbb H$ and let $Q$ be a flag parabolic of $G=\GL_b(F)$
with successive increments $b_i$. Let $\lambda$ be the partition whose columns
are the sorted $b_i$, and let $e$ have partition $\lambda$. For normalized
induction $I$ from a nonzero finite-dimensional representation $V$ of the
Levi, every constituent has wavefront orbit of dimension at most
$\dim_{\mathbb R}Ge$, and $Ge$ is the only orbit in that dimension. Moreover,
\[
 \dim\operatorname{Wh}_e(I)=m_{\operatorname{KS}(Ge)}(\operatorname{AC}(I))
   =\dim V.
\]
\end{lemma}
\begin{proof}
The condition $e V_i\subset V_{i-1}$ means exactly that
$e\in\mathfrak n_{Q_x}$ for the corresponding flag $x$. By
Lemma~\ref{glt:flag-uniqueness}, the cotangent fiber at $e$ is a
singleton and every other orbit of that dimension has empty fiber.
Apply Theorem~\ref{gz:richardson-wh-multiplicity}. Its proof bounds
the dimensions of all constituent orbits by $2\dim_\RR(G/Q)$.
Positivity in Theorem~\ref{thm:amw} rules out any other constituent
orbit of that dimension.
\end{proof}

\subsection{The leading coefficient under parabolic induction}

Let $Q$ be the flag parabolic with block sizes $b_1,\ldots,b_s$ in
$\GL_b(F)$, where $b=\sum_i b_i$. Let $d=\dim_\RR(\GL_b(F)/Q)$.
Let $A_1\times\cdots\times A_s$ denote normalized induction from the
corresponding ordered blocks, and write
$m_\lambda(A)=m_{\KS(\mathcal O_\lambda^F)}(\AC(A))$.

\begin{corollary}\label{glt:top-cycle-induction}
For $F=\RR,\CC$ or $\HH$ let $A_i$ be nonzero finite-length representations
of $\GL_{b_i}(F)$, each with a unique wavefront orbit of largest dimension,
of partition $\lambda^{(i)}$. The unique largest-dimensional orbit of the
induced product has partition $\lambda=\sum_i\lambda^{(i)}$, and
\[
 m_\lambda(A_1\times\cdots\times A_s)
        =\prod_i m_{\lambda^{(i)}}(A_i).
\]
\end{corollary}
\begin{proof}
Let $h_i=d_F(\lambda^{(i)})/2$ and $m_i=m_{\lambda^{(i)}}(A_i)$.
For each block take $I_i$ induced from the trivial representation of the
flag parabolic with increments the columns of $\lambda^{(i)}$.
Lemma~\ref{glt:richardson-general-linear} gives $I_i$ the same unique
leading orbit with multiplicity one. Hence at exponent $h_i$ the limit
for $A_i$ is $m_i$ times that for $I_i$, by \eqref{eq:leading-cycle}.

On the product Levi the character is the exterior product. Its limit
at exponent $\sum_i h_i$ thus changes by the factor $\prod_i m_i$.
Indeed this follows on products of test densities, and hence on all
test densities by density of finite sums of products and equicontinuity
on compact test spaces. For the latter, apply the uniform distribution
bounds in each variable successively. Lemma~\ref{glt:levi-limit} preserves
this factor at exponent $d+\sum_i h_i$ after induction.

By induction in stages, $I_1\times\cdots\times I_s$ is induced from the
trivial representation for the flag whose increments concatenate all the
column lists. Sorting them gives the columns of $\sum_i\lambda^{(i)}$,
since the number of columns of height at least $k$ is
$\sum_i\lambda^{(i)}_k$. Formula~\eqref{glt:column-dimension} gives
$d_F(\lambda)/2=d+\sum_i h_i$. By
Lemma~\ref{glt:richardson-general-linear} the limit for this flag is the
Fourier transform of the single orbital measure with coefficient one.
The limit for the original product is therefore nonzero. Positivity in
\eqref{eq:leading-cycle} excludes any larger exponent, and Fourier inversion
identifies both the unique orbit and its coefficient.
\end{proof}

\subsection{Rank bounds and full-rank cycles}

For an integer $w\ge0$ let $K_w$ be the standard maximal compact subgroup of $\GL_w(F)$
and $D_F(w)=\dim_{\RR}(\GL_w(F)/K_w)$, with $\GL_0(F)=\{1\}$. The tangent space at the origin is
the real space of Hermitian $w$ by $w$ matrices. The $w$ diagonal entries are real
and the $\binom w2$ upper triangular entries are arbitrary in $F$. Thus
\begin{equation}\label{eq:resdim}
 D_F(w)=w+(\dim_\RR F)\binom w2
  =\begin{cases}
   w(w+1)/2 & F=\RR,\\
   w^2 & F=\CC,\\
   w(2w-1) & F=\HH.
  \end{cases}
\end{equation}

\begin{proposition}\label{prop:degree-rank}
Let $E$ be a Casselman--Wallach representation of $\GL_a(F)$.
If $\mathcal O_\lambda^F\subset\operatorname{WF}(Z_j(E))$ has rank
$c=b-\ell(\lambda)$, then $c\le a$ and $j\le D_F(a-c)$.
Equivalently, $c\le a-\rho_F(j)$, where $\rho_F(0)=0$ and for $j>0$
\[
 \rho_F(j)=
 \begin{cases}
  \left\lceil(\sqrt{8j+1}-1)/2\right\rceil & F=\RR,\\
  \left\lceil\sqrt j\right\rceil & F=\CC,\\
  \left\lceil(1+\sqrt{1+8j})/4\right\rceil & F=\HH.
 \end{cases}
\]
\end{proposition}
\begin{proof}
By Theorem~\ref{glt:all-target-multiplicities} and
Proposition~\ref{thm:joint-edge} the target Whittaker quotient is nonzero.
Theorem~\ref{glt:matrix} gives $c\le a$. Let $w=a-c$ and let $U$ be the
residual coefficient
$\omega_{W,B_0}^\infty\widehat\otimes\operatorname{Wh}^{\mathrm n}_{e_V}(E)$
of Theorem~\ref{glt:neutral}, so that $\dim_F W=w$.
By Proposition~\ref{prop:schwartz-chains} the degree-$j$ term computing
this quotient is
\[
 \left(\bigwedge^j(\mathfrak{gl}_w(F)_{\CC}/\mathfrak k_{w,\CC})
                      \otimes U\right)_{K_w}.
\]
Its exterior factor is zero for $j>D_F(w)$, independently of the length
of $U$. The three functions in \eqref{eq:resdim} are strictly increasing
on the nonnegative integers. Solving $D_F(w)\ge j$ for the least such
integer gives the three displayed values. For $j=0$ the least value is $0$.
\end{proof}

Let $\lambda$ be the partition of a target nilpotent $e$ on $B=F^b$.
Recall the column construction of Corollary~\ref{glt:shortened}.
Let $t$ be the largest part of $\lambda$ (zero for the empty partition),
let $M_l$ be the
multiplicity space of strings of length $l$, and let
$b_i=\#\{k:\lambda_k\ge i\}$. Thus $c=b-b_1$ is the rank of $e$ and
$B_0=M_1$ has dimension $b_1-b_2$. For $c\le a$ choose
$V=F^a=W\oplus\bigoplus_{i=2}^t V_i$, with $\dim_F W=a-c$ and
$V_i\simeq\bigoplus_{l\ge i}M_l$. For $t\ge2$ let $e_V$ map $V_i$ into
$V_{i-1}$ by inclusion for $i\ge3$ and vanish on $V_2\oplus W$.
For $t\le1$ take $W=V$, $B_0=B$ and $e_V=0$. In both cases $\nu(\lambda)$,
the partition of $e_V$, consists of the positive parts $\lambda_k-1$
and $a-c$ additional ones.

Let $N_V$ be the column group of $e_V$ and let $\chi_V$ be its
adjacent-block character. The column quotient is
\[
 \operatorname{Wh}^{\mathrm{col}}_{\nu(\lambda)}(E)
   =H_0(\mathfrak n_V;E\otimes\chi_V^{-1}).
\]
Extend $g\in\GL(W)$ by the identity on the $V_i$. It acts on the column
chains by conjugation on $\mathfrak n_V$ and by $E(g)$ on the coefficient.
Let $d(g)=|\det_\RR(g:W\to W)|$. When $E$ is irreducible let $\mu$ be its
maximal wavefront partition.

\begin{theorem}\label{glt:residual-cycle}
Let $E$ be a Casselman--Wallach representation of $\GL_a(F)$ and let
$A_j=Z_j(E)$ for the pair $(\GL_a(F),\GL_b(F))$. For $c\le a$ and $j\ge0$,
forgetting the target triple centralizer action gives an isomorphism of
topological vector spaces
\[
 \operatorname{Wh}_{\lambda}(A_j)\simeq
 H_j^{\mathcal S}\left(\GL(W),
 \omega_{W,B_0}^\infty\widehat\otimes
 \operatorname{Wh}^{\mathrm{col}}_{\nu(\lambda)}(E)\otimes d^{(b-b_1-b_2)/2}\right).
\]
The $\GL(W)$-action is diagonal. On the three factors $g$ acts by
$F_0(Q)\mapsto d(g)^{(b_1-b_2)/2}F_0(Qg)$, the column action and the
character $d(g)^{(b-b_1-b_2)/2}$, respectively. The full action of
$Z_{G'}(e,H,f)=\prod_l\GL(M_l)$, including its disconnected components,
is given by the neutral formula \eqref{glt:neutral-formula} of
Theorem~\ref{glt:neutral}.

Thus $\mathcal O_\lambda^F\subset\operatorname{WF}(A_j)$ if and only if
the displayed homology is nonzero. All occurring partitions have $c\le a$,
with $c\le a-\rho_F(j)$. When $E$ is irreducible, every occurring
partition satisfies $\nu(\lambda)\preceq\mu$ and
\[
 c\le\min\!\left(a-\rho_F(j),
                   \left\lfloor\frac{a+b-\ell(\mu)}2\right\rfloor\right).
\]
For this irreducible $E$, there is an orbit of rank $a$ in
$\operatorname{WF}(A_0)$ if and only if $b-a\ge\ell(\mu)$. In that case
let $\mu^+=(\mu_1+1,\ldots,\mu_{\ell(\mu)}+1,1^{\,b-a-\ell(\mu)})$ and
let $m_\mu$ be the associated-cycle coefficient of $E$ at
$\operatorname{KS}(\mathcal O_\mu^F)$. Counting each irreducible component
of the full target orbit closure once, we have
\[
 \operatorname{AC}(A_0)
   = m_\mu[\overline{\operatorname{KS}(\mathcal O_{\mu^+}^F)}].
\]
\end{theorem}

\begin{proof}
For $c=0$ both nilpotents vanish, $W=V$, $B_0=B$ and $b_2=0$. The
twist is trivial, so the formula is the definition of $A_j$, also for $b=0$.
For $c>0$ apply Theorem~\ref{glt:neutral} to $A_j=Z_j(E)$. It gives
vanishing for $c>a$. For $0<c\le a$ restrict the source comparison
\eqref{glt:conversion} to $\GL(W)$. Only the blocks $\Hom(W,V_i)$,
$i\ge3$, move in $\mathfrak n_V$. Precomposition by $g^{-1}$ on these
blocks gives
\[
 \Delta_{N_V}(g)^{-1/2}
 =\left(\prod_{i\ge3}d(g)^{-b_i}\right)^{-1/2}
 =d(g)^{(b-b_1-b_2)/2}.
\]
This is the third factor. The first comes from the half-density action
on $\mathcal S(\Hom(W,B_0))$, since $\dim_F B_0=b_1-b_2$. The comparison
and its inverse are continuous and $\GL(W)$-equivariant. They give
mutually inverse maps on relative chains and hence on homology with the
quotient topologies.

Theorem~\ref{glt:all-target-multiplicities} now gives the support test.
Proposition~\ref{prop:degree-rank} gives the bound in terms of $j$.
At $c=a$ the residual group is trivial. The comparison gives the source
quotient in degree zero and zero in positive degrees. Suppose now $E$ is irreducible.
A nonzero test requires a nonzero source quotient. By
Theorem~\ref{thm:amw} and Lemma~\ref{glt:partition-closure} this means
$\nu(\lambda)\preceq\mu$. Dominance forces
$\ell(\mu)\le\ell(\nu(\lambda))=b_2+a-c$. Since $b_2\le b-c$, this
gives $\ell(\mu)\le a+b-2c$. Combining the two bounds proves the claim.
Rank $a$ can therefore occur only if
$b-a\ge\ell(\mu)$.
When this inequality holds, $\nu(\mu^+)=\mu$, so $\mu^+$ occurs and
has rank $a$.

In this last case every occurring partition $\lambda$ is dominated by
$\mu^+$. For $k\le b-a$ its partial sum is bounded by
$k+\sum_{r\le k}\nu(\lambda)_r$, since the positive parts of
$\lambda-1$ occur in $\nu(\lambda)$. This is at most
$k+\sum_{r\le k}\mu_r$, the corresponding sum in $\mu^+$. For
$k>b-a$ the corresponding sum in $\mu^+$ is already $b$.
Thus $\mu^+$ is the unique maximal target orbit. Its dimension is
strictly larger than the dimensions of all strictly smaller partitions.
Theorem~\ref{glt:all-target-multiplicities} gives its associated-cycle
coefficient as the dimension of its Whittaker quotient, which is
$m_\mu$ by the rank-$a$ comparison and
Theorem~\ref{thm:amw}.
\end{proof}

\subsection{Exactness after removing smaller ranks}

Let $G=\GL_a(F)$, $G'=\GL_b(F)$ and use \eqref{pre:density}.
For $a<b$ let $I_{a,b}(E)$ be normalized parabolic induction of
$E\boxtimes\mathbf1_{b-a}$ from the upper block triangular parabolic
$P\subset G'$ of type $(a,b-a)$. We use left $P$-equivariance and right translation.
Let $I_{a,a}(E)=E$ and $I_{a,b}(E)=0$ for $a>b$.
Write $[A]$ for the class of $A$ in the Grothendieck group of $\CW(G')$.
We recall the Euler--Poincar\'e formula of Geng and Xue.

\begin{theorem}\label{ep:gx}
For every Casselman--Wallach representation $E$ of $\GL_a(F)$,
\[
 \sum_{j\ge0}(-1)^j[Z_j(E)]=[I_{a,b}(E)].
\]
\end{theorem}
\begin{proof}
\cite[Theorem~1.2 with $t=n$, version~2]{GX}.
\end{proof}

The coefficient in the tensor product here is $E$. The half-density
normalization in \eqref{pre:density} agrees with the convention used in
this formula by \cite[\S2.3 and the discussion after Theorem~6.1]{HT}.

Assume $b>a$. For a simple target $L$ let $\rho(L)$ be the rank of
its maximal wavefront orbit. Let $\mathcal C_{<a}$ be the full subcategory
of $\CW(G')$ whose objects have $\rho(L)<a$ for every simple factor $L$.
On the source let $\mu_S$ be the maximal partition of a simple $S$ and let
$\mathcal N_{a,b}$ consist of the objects of $\CW(G)$ whose simple factors
all satisfy $\ell(\mu_S)>b-a$. Theorem~\ref{pre:globalization} identifies
both ambient categories with abelian categories of finite length. The
simple factors of an extension are those of the subobject and quotient,
with their multiplicities. Thus both subcategories are Serre.

Let $q_a:\CW(G')\to\CW(G')/\mathcal C_{<a}$ and
$p_{a,b}:\CW(G)\to\CW(G)/\mathcal N_{a,b}$ be the quotient functors.
We use the exactness of a Serre quotient functor and the fact that its
kernel is the prescribed subcategory
\cite[Ch.~III, \S1, Lemma~2 and Proposition~1]{PG62}.

\begin{corollary}\label{ep:full-rank}
For $b>a$ and every $E\in\CW(G)$ we have $q_a Z_j(E)=0$ for $j>0$ and
\[
 [Z_0(E):L]=[I_{a,b}(E):L]\qquad(\rho(L)\ge a).
\]
In particular $[q_a Z_0(E)]=[q_a I_{a,b}(E)]$ in the Grothendieck group
of $\CW(G')/\mathcal C_{<a}$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:degree-rank}, every orbit in $\WF(Z_j(E))$ for
$j>0$ has rank at most $a-\rho_F(j)<a$. This support contains the maximal
orbit of each simple factor. Thus $Z_j(E)\in\mathcal C_{<a}$ for $j>0$.
The coefficient of $[L]$ with $\rho(L)\ge a$ in Theorem~\ref{ep:gx} is
therefore $[Z_0(E):L]$ on the left. Applying $q_a$ to the classes in that
theorem gives the last equality.
\end{proof}

We first record the exact sequence used after applying $q_a$. To identify the functor with
parabolic induction in the quotient, we will also need a natural map realizing
the equality of classes in Corollary~\ref{ep:full-rank}.

\begin{lemma}\label{ep:exact-sequence}
If $0\to E_1\to E_2\to E_3\to0$ is exact in $\CW(G)$, the sequence
\[
 Z_1(E_3)\xrightarrow{\partial}Z_0(E_1)
 \longrightarrow Z_0(E_2)\longrightarrow Z_0(E_3)\longrightarrow0
\]
is exact in $\CW(G')$.
\end{lemma}
\begin{proof}
Let $C_i=C_\bullet(\mathfrak g,K;\omega\widehat\otimes E_i)$, with $K$
maximal compact in $G$. The source sequence is strict by
Theorem~\ref{pre:globalization}. The oscillator is nuclear, so
Lemma~\ref{pre:nuclear-tensor}, tensoring with finite exterior powers and
compact averaging give a degreewise strict exact sequence
\[
 0\longrightarrow C_1\xrightarrow{\iota}C_2\xrightarrow{p}C_3
 \longrightarrow0 .
\]
The long exact homology sequence gives the displayed terms by
Proposition~\ref{prop:schwartz-chains}. They are Casselman--Wallach by
Proposition~\ref{prop:schwartz-finiteness}.

For continuity of $\partial$, let $z$ be a cycle of degree one in $C_3$
and lift it to $x$ in $C_2$. Then $dx=\iota y$ for a unique $y$ of
degree zero in $C_1$, and $\partial[z]=[y]$. Changing $x$ by $\iota u$
changes $y$ by $du$. Adding a boundary to $z$ allows us to add the
boundary of a lift to $x$, leaving $y$ unchanged. On the closed subspace
of degree-one chains $x$ with $p(x)$ a cycle, the map
$x\mapsto[\iota^{-1}dx]$ is continuous by strictness. The projection
$x\mapsto p(x)$ onto the cycle space is an open surjection by the
Fr\'echet open mapping theorem. Passing first to cycles and then to their
quotient gives continuity of $\partial$. All the maps commute with $G'$,
so exactness holds in the indicated category.
\end{proof}

Let $V=F^a$, $B=F^b$, $M=\Hom_F(V,B)$ and let $\mathcal U\subset M$ be the
open set of injections. In the Fourier model \eqref{glt:initial-fourier} the action is
\[
 ((g,h)f)(Y)=d(g)^{b/2}d(h)^{-a/2}f(h^{-1}Yg),
 \qquad (g,h)\in G\times G'.
\]
Fix the standard inclusion $Y_0:V\hookrightarrow B$ and a Haar measure $dx$ on $G$.
Let $P$ be the stabilizer of $Y_0V$. For $a=0$ the space $M=\mathcal U$
is a point and $P=G'$. We use $\operatorname{Tr}=\operatorname{Re}\operatorname{tr}$
throughout the calculation.

\begin{lemma}\label{ep:open-orbit}
For $b>a$ there is an isomorphism of $G'$-representations, natural in $E\in\CW(G)$,
\[
 H_0^{\mathcal S}(G,\mathcal S(\mathcal U)\widehat\otimes E)
       \xrightarrow{\ \sim\ } I_{a,b}(E).
\]
Under this isomorphism extension by zero from $\mathcal U$ to $M$ induces a
natural transformation $\alpha_E:I_{a,b}(E)\to Z_0(E)$.
\end{lemma}
\begin{proof}
For $f\in\mathcal S(\mathcal U)$, $v\in E$ and $h\in G'$ let
\[
 \Phi_E(f\otimes v)(h)
  =d(h)^{-a/2}\int_G d(x)^{b/2} f(h^{-1}Y_0x) E(x)v\,dx .
\]
For $p=\left(\begin{smallmatrix}m&u\\0&l\end{smallmatrix}\right)\in P$,
we have $p^{-1}Y_0=Y_0m^{-1}$. Substituting $x=mx'$ gives
\[
 \Phi_E(f\otimes v)(ph)
  =d(m)^{(b-a)/2}d(l)^{-a/2}E(m)\Phi_E(f\otimes v)(h).
\]
The scalar is $\delta_P(p)^{1/2}$, since conjugation on the radical sends
$u'\mapsto mu'l^{-1}$. The action of $h'\in G'$ replaces $h$ by $hh'$.
For $g\in G$ the change $x'=xg$ absorbs $d(g)^{b/2}$ and $E(g)$, since $G$
is unimodular. Thus the map takes $G$-coinvariants to the indicated induction.

To verify the isomorphism and its topology, identify $P\backslash G'$ with the
Grassmannian of $a$-planes by $Ph\mapsto h^{-1}Y_0V$. On each coordinate chart
$O$ choose a Nash representative $h(z)$ by completing the graph of a matrix to a basis.
Then $(z,x)\mapsto h(z)^{-1}Y_0x$ identifies $O\times G$ with the inverse image
$\mathcal U_O$ of $O$ under $Y\mapsto\im Y$. For $\varphi\in\mathcal S(\mathcal U_O;E)$
the change of coefficient
\[
 \varphi\longmapsto
 \bigl[(z,x)\mapsto d(h(z))^{-a/2}d(x)^{b/2}E(x)\varphi(h(z)^{-1}Y_0x)\bigr]
\]
is a topological isomorphism onto $\mathcal S(O\times G;E)$. The determinant
factors and their inverses are tempered, and moderate growth applied also to
the derivatives gives the same assertion for $E(x)$ and $E(x^{-1})$.
The source now acts by right translation in $x$, and $\Phi_E$ is integration in $x$.
Proposition~\ref{pre:cs} for $\{1\}\subset G$ identifies these coinvariants
with $\mathcal S(O;E)$ by integration, using the trivial inducing fiber
$\mathcal S(O;E)$ and $\delta_G=1$.

Choose a smooth partition of unity on the compact Grassmannian with each support
compact in one chart. Pullback along the Nash projection gives tempered
multipliers supported away from the chart boundaries on the base.
Multiplication by each pullback commutes with $G$ and with
fiber integration. Hence a section in the kernel is a finite sum of local
coinvariant relations extended by zero. Conversely a localized section $s(z)$
has a continuous lift in the new coordinates given by $s(z)\eta(x)$, with
$\eta\in C_c^\infty(G)$ of integral one. Summing these lifts after extension
by zero gives a continuous right inverse. This proves the topological
isomorphism. All steps commute with morphisms of $E$. Composing the inverse
on coinvariants with the map induced by extension by zero gives $\alpha_E$.
\end{proof}

\begin{lemma}\label{ep:boundary-distribution}
Let $e$ be nilpotent on $B$ of rank $c\ge a$, with column decomposition
$B=\bigoplus_{i=1}^t B_i$, maps $e_i:B_{i+1}\hookrightarrow B_i$ and character
$\chi_1$ of \eqref{glt:col-char}. Let $T$ be a distribution on $M$ supported
on $\{Y:\operatorname{rank}_F Y<a\}$. If
\[
 T\bigl(d\omega(R)f\bigr)=2\pi i\operatorname{Tr}(eR)T(f)
 \qquad(f\in C_c^\infty(M),\ R\in\operatorname{Lie}N_1)
\]
for the target action in the Fourier model, then $T=0$.
\end{lemma}
\begin{proof}
Suppose $T\ne0$. Write $Y=(Y_1,\ldots,Y_t)$ with $Y_i:V\to B_i$ and let
$Y_{\le i}:V\to B_{\le i}=\bigoplus_{j\le i}B_j$ have the first $i$ components.
Let $r_i(Y)=\operatorname{rank}_F Y_{\le i}$ and $r_0=0$.
Choose $Y^\circ\in\Supp T$ with $(r_1,\ldots,r_t)$ maximal in the componentwise
order on the finite set of rank vectors attained on $\Supp T$. Near $Y^\circ$ none
of these ranks can decrease, so all are constant on the support there.
Let $r_i=r_i(Y^\circ)$ and $b_i=\dim_F B_i$. Since
\[
 \sum_{i=1}^{t-1}(r_i-r_{i-1})=r_{t-1}\le r_t<a\le c
       =\sum_{i=1}^{t-1}b_{i+1},
\]
there is an $i<t$ with $r_i-r_{i-1}<b_{i+1}$.

Let $A:B_{i+1}\to B_{\le i}$ be $e_i$ followed by the inclusion of $B_i$.
The projection $\im Y^\circ_{\le i}\to\im Y^\circ_{\le i-1}$ is surjective with
kernel $\im Y^\circ_{\le i}\cap B_i$ of dimension $r_i-r_{i-1}$, where
$Y^\circ_{\le 0}=0$. Hence $\im A\not\subset\im Y^\circ_{\le i}$.
Choose $r_i$ independent columns of $Y^\circ_{\le i}$ and let $C(Y)$ consist of
the corresponding columns of $Y_{\le i}$.
For the standard Hermitian forms let
\[
 \Pi(Y)=1-C(Y)(C(Y)^*C(Y))^{-1}C(Y)^*,\qquad
 R(Y)=\frac{A^*\Pi(Y)}{\operatorname{Tr}(A^*\Pi(Y)A)} .
\]
Use $\Pi(Y)=1$ if $r_i=0$. The denominator is the squared norm of $\Pi(Y)A$
for the real trace pairing and is positive at $Y^\circ$. Thus on a neighborhood
$O$ of $Y^\circ$ these maps are smooth functions of $Y_{\le i}$ alone.
On $O\cap\Supp T$ the selected columns span $\im Y_{\le i}$, so
$R(Y)Y_{\le i}=0$ there. Regard $R(Y)$ as the block from $B_{\le i}$ to
$B_{i+1}$ in $\operatorname{Lie}N_1$. Then
$\operatorname{Tr}(eR(Y))=\operatorname{Tr}(R(Y)A)=1$ throughout $O$.

For constant $R$ in this block, $d\omega(R)$ differentiates $Y_{i+1}$
in direction $-RY_{\le i}$. Let $D$ be the vector field with direction
$-R(Y)Y_{\le i}$ in this variable. Expand $R(Y)$ in a fixed real basis of
the block and apply the distribution equation to each basis element with
its coefficient multiplying $f\in C_c^\infty(O)$. No derivative hits a
coefficient, since it depends only on $Y_{\le i}$. This gives
$T(Df)=2\pi iT(f)$, hence $T(D^Nf)=(2\pi i)^NT(f)$.

Let $u(Y)=-R(Y)Y_{\le i}$ in real coordinates. Each term of $D^Nf$ is a
product of $N$ entries of $u$ times a derivative of $f$, again because the
coefficients are independent of $Y_{i+1}$. Let $m$ bound the order of $T$
on a compact neighborhood of $\Supp f$ in $O$. For a smooth compactly
supported cutoff $\chi$ equal to one near zero, the support condition gives
$T(D^Nf)=T(\chi(u/\epsilon)D^Nf)$. On this cutoff $u=O(\epsilon)$.
Each derivative costs at most one power of $\epsilon$, so the $C^m$ norm
of the product is $O(\epsilon^{N-m})$. For $N>m$ letting $\epsilon$ tend to
zero gives $T(D^Nf)=0$. Thus $T(f)=0$ throughout $O$, contradicting
$Y^\circ\in\Supp T$.
\end{proof}

\begin{lemma}\label{ep:small-cokernel}
For $b>a$ and every $E\in\CW(G)$ the cokernel of $\alpha_E$ belongs to
$\mathcal C_{<a}$.
\end{lemma}
\begin{proof}
Let $A=\operatorname{coker}\alpha_E$ in $\CW(G')$. The image is closed by
Theorem~\ref{pre:globalization}. If a simple factor of $A$ has maximal orbit
of rank $c\ge a$, choose $e$ in that orbit. By Theorems~\ref{thm:amw}
and~\ref{gz:whittaker-exact} the Whittaker quotient of $A$ at $e$ is nonzero
and Hausdorff. Lemmas~\ref{glt:polar} and~\ref{pre:strict} identify it
topologically with the column quotient.
Pull back a nonzero continuous linear functional on this quotient along the surjections
\[
 \mathcal S(M)\widehat\otimes E\longrightarrow Z_0(E)
   \longrightarrow A\longrightarrow H_0(\mathfrak n_1;A\otimes\chi_1^{-1}).
\]
Since $C_c^\infty(M)\otimes E$ is dense in
$\mathcal S(M)\widehat\otimes E$, evaluation on $f\otimes v$ for some
$v\in E$ gives a nonzero distribution $T$ on $M$. It kills $C_c^\infty(\mathcal U)$ by
Lemma~\ref{ep:open-orbit}. The column relations give precisely the differential
equations of Lemma~\ref{ep:boundary-distribution}, which forces $T=0$.
This contradiction proves the assertion.
\end{proof}

\begin{theorem}\label{ep:quotient}
Let $F=\RR,\CC$ or $\HH$, $G=\GL_a(F)$ and $G'=\GL_b(F)$ with $b>a$.
Extension by zero from the open set of injections gives a natural isomorphism
\[
 q_a\alpha:q_a\circ I_{a,b}\xrightarrow{\ \sim\ }q_a\circ Z_0
 \qquad\text{on }\CW(G)\text{ with values in }\CW(G')/\mathcal C_{<a}.
\]
The functor $q_a\circ Z_0$ is exact, with
\[
 \ker(q_a\circ Z_0)=\mathcal N_{a,b}
 =\{E\in\CW(G):\ell(\mu_S)>b-a\text{ whenever }[E:S]>0\}.
\]
It induces a faithful exact functor
\[
 \overline Z_0:\CW(G)/\mathcal N_{a,b}\longrightarrow
        \CW(G')/\mathcal C_{<a},\qquad
 \overline Z_0(p_{a,b}E)=q_a Z_0(E).
\]
\end{theorem}
\begin{proof}
Apply $q_a$ to the sequence in Lemma~\ref{ep:exact-sequence}. Its first
term vanishes by Corollary~\ref{ep:full-rank}. Thus every short exact
sequence of source coefficients gives an exact sequence
\[
 0\longrightarrow q_aZ_0(E_1)\longrightarrow q_aZ_0(E_2)
 \longrightarrow q_aZ_0(E_3)\longrightarrow0.
\]
Let $S$ be simple. The support $\WF(Z_0(S))$ has rank at most $a$ by
Proposition~\ref{prop:degree-rank}. It contains a rank-$a$ orbit exactly
when some simple factor has maximal rank $a$, since the rank cannot
increase on passing to an orbit closure. Hence Theorem~\ref{glt:residual-cycle}
gives
\[
 q_a Z_0(S)\ne0
 \quad\Longleftrightarrow\quad \ell(\mu_S)\le b-a .
\]
Apply the exact functor $q_a\circ Z_0$ to a composition series of $E$.
The successive quotients of the resulting filtration are the $q_aZ_0(S)$
for its simple factors $S$. They all vanish exactly when
$E\in\mathcal N_{a,b}$.

The factorization through $p_{a,b}$ and its exactness follow from the
universal property of the Serre quotient
\cite[Ch.~III, \S1, Corollaries~2--3 to Proposition~1]{PG62}.
Every object of the source quotient has the form $p_{a,b}E$, so the kernel
calculation shows that $\overline Z_0$ detects zero objects. If a morphism
$u$ in the quotient satisfies $\overline Z_0(u)=0$, exactness gives
$\overline Z_0(\im u)=\im\overline Z_0(u)=0$. Thus $\im u=0$ and $u=0$,
which proves faithfulness.

By Lemma~\ref{ep:small-cokernel}, $q_a\alpha_E$ is an epimorphism. Let
$K_E=\ker\alpha_E$. For each simple $L$ with $\rho(L)\ge a$, additivity
of composition multiplicities and Corollary~\ref{ep:full-rank} give
\[
 [K_E:L]=[I_{a,b}(E):L]-[Z_0(E):L]=0.
\]
Thus $K_E\in\mathcal C_{<a}$ as well. Exactness of $q_a$ makes
$q_a\alpha_E$ an isomorphism, natural in $E$ by Lemma~\ref{ep:open-orbit}.
\end{proof}

\subsection{Generic multiplicities and filtered homology}

\begin{corollary}\label{glt:localized-Rees}
For $(\GL_a(F),\GL_b(F))$ over $F=\RR,\CC,\HH$, let $E$ be any
Casselman--Wallach source coefficient. Let $A_j=Z_j(E)$,
$V_j=(A_j)_{K'\text{-finite}}$ and
$S=S(\mathfrak p')$ for the complexified noncompact summand of the target.
For $\lambda$ with $c=b-\ell(\lambda)\le a$ let $R_{j,\lambda}$ denote the
neutral residual homology in \eqref{glt:neutral-formula}. Let $\lambda$ be
maximal in dominance order among the partitions with $R_{j,\lambda}\ne0$.
For each irreducible component $\overline{\mathcal Q_{\lambda,\alpha}}$
of $\overline{\operatorname{KS}(\mathcal O_\lambda^F)}\subset(\mathfrak p')^*$
let $\mathfrak q_{\lambda,\alpha}
=I(\overline{\mathcal Q_{\lambda,\alpha}})\subset S$ be its defining
prime ideal. For every good $K'$-stable filtration on $V_j$, the generic
length on this component is
\[
 \operatorname{length}_{S_{\mathfrak q_{\lambda,\alpha}}}
     (\gr V_j)_{\mathfrak q_{\lambda,\alpha}}=\dim R_{j,\lambda}.
\]
If the component has dimension less than $\dim\Supp(\gr V_j)$, this
length is still defined, although the component does not occur in
$\AC(V_j)$, which records only the components of largest dimension.

If an exhaustive increasing filtered relative complex $C_\bullet$
with $H_j(C_\bullet)=V_j$ induces
this filtration, let $M_j$ be the homology of its Rees complex with parameter
$t$. Then $\gr V_j=N_j/tN_j$, where $N_j=M_j/M_j[t^\infty]$ and
$M_j[t^\infty]$ consists of the elements killed by a power of $t$.
\end{corollary}
\begin{proof}
Theorems~\ref{glt:neutral} and~\ref{glt:residual-cycle} identify the
nonzero tests with the constituent wavefront support. Give a composition
series of $V_j$ the induced filtrations. For a simple factor $L$ to survive
localization its graded support must contain $\overline{\mathcal Q_{\lambda,\alpha}}$.
This support lies in $\mathcal V(L)$ since symbols of the annihilator kill
the graded module. The complex orbit of this branch is that of the real
partition $\lambda$ under complexification. By Lemma~\ref{glt:ann-support}
and the dominance rule, the leading partition of $L$ therefore dominates
$\lambda$. Maximality forces equality. Conversely, for each factor with
this leading partition, the branch occurs with the common generic length
of Theorem~\ref{thm:amw}. The full $K'_{\CC}$-action permutes the
branches transitively. Taking associated gradeds of the strict filtration
sequences and localizing at this one prime adds precisely these lengths.
Theorems~\ref{glt:all-target-multiplicities} and~\ref{glt:neutral}
identify their sum with $\dim R_{j,\lambda}$, including at zero if maximal.

In degree $s$ the map $H_j(F_sC_\bullet)\to H_j(C_\bullet)$ has image
$F_sV_j$. Its kernel consists of classes bounding in some $F_{s+k}C_\bullet$
by exhaustivity, equivalently classes killed by $t^k$ for some $k$.
Thus $N_j$ is the Rees module of the induced filtration, giving the claim
on reduction modulo $t$.
\end{proof}

\begin{example}
For $(\GL_1(\RR),\GL_2(\RR))$ and $E=\mathbf1$ the test at $\lambda=(2)$
in degree zero has dimension one by Theorem~\ref{glt:neutral}, since
$c=a$ and the source orbit is zero. In symmetric matrix coordinates
$\left(\begin{smallmatrix}u&v\\v&w\end{smallmatrix}\right)$ the closure
of the full $\OO_2(\CC)$-orbit has ideal
$(u+w,u^2+v^2)=(u+w,u+iv)\cap(u+w,u-iv)$.
The two generic lengths are each one. Their sum counts two components.
\end{example}

\section{Cancellation and the last nonzero homological theta lift}
\label{sec:cancellation}

Let $r,w\ge1$, $a=r+w$, $b=2r$ and $E=\mathbf1_a$. Write
$\lambda=(2^r)$, $A_j=Z_j(\mathbf1_a)$ and
$C_\lambda^F=[\overline{\operatorname{KS}(\mathcal O_\lambda^F)}]$
with the component convention of Section~\ref{gz:richardson}.

The bound in Proposition~\ref{prop:degree-rank} concerns a fixed orbit.
For these group sizes \cite[Theorem~B, Table~1 and Corollary~4.14]{HT}
gives $\max\{j:Z_j(E')\ne0\text{ for some }E'\in\CW(G)\}=D_F(w)$.
We keep the source coefficient fixed. First we calculate the contribution
of $\lambda$ in each degree. Then we determine whether a smaller orbit
can occur in higher degrees.

\subsection{Cancellation at the largest orbit}

\begin{lemma}\label{ep:rectangle}
Every partition in the wavefront support of $A_j$ is dominated by $\lambda$.
For every $j$,
\[
 \operatorname{Wh}^{\mathrm n}_\lambda(A_j)
        \simeq H_j^{\mathcal S}(\GL_w(F),\CC).
\]
If the dimension $m_j$ on the right is positive then
$\operatorname{AC}(A_j)=m_j C_\lambda^F$.
\end{lemma}
\begin{proof}
The maximal source partition is $(1^a)$. By Theorem~\ref{glt:residual-cycle},
shortening any occurring partition gives only singletons after adjoining
the missing rows. Each original row thus has length at most two. For a
partition of $2r$ this bounds its first $k$ rows by $\min(2k,2r)$, the
partial sum of $\lambda$. At $\lambda$ one has $b_1=b_2=r$, $c=r$,
$W=F^w$ and $B_0=0$. Both the residual oscillator in the linear model
and the source quotient at the zero orbit have trivial $\GL(W)$-action.
Theorem~\ref{glt:neutral} gives the formula without a determinant twist.
If $m_j>0$, Theorem~\ref{glt:all-target-multiplicities} gives occurrence
and multiplicity at this unique maximal partition.
\end{proof}

\begin{lemma}\label{ep:exterior}
For $F=\CC$ one has
$\sum_j\dim H_j^{\mathcal S}(\GL_w(\CC),\CC)t^j
=\prod_{i=1}^w(1+t^{2i-1})$.
For $w=1$ the polynomial is $1+t$ over all three division algebras.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:schwartz-chains} the chains are the compact
invariants in $\bigwedge^j\mathfrak p_w$, with $\mathfrak p_w$ the complexified
noncompact summand. Their differential is zero since the coefficient is
trivial and $[\mathfrak p_w,\mathfrak p_w]\subseteq\mathfrak k_w$.
For $w=1$ the summand is the complexification of the real scalar direction,
fixed by the compact group.

For $\GL_w(\CC)$, complexifying the Hermitian matrices identifies
$\mathfrak p_w$ with $\operatorname{End}(U)$ under conjugation, where $U=\CC^w$.
The compact invariants are the $\GL(U)$-invariants. Antisymmetrizing
$\operatorname{End}(U)^{\otimes j}=\operatorname{End}(U^{\otimes j})$
takes the sign subspace for simultaneous permutation of the tensor factors.
Schur--Weyl duality gives
\[
 \operatorname{End}_{\GL(U)}(U^{\otimes j})
   \simeq\bigoplus_{\alpha\vdash j,\ \ell(\alpha)\le w}
                     \operatorname{End}([\alpha]),
\]
where $[\alpha]$ is the Specht module. Since
$[\alpha]\otimes\operatorname{sgn}\simeq[\alpha^{\mathsf t}]$, Schur's
lemma gives one sign copy precisely for each self-transpose diagram.
Such diagrams fit in the $w$ by $w$ square. Their diagonal hooks have
distinct odd lengths at most $2w-1$. Conversely a decreasing list
$2u_1+1>\cdots>2u_k+1$ of these lengths gives the diagram with Frobenius
coordinates $(u_1,\ldots,u_k\mid u_1,\ldots,u_k)$. Its size is their sum.
The empty list accounts for degree zero. Counting the subsets proves the formula.
\end{proof}

\begin{corollary}\label{ep:orientation}
For $F=\RR,\CC,\HH$ the rectangular multiplicity polynomial
$\sum_j m_jt^j$ is divisible by $1+t$. The uniform upper bounds $d$ for these
fields are $w(w+1)/2$, $w^2$ and $w(2w-1)$, respectively. One has
\[
 m_d=\begin{cases}
 0 & F=\RR\text{ and }w\text{ even},\\
 1 & \text{otherwise}.
 \end{cases}
\]
In the second case $m_{d-1}=1$ and
$\AC(A_d)=\AC(A_{d-1})=C_\lambda^F$.
\end{corollary}
\begin{proof}
Let $d=D_F(w)$ as in \eqref{eq:resdim}, and let $K_w$ be the standard
maximal compact subgroup of $\GL_w(F)$.
By Lemma~\ref{ep:rectangle} and the relative chain calculation in
Lemma~\ref{ep:exterior}, $m_j=\dim(\bigwedge^j\mathfrak p_w)^{K_w}$,
where $\mathfrak p_w$ is the complexification of this real space.
The splitting into scalar and traceless matrices gives the factor $1+t$.
This proves cancellation at $t=-1$ directly. The uniform bound on the
whole lift follows separately from \cite[Corollary~4.14]{HT}.

Conjugation preserves the real trace inner product. For $F=\CC,\HH$
the compact group is connected and acts trivially on the orientation
line. For $\OO(w)$ the reflection $\operatorname{diag}(-1,1,\ldots,1)$
negates exactly $w-1$ off-diagonal coordinates. This computes the character
of the other component and proves the formula for $m_d$. When the top
exterior power is trivial, $\bigwedge^{d-1}\mathfrak p_w\simeq\mathfrak p_w^*$.
The fixed matrices are scalar, since diagonal signs kill every off-diagonal
entry and permutations equate the diagonal entries. Thus $m_{d-1}=1$.
Lemma~\ref{ep:rectangle} gives the cycles. For even $w$ over $\RR$ this
argument detects the absence of the rectangle in degree $d$.
Proposition~\ref{ep:realtrivial} below determines the last nonzero lift.
\end{proof}

The orientation character in the real case can be supplied by the source.

\begin{corollary}\label{ep:realsign}
Let $r,w\ge1$, $F=\RR$, $a=r+w$, $b=2r$, $d=w(w+1)/2$, and
$E=\operatorname{sgn}(\det)^{w-1}$ on $\GL_a(\RR)$. Then
\[
 \dim\operatorname{Wh}_{(2^r)}(Z_d(E))
 =\dim\operatorname{Wh}_{(2^r)}(Z_{d-1}(E))=1,\qquad
 \AC(Z_d(E))=\AC(Z_{d-1}(E))=C_{(2^r)}^\RR .
\]
In particular the upper bound in \cite[Corollary~4.14]{HT} is attained over
each of the three division algebras.
\end{corollary}
\begin{proof}
The coefficient is one-dimensional, so its wavefront set is $\{0\}$.
As in Lemma~\ref{ep:rectangle}, every occurring partition is dominated by
$(2^r)$. At this partition $B_0=0$ and the shortened nilpotent is zero.
Its Whittaker quotient is $E$ itself. The inclusion of $\GL(W)$ in the
source is $g\mapsto\operatorname{diag}(1_r,g)$ in a suitable basis.
Theorem~\ref{glt:neutral} therefore gives
\[
 \operatorname{Wh}_{(2^r)}(Z_j(E))
 \simeq H_j^{\mathcal S}(\GL_w(\RR),\operatorname{sgn}(\det)^{w-1})
 \simeq\bigl(\bigwedge^j\mathfrak p_w\otimes\det^{\,w-1}\bigr)^{\OO(w)} .
\]
The last equality uses the zero differential of the sign character and
the Cartan bracket relation. Here
$\mathfrak p_w=\operatorname{Sym}^2(\RR^w)\otimes_\RR\CC$. On $\OO(w)$
its top exterior power has character $\det^{w-1}$ by the reflection
calculation in Corollary~\ref{ep:orientation}. Tensoring by the same
character makes this line trivial. In degree $d-1$ use the canonical
isomorphism $\bigwedge^{d-1}\mathfrak p_w\simeq
\mathfrak p_w^*\otimes\bigwedge^d\mathfrak p_w$. The twisted invariants
are now spanned by the trace, including for $w=1$. The cycle identities
follow from Theorem~\ref{glt:all-target-multiplicities}.
For $\CC$ and $\HH$ the trivial coefficient attains the bound by
Corollary~\ref{ep:orientation}.
\end{proof}

We return to the trivial coefficient. The following calculation identifies
cancellation for each simple constituent at the rectangular orbit.

\begin{lemma}\label{ep:induction}
If $r\ge w$, the class $\sum_j(-1)^j[A_j]$ is represented by the
induction of the trivial representation from blocks $(r+w,r-w)$, omitting
a zero block. Its maximal partition is $(2^{r-w},1^{2w})$ with multiplicity
one. For $r<w$ the class is zero. In both cases, for each simple $L$ whose
maximal partition is $\lambda$ one has
\[
 \sum_{j\ {\rm even}}[A_j:L]=\sum_{j\ {\rm odd}}[A_j:L].
\]
\end{lemma}
\begin{proof}
By Theorem~\ref{ep:gx} the alternating sum is zero for $r<w$ and equals
$[I_{r+w,2r}(\mathbf1_{r+w})]$ for $r\ge w$. In the latter case the
Richardson partition has columns $r+w,r-w$. For $r=w$ the second column is
empty and the representation is trivial. For $r>w$,
Lemma~\ref{glt:richardson-general-linear} gives the unique orbit of largest
dimension, of partition $(2^{r-w},1^{2w})$ and multiplicity one.

To check maximality under closure, let $L$ be any constituent of the
induced representation. Its positive coefficient in the alternating sum
implies $[A_j:L]>0$ for some $j$. By Lemma~\ref{ep:rectangle} its leading
partition has no row longer than two. Partitions of $2r$ of the form
$(2^s,1^{2r-2s})$ are totally ordered by dominance, increasing with $s$.
Their orbit dimensions increase strictly along this order. The unique
orbit of largest dimension is therefore the unique closure-maximal orbit.
It is strictly smaller than $\lambda=(2^r)$ since $w>0$. For a simple
factor with leading partition $\lambda$ the alternating coefficient is
thus zero in both cases, as claimed.
\end{proof}

\begin{corollary}\label{ep:complex}
For $(\GL_{r+w}(\CC),\GL_{2r}(\CC))$ with the trivial coefficient,
\[
 d=w^2,\qquad
 \sum_{j\ge0}\dim\operatorname{Wh}_{(2^r)}(A_j)t^j
     =\prod_{i=1}^w(1+t^{2i-1}),\qquad
 \AC(A_{w^2})=C_{(2^r)}^\CC .
\]
The rectangular coefficient cancels in the alternating sum.
\end{corollary}
\begin{proof}
Lemmas~\ref{ep:rectangle} and~\ref{ep:exterior} give the polynomial.
Its top exponent is $\sum_{i=1}^w(2i-1)=w^2$, with coefficient one.
Lemma~\ref{ep:rectangle} gives the cycle. At $t=-1$ the first factor vanishes.
The separate bound of \cite[Corollary~4.14]{HT} shows that this degree
is the last nonzero degree of the whole lift.
Lemma~\ref{ep:induction} also gives cancellation for each simple of
that maximal partition.
\end{proof}

\begin{corollary}\label{ep:critical}
For $a\ge2$, $b=2a-2$ and $F=\RR,\CC,\HH$, the trivial coefficient gives
$A_j=0$ for $j\ge2$ and
\[
 \AC(A_0)=\AC(A_1)=C_{(2^{a-1})}^F,\qquad
 [A_0]-[A_1]=[I_{a,2a-2}(\mathbf1_a)].
\]
The induced module has maximal partition $(2^{a-2},1^2)$ of multiplicity one.
The two lifts share a unique simple factor with maximal partition $(2^{a-1})$,
of multiplicity one in each.
\end{corollary}
\begin{proof}
Take $r=a-1$ and $w=1$. The vanishing of $Z_j(E)$ for $j>1$
is \cite[Corollary~6.2 and its proof]{HT}.
Lemmas~\ref{ep:rectangle} and~\ref{ep:exterior}
give a quotient of dimension one in degrees zero and one, and hence
both cycles. In each degree exactness along a composition series expresses
this dimension as a sum of positive integers over the factors with that
maximal partition, counted with repetitions. Indeed the other factors
miss the orbit by Theorem~\ref{thm:amw}. There is consequently
one such factor in each degree. Lemma~\ref{ep:induction} identifies the
two factors and gives the stated class and smaller partition.
\end{proof}

In particular the equality of the semisimplifications of $Z_0(E)$ and
$I_{a,b}(E)$ for $b\ge 2a-1$ \cite[Corollary~6.2]{HT} fails at $b=2a-2$.
The cancellation takes place in the Grothendieck group. After the terms
at the rectangular orbit cancel, the largest remaining orbit has partition
$(2^{a-2},1^2)$.

\subsection{The last nonzero lift for the real trivial coefficient}

Suppose $F=\RR$, $a=r+w$, $b=2r$ and $w$ is positive and even.
Corollary~\ref{ep:orientation} gives $m_{D_\RR(w)}=0$. To bound the degree
of the entire lift we use the orthogonal Littlewood complexes of Sam, Snowden
and Weyman. The two orthogonal groups in this calculation play different roles.
The Gram equations use the form on $\CC^{2r}$, whereas the compact group whose
invariants we take is $\OO(a)$.

Let $U=\CC^a$ and $T=\CC^{2r}$ with their standard symmetric forms. Let
$\mathcal K_\bullet$ be the Koszul complex over $\operatorname{Sym}(U\otimes T)$
of the map
\[
 \operatorname{Sym}^2 U\longrightarrow\operatorname{Sym}^2(U\otimes T),
 \qquad uv\longmapsto\sum_{\alpha=1}^{2r}(u\otimes t_\alpha)(v\otimes t_\alpha)
\]
for an orthonormal basis $(t_\alpha)$ of $T$. For a partition $\eta$, write
$\mathbb S_\eta U$ for the corresponding Schur module and $\eta^{\mathsf t}$
for the transpose partition.

\begin{theorem}\label{ep:littlewood}
Every $\GL(U)$-constituent of $H_j(\mathcal K_\bullet)$ is a Schur module
$\mathbb S_\eta U$ with $\ell(\eta)\le a$. Let $x_i=\eta_i^{\mathsf t}-r-i+1$
for $i\ge1$. For every such constituent the sequence $x$ has trivial stabilizer under the group
generated
by adjacent transpositions and $(x_1,x_2)\mapsto(-x_2,-x_1)$.
The degree $j$ is the length in these generators of the element carrying
$x$ into the chamber $y_1>y_2>\cdots$, $y_1+y_2<0$.
\end{theorem}
\begin{proof}
\cite[(4.2), \S\S3.4 and~4.4, Theorem~4.4, version~2]{SSW13}.
\end{proof}

\begin{lemma}\label{ep:evenbound}
For $a=r+w$ with $r\ge1$ and $w$ positive and even,
$H_j(\mathcal K_\bullet)^{\OO(a)}=0$ for $j>\binom w2$.
\end{lemma}
\begin{proof}
Each polynomial degree, with a shift of two for each exterior factor,
is a finite-dimensional $\GL(U)$-module. Decompose its homology into
irreducibles. If the invariants are nonzero, some constituent
$\mathbb S_\eta U$ has a nonzero $\OO(a)$-fixed vector $v$. Let $\varphi$ be a highest weight
covector for the lower
triangular Borel in the dual module, of weight $-\eta$. Every real
invertible matrix is a product of a lower triangular matrix and an
orthogonal matrix by Gram--Schmidt on rows. Thus if $\varphi(v)=0$,
$\varphi$ vanishes on the $\GL_a(\RR)$-orbit of $v$. By Zariski density
and irreducibility this forces $\varphi=0$. Hence $\varphi(v)\ne0$.
Applying the diagonal sign matrices to this pairing shows that every
$\eta_i$ is even. In particular $x_{2i-1}=x_{2i}+1$.

By Theorem~\ref{ep:littlewood} the $|x_i|$ are distinct, since opposite entries
are fixed by their signed interchange. The sequence is strictly decreasing.
In these coordinates the length in the theorem is
\[
 j=\#\{i<k:x_i+x_k>0\}.
\]
Indeed, for an arbitrary sequence $y$ in this orbit add to the same count
the number of pairs $i<k$ with $y_i<y_k$. Both counts are finite, since
the tail is $-r-i+1$. An adjacent transposition changes the inversion
count by one in absolute value and leaves the sum count fixed. The signed
interchange of the first two entries reverses the sign of their sum and
preserves their order. For each $k>2$ it exchanges the sum and inversion
tests involving $k$ and those entries, up to permuting the two entries.
Thus the total changes by one. It vanishes in the chamber, and outside the
chamber an adjacent inversion or a positive first sum gives a generator
decreasing it. This proves the length formula.

Since $x_1\le a-r=w$, every index contributing to a positive sum lies in
$I=\{i:x_i>-w\}$. If $x_1<w$, the absolute values in $I$ belong to
$\{0,\ldots,w-1\}$, so $|I|\le w$. If $x_1=w$, the value $-w$ is excluded.
Since the entries come in consecutive pairs $x_{2i-1}=x_{2i}+1$, no such
pair can straddle the cutoff $-w$. Thus $|I|$ is even. The absolute values
in $I$ lie in $\{0,\ldots,w\}$, so $|I|\le w$ again because $w$ is even.
Consequently $j\le\binom{|I|}2\le\binom w2$.
\end{proof}

\begin{lemma}\label{ep:orientation-line}
Let $w$ be positive and even, $\mathfrak p_w=\operatorname{Sym}^2\CC^w$
and $d=w(w+1)/2$. Then
$\dim(\bigwedge^{d-w}\mathfrak p_w)^{\OO(w)}=1$.
\end{lemma}
\begin{proof}
The top exterior power is the determinant character by
Corollary~\ref{ep:orientation}. Exterior duality identifies the invariants
in the statement with
$\Hom_{\OO(w)}(\bigwedge^w\mathfrak p_w,\det)$.
For such an alternating form $D$ consider the polynomial
\[
 F_D(X)=D(x_1\odot x_1,\ldots,x_w\odot x_w),
 \qquad X=(x_1,\ldots,x_w),
\]
where $x_i\in\CC^w$ are the columns and $\odot$ denotes symmetric product.
It determines $D$ by polarization. If $X$ is real and singular, a reflection
fixes all its columns. Since $F_D(gX)=\det(g)F_D(X)$, we have $F_D(X)=0$.
This holds for all singular complex $X$ as well. Indeed $F_D(BC)$ vanishes
for real matrices $B,C$ of sizes $w$ by $w-1$ and $w-1$ by $w$. It is
therefore the zero polynomial, and every singular matrix factors this way.

The determinant is irreducible, so $F_D(X)=\det(X)Q(X)$. Each column
has degree two in $F_D$ and degree one in $\det(X)$. Both are alternating
in the columns. Hence $Q$ is a symmetric multilinear form, invariant under
$\OO(w)$. Its diagonal value determines $Q$ and, by transitivity on the
real unit sphere and homogeneity, is a multiple of $(x^t x)^{w/2}$.
Conversely, polarize this polynomial to obtain a nonzero $Q$. The product
$\det(X)Q(X)$ is alternating and quadratic in each column. Polarizing in
each column separately gives an alternating form on $\mathfrak p_w$
transforming by $\det$. Thus the indicated space is one-dimensional.
\end{proof}

We will apply automatic continuity to the polynomial oscillator
$\mathcal F$ in the normalization of \eqref{pre:density}.

\begin{theorem}\label{ep:comparison}
For this pair let $K,K'$ be the standard maximal compact subgroups.
Let $E$ be a Casselman--Wallach source coefficient and
$M=E_{K\text{-finite}}$. For every $j$ inclusion of chains induces an
isomorphism of target Harish--Chandra modules
\begin{equation}\label{ep:comparison-quotient}
 H_j(\mathfrak g,K;\mathcal F\otimes M)
   \xrightarrow{\ \sim\ } Z_j(E)_{K'\text{-finite}} .
\end{equation}
\end{theorem}
\begin{proof}
\cite[Theorem~4.13, applied to $M^\vee$]{HT}.
\end{proof}

\begin{proposition}\label{ep:realtrivial}
Let $r\ge1$ and let $w$ be a positive even integer. For the pair
$(\GL_{r+w}(\RR),\GL_{2r}(\RR))$ with action \eqref{pre:density},
let $h=\binom w2$. Then
\[
 \max\{j:Z_j(\mathbf1_{r+w})\ne0\}=h,\qquad
 \AC(Z_h(\mathbf1_{r+w}))=C_{(2^r)}^\RR .
\]
\end{proposition}
\begin{proof}
Let $\mathcal F$ be the polynomial oscillator in the linear normalization
of \eqref{pre:density}. Its Gaussian is fixed by the full $\OO(a)$, since
orthogonal substitutions preserve the Euclidean norm and have absolute
determinant one. Thus the polynomial filtration has associated graded
$\operatorname{Sym}(U\otimes T)$ as an $\OO(a)$-module.
In the relative chains
$C_j=(\bigwedge^j\operatorname{Sym}^2 U\otimes\mathcal F)^{\OO(a)}$
let $F_s C_j$ consist of polynomials of degree at most $s-2j$.
The noncompact action has degree-two part given by the Gram equations
above, up to a common nonzero scalar \cite[\S3.2]{HT}. The bracket
projects to zero, and the terms of lower polynomial degree disappear
in the associated graded. Therefore $\gr C_\bullet$ is
$\mathcal K_\bullet^{\OO(a)}$ after rescaling the generators.

By compact averaging and Lemma~\ref{ep:evenbound}, each graded piece has
zero homology in degree $j>\binom w2$. For a cycle $z\in F_sC_j$, lift a
primitive of its symbol to $u\in F_s C_{j+1}$. Then $z-\partial u$ lies
in $F_{s-1}C_j$. Repetition terminates because $F_s C_j=0$ for $s<2j$.
Thus the source of \eqref{ep:comparison-quotient} is zero for
$M=\mathbf1_a$ and $j>h$. Since $(M^\vee)^\vee=M$ and $M^\infty=\mathbf1_a$,
Theorem~\ref{ep:comparison} gives
$Z_j(\mathbf1_a)_{K'\text{-finite}}=0$. By
Proposition~\ref{prop:schwartz-finiteness} this implies $Z_j(\mathbf1_a)=0$.

For $d=w(w+1)/2$ we have $h=d-w$. By Lemma~\ref{ep:rectangle} and
the relative chain calculation in Lemma~\ref{ep:exterior}, the rectangular
quotient of $Z_h(\mathbf1_a)$ is
$(\bigwedge^{d-w}\mathfrak p_w)^{\OO(w)}$. Its dimension is one by
Lemma~\ref{ep:orientation-line}. Thus the lift is nonzero, and
Lemma~\ref{ep:rectangle} gives the cycle with coefficient one.
\end{proof}

For example, let $w=2$. Here $D_\RR(2)=3$. For every $r\ge1$ the last
nonzero lift of the trivial coefficient is in degree one, whereas the
sign of the determinant gives a nonzero lift in degree three by
Corollary~\ref{ep:realsign}. The two coefficients have the same differential.
Their restrictions to the disconnected compact group distinguish them.

\subsection{Rectangular multiplicities over the real numbers and the quaternions}

We finish the calculation in Theorem~\ref{intro:cancel}. The complex case
was obtained in Corollary~\ref{ep:complex}. In the other two cases the invariant
forms can be written as alternating traces. For the symplectic group and the
odd orthogonal group see also \cite[Theorem~2.7 and Lemma~2.23, version~4]{SD15}.
We give one argument that includes the full even orthogonal group.

\begin{theorem}\label{ep:pairings}
Let $U$ be a complex vector space with a nondegenerate symmetric or alternating
bilinear form $B$ and let $K_B$ be its full isometry group. The $K_B$-invariant
multilinear forms on $U^{2j}$ are spanned by the products
$\prod_{\{a,b\}}B(u_a,u_b)$ indexed by pairings of the $2j$ places, with $a<b$
in each pair.
\end{theorem}
\begin{proof}
\cite[Theorem~4.1, arXiv:1207.5889v1]{LZ15}.
\end{proof}

\begin{corollary}\label{ep:products}
Let $r,w\ge1$ and $A_j=Z_j(\mathbf1_{r+w})$ for the pair of sizes $r+w$ and
$2r$ over $F=\RR$ or $\HH$. Let $s=\lceil w/2\rceil$ for $\RR$ and $s=w$
for $\HH$. Then
\[
 \sum_{j\ge0}\dim\operatorname{Wh}_{(2^r)}(A_j)t^j
      =\prod_{i=0}^{s-1}(1+t^{4i+1}).
\]
\end{corollary}
\begin{proof}
By Lemmas~\ref{ep:rectangle} and~\ref{ep:exterior} the coefficient of $t^j$
is $\dim(\bigwedge^j\mathfrak p_w)^{K_w}$. Over $\RR$ let $U=\CC^w$ with its
standard symmetric form $B$. Over $\HH$ let $U=\CC^{2w}$ with its standard
alternating form $B$. Let $P$ be the space of endomorphisms self-adjoint for $B$.
Complexifying the action identifies $\mathfrak p_w$ with $P$ as a module
for the full isometry group $K_B$, the complexification of $K_w$.
Indeed real symmetric matrices complexify to symmetric matrices. In the
quaternionic case the standard complex realization takes quaternionic adjoint
to $X\mapsto J^{-1}X^tJ$, where $J$ represents $B$. The self-adjoint space
identifies by $X\mapsto JX$ with skew matrices, of dimension $w(2w-1)$.
The trace pairing identifies $P$ with its dual, since the two eigenspaces
of the adjoint involution are orthogonal for this nondegenerate pairing.
Since the compact group is Zariski dense in $K_B$, we can count
$K_B$-invariant alternating forms on $P$. In particular the real calculation
uses both components of $\OO(w)$.

Extend such a form to $\operatorname{End}(U)$ by the equivariant projection
$X\mapsto(X+X^\dagger)/2$, where $\dagger$ is adjoint for $B$.
Identify $U^*$ with $U$ by $B$ and apply Theorem~\ref{ep:pairings}.
Draw one vertex per matrix and an edge per contracted pair of indices.
Every vertex has degree two, counting a loop twice, so the graph is a
union of cycles. Contracting along a cycle gives
$\operatorname{tr}(X_{i_1}\cdots X_{i_q})$ up to sign. Indeed, in
$U\otimes U^*$ notation the contraction of an output with the next input
is composition. Reversing a matrix replaces it by its adjoint, which leaves
it unchanged on $P$. Interchanging the entries of $B$ contributes only a
sign. Closing the cycle takes the trace.
Alternating over all arguments now gives products of the forms
$T_q=\operatorname{Alt}\operatorname{tr}(X_1\cdots X_q)$, where
$\operatorname{Alt}$ denotes the signed sum over permutations.

Cyclic permutation kills $T_q$ for even $q$. Taking adjoints reverses the
word without changing its trace, so the sign $(-1)^{q(q-1)/2}$ also kills
$T_q$ for $q\equiv3\bmod4$. To bound the length let $n=\dim U$ and let
$X\in\operatorname{End}(U)\otimes\bigwedge^1 P^*$ be the inclusion of $P$.
Then $T_q=\operatorname{tr}(X^q)$. Moving one odd entry around a trace
of even length changes its sign, so $\operatorname{tr}((X^2)^k)=0$ for $k>0$.
The entries of $X^2$ lie in the commutative even exterior algebra.
Newton's identities give characteristic polynomial $u^n$ for $X^2$, hence
$X^{2n}=0$ by Cayley--Hamilton. The remaining generators have degrees
$4i+1<2n$, precisely $0\le i<s$.

Their degrees sum to $s(2s-1)$. For odd real $w$ and for $F=\HH$
this equals $D_F(w)$, with nonzero invariant line by
Corollary~\ref{ep:orientation}. For even real $w$ the sum is $\binom w2$,
with nonzero invariant line by Lemma~\ref{ep:orientation-line}.
Only the product of all the generators can span that line, so this product
is nonzero. In a homogeneous relation among distinct monomials, wedging
with the complement of one monomial kills all the others of the same
degree. Its coefficient must therefore vanish. The square-free products
form a basis, proving the formula.
\end{proof}

\subsection{The last nonzero degree}

\begin{theorem}\label{ep:summary}
For $r,w\ge1$ and the pair $(\GL_{r+w}(F),\GL_{2r}(F))$, let
$A_j=Z_j(\mathbf1_{r+w})$, $\lambda=(2^r)$ and
$m_j=\dim\operatorname{Wh}_{\lambda}(A_j)$. Then
\[
 \sum_{j\ge0}m_jt^j=
 \begin{cases}
 \prod_{i=0}^{\lceil w/2\rceil-1}(1+t^{4i+1}) & F=\RR,\\
 \prod_{i=1}^w(1+t^{2i-1}) & F=\CC,\\
 \prod_{i=0}^{w-1}(1+t^{4i+1}) & F=\HH .
 \end{cases}
\]
The alternating multiplicity of $\lambda$ vanishes. The largest $j$ with
$A_j\ne0$ is $h=\binom w2$ for $F=\RR$ and even $w$, and $h=D_F(w)$
otherwise. One has $\AC(A_h)=C_\lambda^F$. For $w=1$ the same cycle
occurs in degrees zero and one, with the same unique simple factor of
maximal partition $\lambda$, of multiplicity one. In this case
$[A_0]-[A_1]=[I_{r+1,2r}(\mathbf1_{r+1})]$ has maximal partition
$(2^{r-1},1^2)$ with multiplicity one. For $F=\RR$ and
$E=\operatorname{sgn}(\det)^{w-1}$ the cycles in degrees $D_F(w)$ and
$D_F(w)-1$ are both $C_\lambda^\RR$.
\end{theorem}
\begin{proof}
Corollaries~\ref{ep:complex} and~\ref{ep:products} give the products.
Each contains $1+t$. Their highest coefficients are one, so the lifts
in the corresponding degrees have cycle $C_\lambda^F$ by
Lemma~\ref{ep:rectangle}. Except when $F=\RR$ and $w$ is even, these
degrees reach the uniform bound in \cite[Corollary~4.14]{HT}. In the
exceptional case Proposition~\ref{ep:realtrivial} excludes contributions
from smaller orbits above degree $\binom w2$. The assertions for $w=1$
and for the real determinant character are Corollaries~\ref{ep:critical}
and~\ref{ep:realsign}, respectively.
\end{proof}

\subsection{Two lifts with the same cycle}

Let $r\ge1$ and consider $(G,G')=(\GL_{r+4}(\RR),\GL_{2r}(\RR))$
in the linear model \eqref{pre:density}. Let $E_+=\mathbf1_{r+4}$,
$E_-=\operatorname{sgn}(\det)$ and $A_j^\pm=Z_j(E_\pm)$.
For $\lambda=(2^r)$ let $\mathcal O=\mathcal O_\lambda^\RR$ and
$\mathcal Q=\KS(\mathcal O)$. We use a compatible triple as in
\eqref{eq:compact-triple}. Its centralizer acts on the multiplicity
space of the $r$ strings of length two, so $C_B=\GL_r(\RR)$ and
$C'_K=\OO(r)$.

\begin{lemma}\label{ep:two-polynomials}
Let $P_\pm(t)=\sum_{j\ge0}
[\operatorname{Wh}^{\mathrm n}_\lambda(A_j^\pm)|_{\OO(r)}]t^j$.
In $R(\OO(r))[t]$ we have
\[
 P_+(t)=(1+t)(1+t^5)[\mathbf1],\qquad
 P_-(t)=t^4(1+t)(1+t^5)[\det].
\]
\end{lemma}

\begin{proof}
The rank is $r$, the residual space is $W=\RR^4$ and $B_0=M_1=0$.
Shortening gives the zero nilpotent on $\RR^r\oplus W$, so the source
quotient is $E_\pm$ itself. The residual oscillator is the trivial line.
In Theorem~\ref{glt:neutral} the two commuting actions of $h\in\OO(r)$
and $g\in\GL(W)$ on this coefficient are given by
$E_\pm(\operatorname{diag}(h,g))$. In particular the sign character
contributes $\det(h)\operatorname{sgn}(\det g)$.

Let $\mathfrak p_4=\operatorname{Sym}^2\CC^4$ be the complexified space
of real symmetric matrices. Both coefficients have zero differential
and $[\mathfrak p_4,\mathfrak p_4]\subseteq\mathfrak{so}_4(\CC)$.
Thus the relative differential is zero. Let $\det_m$ denote the determinant
of $\OO(m)$. Proposition~\ref{prop:schwartz-chains} gives isomorphisms of
$\OO(r)$-modules
\begin{align*}
 \operatorname{Wh}^{\mathrm n}_\lambda(A_j^+)|_{\OO(r)}
 &\simeq \mathbf1\otimes
       \left(\bigwedge\nolimits^j\mathfrak p_4\right)^{\OO(4)},\\
 \operatorname{Wh}^{\mathrm n}_\lambda(A_j^-)|_{\OO(r)}
 &\simeq \det_r\otimes
       \left(\bigwedge\nolimits^j\mathfrak p_4\otimes\det_4\right)^{\OO(4)}.
\end{align*}
By Corollary~\ref{ep:products} with $w=4$ the dimensions in the first
line have generating polynomial $P(t)=(1+t)(1+t^5)$. The space
$\mathfrak p_4$ has dimension ten. In an orthonormal basis adapted to
a reflection, exactly three off-diagonal coordinates change sign.
Since reflections generate $\OO(4)$, we have
$\bigwedge^{10}\mathfrak p_4\simeq\det_4$.
The trace pairing identifies $\mathfrak p_4$ with its dual. Exterior
multiplication therefore gives
$\bigwedge^j\mathfrak p_4\otimes\det_4\simeq
 \bigwedge^{10-j}\mathfrak p_4$ as $\OO(4)$-modules.
The second line has dimension polynomial
$t^{10}P(t^{-1})=t^4(1+t)(1+t^5)$, with $\OO(r)$ acting by $\det_r$.
\end{proof}

\begin{corollary}\label{ep:distinct-factors}
The two lifts in degree five satisfy
\[
 \WC(A_5^+)=\WC(A_5^-)=[\overline{\mathcal O}],\qquad
 \AC(A_5^+)=\AC(A_5^-)=C_\lambda^\RR .
\]
Each $A_5^\pm$ has a unique simple factor $S_\pm$ whose wavefront
support contains $\mathcal O$, and $[A_5^\pm:S_\pm]=1$. Moreover
$S_+\not\simeq S_-$.
\end{corollary}

\begin{proof}
Both source characters have wavefront partition $(1^{r+4})$.
By Theorem~\ref{glt:residual-cycle}, deleting the first column of any
partition occurring in either lift leaves rows of length at most one.
The original partition therefore has parts at most two. Its first $k$
parts sum to at most $\min(2k,2r)$, the corresponding sum for $\lambda$.
Lemma~\ref{glt:partition-closure} places every such orbit in
$\overline{\mathcal O}$. The coefficient of $t^5$ in each polynomial of
Lemma~\ref{ep:two-polynomials} has dimension one. The support criterion
in Theorem~\ref{glt:all-target-multiplicities} therefore shows that
$\mathcal O$ occurs and is the unique maximal orbit of each lift.

The multiplicity formula in the same theorem gives both cycles and
$\sum_S[A_5^\pm:S]m_{\mathcal Q}(\AC(S))=1$ for either sign. Every factor
whose support contains $\mathcal O$ contributes a positive integer, so
there is exactly one such factor and it occurs once. Apply the exact
normalized Whittaker functor to a composition series of each lift.
Every other factor has zero quotient at $\mathcal O$, so the surviving
quotient is that of $S_\pm$ as an $\OO(r)$-module. By
Lemma~\ref{ep:two-polynomials} the two characters are $\mathbf1$ and
$\det$, which differ on a reflection. Thus $S_+\not\simeq S_-$.
\end{proof}

\begin{corollary}\label{ep:distinct-characters}
For the simple factors in Corollary~\ref{ep:distinct-factors} one has
\[
 \AC^{\mathrm{eq}}_{\mathcal Q}(S_+)|_{\OO(r)}=[\mathbf1],\qquad
 \AC^{\mathrm{eq}}_{\mathcal Q}(S_-)|_{\OO(r)}=[\det]
 \quad\text{in }R(\OO(r)).
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:compact-residual} with $\tau=1$. Each sum has
one term of multiplicity one by Corollary~\ref{ep:distinct-factors}.
The two terms are the degree-five characters of Lemma~\ref{ep:two-polynomials}.
\end{proof}

\end{document}